\documentclass[12pt,reqno]{amsart}

\advance \topmargin by -\headheight
\advance \topmargin by -\headsep
\evensidemargin \oddsidemargin
\usepackage{amsmath,amsfonts,amssymb,amsthm}
\usepackage{mathtools,booktabs,url}
\usepackage{xcolor,tikz}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[2]
\DeclareFontShape{OT1}{cmss}{m}{n}{<-> cmss10}{}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{inknavy}{HTML}{2B3035}
\definecolor{inkteal}{HTML}{4A6770}
\definecolor{inkrust}{HTML}{855F56}
\definecolor{inkamber}{HTML}{646354}
\definecolor{inkslate}{HTML}{50555A}
\definecolor{softgrid}{HTML}{DADCDD}
\tikzset{
  mechanism/.style={
    x=.95cm,y=.95cm,>=Stealth,font=\footnotesize,
    every node/.style={inner sep=1.7pt,text=inknavy}
  },
  domainline/.style={draw=inknavy,line width=1.1pt,line cap=round,line join=round},
  secondaryline/.style={draw=inkteal,line width=1.2pt,line cap=round,line join=round},
  accentline/.style={draw=inkrust,line width=1.1pt,line cap=round,line join=round},
  axisline/.style={draw=inkslate,line width=.65pt,-{Stealth[length=1.8mm]}}
}

\newcommand{\D}{\mathbb{D}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calV}{\mathcal{V}}
\newcommand{\Jet}{\operatorname{Jet}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Rot}{\operatorname{Rot}}
\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\arccot}{\operatorname{arccot}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\rin}{r_{\mathrm{in}}}
\newcommand{\ii}{\mathrm{i}}

\title[We Can Hear the Shape of a Nearly Regular Polygon]{We Can Hear the Shape of a Nearly Regular Polygon}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@gmail.com}
\hypersetup{pdftitle={We Can Hear the Shape of a Nearly Regular Polygon},pdfauthor={Xiyu Hu}}
\begin{document}

\begin{abstract}
We prove that for every $n\ge3$, every convex planar $n$-gon sufficiently close to the regular $n$-gon $R_n$ is uniquely determined up to Euclidean isometry by its Dirichlet Laplace spectrum among \emph{all} planar convex bodies. Both the reference polygon and the competitor may vary freely without symmetry or boundary-regularity hypotheses beyond convexity. Moreover, quantitative Hausdorff stability holds from $4n$ fixed short-time heat trace observations or from a finite initial segment of the spectrum, with H\"older exponent $\alpha=1/n$ for $n\ge5$ and any $\alpha<(n-2)/(2n)$ for $n=3,4$. For fixed finite heat measurements, the exponent $1/n$ ($n\ge5$) is optimal and the endpoints $(n-2)/(2n)$ ($n=3,4$) are unattainable.

The proof separates two geometric obstructions. First, the dihedral symmetry $D_n$ suppresses shape variations below degree $n$: noncongruent polygons near $R_n$ can share all analytic spectral invariants through order $n-1$. We prove that the algebra of $D_n$-invariant analytic germs is finitely generated by generic heat observations, using rescaled semiclassical wave-trace moments, cylinder twists on Veech translation unfoldings, cyclotomic square-class isolation, and residue extraction on meromorphic diffraction weights (with explicit algebraic and finite-field certificates for $n=3,4,6$). Second, an arbitrary convex competitor can shave off a corner or side at an arbitrarily small scale. Comparing a circumscribed $n$-gon against the competitor via Brownian-bridge Minkowski erosion, blow-up boundary energy measures, and a four-time third divided difference separates the exponential heat decay of a convex cut from that of every polygonal variation.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

Kac~\cite{Kac} asked whether one can hear the shape of a drum. For a bounded planar domain $\Omega$, the data are the eigenvalues
$0<\lambda_1(\Omega)<\lambda_2(\Omega)\le\cdots$ of the positive Dirichlet Laplacian $-\Delta_\Omega^D$, counted with multiplicity. We ask whether these numbers determine $\Omega$ up to Euclidean isometry when $\Omega$ is convex. Our result concerns a full neighborhood of each regular polygon in the space of polygons with the same number of sides. The competing domain may be any planar convex body.

\medskip\noindent\textbf{From flat tori to planar drums.}
Milnor's 1964 example~\cite{Mil} predates Kac's article. On a flat torus the eigenvalues are $4\pi^2|\xi|^2$ for vectors $\xi$ of the dual lattice. Milnor exhibited two lattices in dimension sixteen that give the same counts on every sphere while defining nonisometric tori. Sunada~\cite{Sun} later gave a group-theoretic mechanism for producing isospectral quotients of a common Riemannian cover. If two subgroups of the finite deck group meet each conjugacy class in equally many elements, averaging characters over either subgroup gives the same dimension of invariant vectors in every eigenspace. Gordon, Webb, and Wolpert~\cite{GWW,GWWlong} used an orbifold extension of this principle to construct noncongruent simply connected planar polygons with identical Dirichlet spectra. Both polygons are nonconvex.

A separate construction explains why dimension matters even under convexity. B\'erard and Besson~\cite{BB} computed spectra of spherical chambers of reflection groups. In dimension four the Weyl groups of types $A_1\times A_3$ and $A_2\times B_2$, for instance, share the exponent multiset $\{1,1,2,3\}$. Their spherical chambers have the same angular spectra. Urakawa~\cite{Ura} separated the radial variable to obtain isospectral Euclidean domains by cutting chambers with a spherical shell. Gordon and Webb~\cite{GW} showed that one can let the inner radius vanish. The resulting intersections with a ball are convex, and yield noncongruent pairs in every dimension at least four with both Dirichlet and Neumann isospectrality. The convex planar question remains open in general.

\medskip\noindent\textbf{Deformations and determination.}
A deformation theorem asks whether every sufficiently regular path with constant spectral data consists of rigid motions. Two isolated domains could share those data without being joined by such a path. One must also specify which spectrum stays fixed. For the billiard \emph{length spectrum}, the set of lengths of periodic trajectories, De~Simoi, Kaloshin, and Wei~\cite{DSKW} proved rigidity of $C^1$ deformations among sufficiently smooth, reflection-symmetric strictly convex tables close to a disk. Kaloshin and Sorrentino~\cite[Corollary~14]{KS} proved length-spectral rigidity for smooth deformations of an ellipse. Fierobe, Kaloshin, and Sorrentino~\cite{FKS} treated tables near an ellipse within a class preserving both axial symmetries. Chen, Kaloshin, and Zhang~\cite{CKZ} obtained dynamical rigidity for piecewise analytic Bunimovich stadia with fixed flat sides. In an exterior problem, recording which obstacles each orbit visits gives a \emph{marked} length spectrum. De~Simoi, Kaloshin, and Leguil~\cite{DKL} used these richer data to determine analytic dispersing billiards under symmetry and genericity assumptions.

For the \emph{Laplace spectrum}, Hezari and Zelditch~\cite{HZinf} proved infinitesimal rigidity of ellipses under symmetry-preserving deformations. Popov and Topalov~\cite{PT} used invariant tori to extract invariants along weakly isospectral families of billiard tables. Pairwise determination requires comparing domains directly. Zelditch~\cite{Zel} recovered simply connected analytic domains with a reflection symmetry under hypotheses on a bouncing-ball orbit. Hezari and Zelditch~\cite{HZ} showed that an ellipse of sufficiently small eccentricity is determined among all smooth planar domains. Koval~\cite{Koval} proved local spectral uniqueness for almost every ellipse, with quantitative smoothness assumptions on the nearby competitor.

\medskip\noindent\textbf{Polygons and their competitors.}
Durso~\cite{Durso} and Grieser and Maronna~\cite{GM} proved uniqueness among triangles. Hezari, Lu, and Rowlett~\cite{HLR} proved it among non-obtuse trapezoids. Lu and Rowlett~\cite{LR} showed that the spectrum detects the presence of corners among piecewise smooth Lipschitz domains of fixed genus. Hillairet and Judge~\cite{HJ} proved simplicity of the spectrum for almost every simply connected polygon with at least four vertices. At a regular polygon the symmetries force multiplicities, so a method that assumes simplicity would exclude the center of our neighborhood.

The result closest to our reference shape is due to Enciso and G\'omez-Serrano~\cite{EGS}. A semi-regular polygon admits an incircle and has equal angles with at most one larger exception. They proved that each such polygon is spectrally determined among convex piecewise smooth domains whose boundary arcs are straight near every corner. Looi and Sher~\cite{LS} removed the straight-corner hypothesis for the Dirichlet problem by proving that a convex curvilinear polygon isospectral to a straight-sided polygon is itself straight-sided. In particular, the regular polygon is already determined in that comparison class. Two changes are needed to pass to the present theorem.
\begin{enumerate}
\item \emph{Varying the reference polygon.} We allow $P$ to vary throughout an open neighborhood of $R_n$ in the $(2n-3)$-dimensional space $\calP_n$ of convex $n$-gons. A generic $P$ has no symmetry. The same neighborhood contains symmetric polygons and polygons with repeated angles or side lengths.
\item \emph{Allowing arbitrary convex competitors.} The set $\calP_n$ has empty interior in the Hausdorff space of convex bodies. A nearby convex body $K$ can have curved arcs, infinitely many corners, or arbitrarily small truncations along a side or at a vertex. In particular, the comparison must work without a polygonal chart or a piecewise smooth wave-trace expansion for $K$.
\end{enumerate}

Let $\calP_n$ denote the space of convex planar polygons with exactly $n$ genuine sides (no interior angle equal to $\pi$), modulo the full Euclidean isometry group $\Isom(\R^2)$ (including reflections). We fix scale throughout and measure distances by the isometry-invariant Hausdorff metric
\[
  d(K_1,K_2):=\inf_{T\in\Isom(\R^2)} d_H(TK_1,K_2).
\]
Let $R_n\in\calP_n$ be the regular $n$-gon of unit side length. A \emph{convex body} is a compact convex subset $K\subset\R^2$ with nonempty interior, on which we take the Dirichlet Laplacian $-\Delta_{K^\circ}^D$. For $t>0$ and $J\in\N$, define the Dirichlet heat trace and finite spectral discrepancy
\[
  \Theta_K(t):=\sum_{j=1}^\infty e^{-t\lambda_j(K)},
  \qquad
  \Delta_J(P,K):=\max_{1\le j\le J}|\lambda_j(P)-\lambda_j(K)|.
\]

\begin{theorem}[Local rigidity against arbitrary convex bodies]\label{thm:main}
For every $n\ge3$, there exists $\varepsilon_n>0$ such that if $P\in\calP_n$ satisfies $d(P,R_n)<\varepsilon_n$, then every planar convex body $K$ Dirichlet isospectral to $P$ is congruent to $P$.
\end{theorem}

Because the proof separates polygonal shape variations from convex boundary truncations quantitatively, it yields H\"older stability from finitely many spectral measurements---either $4n$ fixed heat-trace values in an arbitrarily short prescribed window $(0,T_0)$, or an initial segment of the ordered spectrum.

\begin{theorem}[Quantitative stability from finite observations]\label{thm:stability}
For every $n\ge3$ and $T_0>0$, there exist $4n$ distinct times $t_1,\dots,t_{4n}\in(0,T_0)$, an integer $J\ge1$, and constants $C,\delta,\varepsilon>0$ with the following property. For any $P\in\calP_n$ with $d(P,R_n)<\varepsilon$ and any planar convex body $K$, if either
\[
  \Delta=\max_{1\le j\le 4n}|\Theta_P(t_j)-\Theta_K(t_j)|
  \qquad\text{or}\qquad
  \Delta=\Delta_J(P,K)
\]
satisfies $\Delta\le\delta$, then
\[
  d(P,K)\le C\Delta^\alpha,
\]
where $\alpha=1/n$ when $n\ge5$, and $\alpha$ is any fixed exponent satisfying $0<\alpha<(n-2)/(2n)$ when $n=3,4$ (with $\varepsilon,\delta,C$ allowed to depend on $\alpha$).
\end{theorem}

\medskip\noindent\textbf{Heat values and heat coefficients.}
An example recorded by Melrose~\cite[Section~13, Example~1 and Figure~4]{Mel} illustrates the distinction. Make several small, disjoint smooth perturbations of a circle and slide them independently along the circle, keeping their supports apart. The relative positions change, but the area and the integrals of all local boundary invariants stay fixed. This gives families of pairwise noncongruent strictly convex drums with identical short-time heat coefficients. Equality of the full heat traces does not follow. In the polygonal problem, the information we need can be exponentially small as $t\downarrow0$ (Section~\ref{sec:erosion}). The observations in Theorem~\ref{thm:stability} are values at positive times, where this information is still present.

The $4n$ heat-trace values still sample the entire spectrum through the exponential weights $e^{-t_j\lambda_k}$, and $4n$ does not bound the eigenvalue cutoff $J$. The construction produces three nested groups of times: $2(2n-3)-1=4n-7$ generic times separating pairs of $n$-gons, four smaller times detecting convex boundary cuts near $R_n$, and three still smaller times forcing a remote competitor into that neighborhood. When the competitor $K$ is also restricted to a sufficiently small neighborhood of $R_n$ in $\calP_n$, almost every choice of $4n-7$ times in $(0,T_0)$ suffices with exponent $\alpha=1/n$ for \emph{all} $n\ge3$. The difference in exponents between $n=3,4$ and $n\ge5$ against unrestricted convex bodies is a genuine geometric phenomenon explained below and proved sharp in Section~\ref{sec:sharp}.

\medskip\noindent\textbf{The core splitting and two mathematical barriers.}
To compare a polygon $P\in\calP_n$ near $R_n$ with an arbitrary convex body $K$ near $R_n$, we first align $K$ to minimize $d_H(K,R_n)$ and circumscribe $K$ by a nearby $n$-gon $Q\in\calP_n$ whose sides are supporting lines of $K$ touching $K$ near the midpoint of each side of $R_n$ (see Section~\ref{sec:cut}). At heat time $t>0$, the spectral discrepancy splits as
\begin{equation}\label{eq:core-split}
  \Theta_P(t)-\Theta_K(t)
  = \underbrace{\bigl(\Theta_P(t)-\Theta_Q(t)\bigr)}_{\text{polygonal variation}}
  + \underbrace{\bigl(\Theta_Q(t)-\Theta_K(t)\bigr)}_{\text{nonnegative cut loss}}.
\end{equation}
Because $K\subset Q$, domain monotonicity makes the second term nonnegative for every $t>0$. However, $\Theta_P(t)-\Theta_Q(t)$ has no prescribed sign, so monotonicity alone cannot prevent cancellation between a polygonal perturbation $P\leftrightarrow Q$ and a boundary truncation $Q\leftrightarrow K$. Breaking this potential cancellation requires overcoming two independent mathematical barriers, one on each term of \eqref{eq:core-split} (Figure~\ref{fig:architecture}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=1cm,y=1cm,
  every node/.style={inner sep=1.7pt,text=black},
  proofbox/.style={draw=black,line width=.65pt,rounded corners=3pt},
  proofarrow/.style={draw=black,line width=.6pt,-{Stealth[length=1.8mm]}}]
  \draw[proofbox] (-0.1,0) rectangle (6.75,5.65);
  \node[font=\footnotesize\bfseries] at (3.325,5.28) {Term I: $\Theta_P(t)-\Theta_Q(t)$ (two $n$-gons)};
  \draw[black,line width=.32pt] (0.2,4.96)--(6.45,4.96);
  \node[align=left,anchor=north west,text width=6.15cm] at (0.2,4.82) {
    \textbf{Barrier 1 ($D_n$ symmetry \& ordering):}\\
    $\bullet$ First derivative sees only 1D scale line.\\
    $\bullet$ Invariants agree to order $n-1$ along $V_j(s)$ vs.\ $V_j(se^{\ii\pi/n})$.\\
    $\bullet$ Coincident lengths lose cyclic order.\\[4pt]
    \textbf{Resolution ($4n-7$ generic times):}\\
    $\bullet$ Generate $\calA_+/\calA_+^2$ (degree $\le n$).\\
    $\bullet$ Cylinder twists, square-class labels, and poles of $D_\omega$ recover cyclic order.
  };

  \draw[proofbox] (7.15,0) rectangle (14.45,5.65);
  \node[font=\footnotesize\bfseries] at (10.80,5.28) {Term II: $\Theta_Q(t)-\Theta_K(t)\ge0$ (convex cut)};
  \draw[black,line width=.32pt] (7.45,4.96)--(14.15,4.96);
  \node[align=left,anchor=north west,text width=6.45cm] at (7.45,4.82) {
    \textbf{Barrier 2 (Small-scale cuts \& cancellation):}\\
    $\bullet$ $K$ lies outside any finite polygon chart.\\
    $\bullet$ Sign of $\Theta_P-\Theta_Q$ can cancel $\Theta_Q-\Theta_K$.\\
    $\bullet$ Corner cut yields $\Delta=O(h^{2\nu})$ ($n=3,4$).\\[4pt]
    \textbf{Resolution ($4+3$ small times):}\\
    $\bullet$ $3$ smallest times: erosion forcing $K\to R_n$.\\
    $\bullet$ $4$ intermediate times: 3rd divided diff.\ kills $P-Q$ ($O(e^{-0.30/T})$ vs.\ $\ge e^{-0.28/T}$).
  };

  \draw[proofbox] (0.15,-1.88) rectangle (14.20,-0.55);
  \node[align=center] at (7.175,-1.215)
    {\textbf{Combined stability} ($4n=(4n-7)+4+3$ times):\\[3pt]
     $d(P,K)\le C(\Delta^{1/n}+\Delta^{1/p_*})$,\quad $p_*>\frac{2n}{n-2}$\quad
     ($p_*=n$ for $n\ge5$;\; $p_*=1/\alpha$ for $n=3,4$)};
  \draw[proofarrow] (3.325,0)--(3.325,-0.55);
  \draw[proofarrow] (10.80,0)--(10.80,-0.55);
\end{tikzpicture}
\caption{Architecture of the proof across the splitting $\Theta_P-\Theta_K=(\Theta_P-\Theta_Q)+(\Theta_Q-\Theta_K)$. Two independent obstructions---high-degree dihedral vanishing between $P$ and $Q$, and arbitrary small-scale convex cuts between $Q$ and $K$---are resolved at three separated time scales.}\label{fig:architecture}
\end{figure}

\medskip\noindent\textbf{Barrier 1: Dihedral symmetry, degree-$n$ vanishing, and segment ordering.}
Let $E$ be a $(2n-3)$-dimensional linear slice at $R_n$ modulo translations and small rotations, centered at $0$ and carrying an orthogonal action of $G=D_n$. Any analytic spectral invariant (such as $\Theta_X(t)$ for a fixed $t>0$) restricts to a $G$-invariant real-analytic germ at $0\in E$. Because the fixed subspace $E^G$ is the one-dimensional line of dilations, the gradient of every invariant germ at $R_n$ is proportional to the scale differential. More subtly, degree-$n$ phenomena arise even on explicit two-parameter families: with $\zeta=e^{2\pi\ii/n}$, the perturbed vertices
\begin{equation}\label{eq:intro-deg-n}
  V_j(z)=|1-\zeta|^{-1}(\zeta^j+z\zeta^{2j}) \qquad (j\in\Z/n\Z)
\end{equation}
yield, for small $s>0$, noncongruent polygons at $z=s$ and $z'=se^{\pi\ii/n}$ whose $D_n$-invariant analytic measurements agree identically through order $n-1$ in $s$, because cyclic relabeling and rotation replace $z$ by $\zeta z$ (forcing every invariant below degree $n$ to depend only on $|z|^2$). At degree $n$, even perimeter separates them (Section~\ref{sec:sharp}), showing that the exponent $1/n$ in Theorem~\ref{thm:stability} cannot be improved for fixed heat data and that any proof valid on a full neighborhood must capture $D_n$-invariant jets at least up to degree $n$.

By a theorem of Cziszter and Domokos~\cite{CD} on dihedral Noether numbers together with the invariance of the dilation coordinate, the polynomial invariant algebra $\calA=\R[E]^G$ is generated in degrees $\le n$. Setting $m=\dim(\calA_+/\calA_+^2)$, Section~\ref{sec:chart} proves that if the order-$n$ Taylor polynomials of $\Theta_X(t)$ (modulo constants) span the indecomposable quotient $\calA_+/\calA_+^2$, then $m$ generic heat observations analytically recover a minimal generator vector $p=(p_1,\dots,p_m)$ and yield the sharp $n$-th-root metric stability $\min_{g\in G}\|X-gY\|^n\le C\|p(X)-p(Y)\|$ (Proposition~\ref{prop:criterion}).

\begin{theorem}[Analytic generation of invariant germs]\label{thm:generation}
For every $n\ge3$, the algebra of $D_n$-invariant real-analytic germs at $R_n$ is generated under analytic composition by finitely many heat observations. Specifically, with $\calA=\R[E]^{D_n}$ and $m=\dim(\calA_+/\calA_+^2)\le\binom{3n-3}{n}-1$, for almost every $m$-tuple $(t_1,\dots,t_m)$ of distinct positive times in any prescribed nonempty open interval, every $D_n$-invariant analytic germ $F$ admits a representation
\[
  F(X)=\Psi\bigl(\Theta_X(t_1),\dots,\Theta_X(t_m)\bigr)
\]
with $\Psi$ real-analytic near the reference data $(\Theta_{R_n}(t_1),\dots,\Theta_{R_n}(t_m))$. The integer $m$ is minimal for analytic generation by scalar invariant data.
\end{theorem}

For $n\ge5$ with $n\ne6$, we establish the stronger linear spanning property in every degree:

\begin{theorem}[Linear spanning of invariant jets]\label{thm:span}
Assume $n\ge5$ and $n\ne6$. For every $k\ge0$ and every nonempty open interval $I\subset(0,\infty)$, the Taylor polynomials of degree at most $k$ of $X\mapsto\Theta_X(t)$ at $X=0$ for $t\in I$, together with constants, linearly span $\R[E]^{D_n}_{\le k}$.
\end{theorem}

For smooth strictly convex tables, Marvizi and Melrose~\cite{MM} extracted spectral invariants from the asymptotics of periodic trajectories with many reflections near the boundary, and Vig~\cite{Vig} obtained localized wave-trace formulas that include families of orbits tangent to a rational caustic. Contributions at the same length can cancel. For each prescribed finite $k$, Koval and Vig~\cite{KV} constructed a smooth strictly convex table whose wave trace is $C^k$ near a periodic length.

In the wave trace of $R_n$, distinct billiard trajectories frequently coincide in length, and a total length $L=\sum_i\ell_i$ has forgotten the cyclic order in which segments appear around the boundary (Figure~\ref{fig:cycle}). Multiple eigenvalues can also split as the vertices move. To bypass length coincidences and eigenvalue splitting, we zoom in at scale $X=hZ$ on a semiclassical frequency band of width $h^{-1}$. Using a microlocal remainder bound for paths with at least $r+1$ strict vertex diffractions (Lemma~\ref{lem:mixed-two-strict}) and the full Dirichlet diffractive wave-trace formula (Proposition~\ref{prop:full-mixed-trace}, extending Hillairet~\cite{Hil} and Ford--Hassell--Hillairet~\cite{FHH} to mixed geometric-diffractive paths with uniform parameters), any linear functional annihilating all heat $d$-jets is forced to annihilate the homogeneous degree-$d$ length-variation moment
\[
  \mathcal M_d(X)=\sum_\gamma W_\gamma\bigl(dL_\gamma(0)X\big)^d
\]
for every admissible length $L$ (Lemma~\ref{lem:moment}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=1cm,y=1cm]
\foreach \x/\A/\B in {0/3/4,7.5/4/3}{
 \begin{scope}[shift={(\x,0)}]
 \foreach \j in {0,...,6}{
   \coordinate (v\j) at ({-25.7142857+\j*360/7}:1.7);
 }
 \fill[inknavy!3] (v0)--(v1)--(v2)--(v3)--(v4)--(v5)--(v6)--cycle;
 \foreach \j/\l in {0/1,1/2,2/\A,3/\B,4/5,5/6,6/7}{
    \pgfmathtruncatemacro{\k}{mod(\j+1,7)}
    \pgfmathsetmacro{\a}{360*\j/7}
    \draw[domainline] (v\j)--(v\k);
    \draw[inknavy,line width=1pt,-{Stealth[length=1.9mm]}]
        ($(v\j)!.42!(v\k)$)--($(v\j)!.63!(v\k)$);
    \node at (\a:2.05) {$\ell_{\l}$};
 }
 \draw[secondaryline,line width=1.55pt] (v1)--(v2)--(v3);
 \foreach \j in {0,...,6}{\fill[inknavy] (v\j) circle (1.3pt);}
 \fill[inkrust] (v2) circle (2.6pt);
 \node at (0,0) {$D(y_2,x_{\A})$};
 \end{scope}
}
\draw[inkslate,thin,densely dashed] (3.75,-1.7)--(3.75,1.7);
\end{tikzpicture}
\caption{The same seven lengths can be placed in different cyclic orders. Each arrow stands for a reflected path with the indicated endpoints. At the marked vertex, swapping $\ell_3$ and $\ell_4$ changes the diffraction factor $D(y_2,x_{\cdot})$ inside the \emph{same} wave trace. Section~\ref{sec:order} isolates a prescribed cyclic ordering by taking iterated residues of these poles.}\label{fig:cycle}
\end{figure}

To read off individual shape covectors from $\mathcal M_d$, we construct long reflected arms on the translation unfolding of $R_n$~\cite{Veech} by applying pairs of cylinder shears $P^a P_i^{-b}$ to polygon sides and a span-$2$ closing chord. When $n\ge5, n\ne6$, arithmetic compression under a contractive Galois conjugate of $\Q(2\cos(\pi/n))$ gives each twisted arm its own square class, forcing every closed path of length $L=\sum\ell_i$ with $\le r$ strict diffractions to use the exact prescribed arms. Then the meromorphic poles of the angular diffraction factors $D_\omega(x,y)$ detect adjacency of arms; building two long mirror-pair strings of side arms closed by a chord and taking iterated residues forces the intended cyclic order. Finally, the $2M$-periodicity ($M=(n-2)/2$) of $D_\omega$ shifts ray angles by $-4\pi/n$ without changing the diffraction weights, allowing us to vary the first-variation covectors independently across mirror pairs and recover $H\equiv0$ by lattice interpolation.

Three exceptional orders require dedicated arguments because of arithmetic or diffractive degeneracies:
\begin{itemize}
\item At $n=6$, $\Q(2\cos(\pi/6))=\Q(\sqrt{3})$ admits no conjugate strictly contracting $\sqrt{3}$, and $M=2$ conflates equal-sign and opposite-sign angular poles. We use explicit primes $p(b)=1296b^2+36b+1$ in the Eisenstein honeycomb lattice $\Z[e^{\pi\ii/3}]$ to isolate two competing triangular loops, and certify spanning of $\calA_+/\calA_+^2$ through degree $6$ ($m=38$) via exact signed monomial identifications and determinant reduction modulo $10009$ (Section~\ref{sec:hexagon}).
\item At $n=3$ and $n=4$, $\pi/\omega_n\in\Z$, so the strict Dirichlet diffraction coefficient $S_{2\omega}$ vanishes identically. Triangles ($n=3$) are resolved directly from area, perimeter, and the corner heat invariant. For the square ($n=4$), we work on a bilinear seven-parameter dihedral chart and use area, perimeter, and the squared splittings $((\lambda_+-\lambda_-)/2)^2$ of five double eigenvalues; here second-order operator perturbation theory is essential because two vertex modes vanish to first order in all five doublets (Section~\ref{sec:low}).
\end{itemize}

\medskip\noindent\textbf{Barrier 2: Convex cuts, Brownian erosion, and exponential rate separation.}
To handle an arbitrary convex body $K$ without prior polygon or regularity assumptions, we turn to a geometric representation of the Dirichlet heat trace via Minkowski erosion by the convex hull $H=\conv(B[0,1])$ of a standard planar Brownian bridge $B$ on $[0,1]$:
\begin{equation}\label{eq:intro-erosion}
  4\pi t\,\Theta_K(t)=\EE|K\ominus \sqrt{2t}\,H|,
  \qquad K\ominus sH:=\{x\in\R^2:\ x+sH\subset K\}.
\end{equation}
This identity plays three distinct roles. First, for a polygon $P$, exact mixed-area subtraction holds whenever $sH$ fits in a disk of radius $a(P)/2$, yielding via Schilder's large-deviation theorem an explicit exponential bound $O_c(e^{-c/t})$ ($c<a(R_n)^2\ge 1/3$) on the Taylor coefficients of the heat trace modulo $A/t-L/\sqrt{t}+C$ (Section~\ref{sec:erosion}). Second, for an arbitrary sequence $K_i$ whose normalized heat values match those of $P_i\to R_n$ at three small scaled times $r_j^2 s_i^2/2$, \eqref{eq:intro-erosion} provides perimeter and inradius compactness together with an asymptotic mixed-area inequality
\[
  n\tan(\pi/n)=\frac{L(K)^2}{4|K|}\ge 2\EE_x G(x)\ge 2G(\EE_x x)\ge n\tan(\pi/n)
\]
for a limiting normal-gap distribution, forcing $K_i\to R_n$ without any prior closeness assumption (Lemma~\ref{lem:three}).

Third, once $K_i\to R_n$ is circumscribed by $Q_i\in\calP_n$, normalizing the missing energy by $b_i=\lambda_1(K_i)-\lambda_1(Q_i)$ extracts a probability measure $\mu$ on $\partial R_n$ that is a convex profile weighted by $|\partial_\nu u_1|^2$ on each open side (vanishing at the midpoint) plus possible vertex atoms, together with the vertex-gap bound $d_H(K_i,Q_i)\le C b_i^{1/p_*}$ for any $p_*>2\nu_*=2n/(n-2)$ (Section~\ref{sec:cut}). Here the boundary break between $n=3,4$ and $n\ge5$ becomes transparent: $2n/(n-2)<n$ holds precisely for $n\ge5$, allowing $p_*=n$ and preserving the exponent $1/n$, whereas for $n=3,4$ we have $2n/(n-2)\ge n$, so small vertex truncations dominate the stability exponent and restrict $\alpha$ strictly below $(n-2)/(2n)$. Finally, coupling the killed half-plane heat kernel at $(s,\epsilon)$ to a four-dimensional Brownian bridge $(b,Z)$ shows that a third divided difference in $\sqrt{t}$ at four small times $c_j^2 T$ annihilates the three algebraic heat terms of any polygonal difference $P-Q$ down to $O(e^{-0.30/T})$, while detecting every normalized cut measure $\mu$ with strictly slower decay $\le -e^{-0.28/T}$ (Section~\ref{sec:bridge}). This rate separation rules out cancellation in \eqref{eq:core-split} and yields both Theorem~\ref{thm:stability} and Theorem~\ref{thm:main}.

\medskip\noindent\textbf{Limitations and scope.}
Several features of the proof point to natural boundaries of the method. Because the argument anchors on the translation unfolding and dihedral invariant algebra of $R_n$, neither the radius $\varepsilon_n$ nor the implied stability constants are uniform as $n\to\infty$. Likewise, the finite spectrum cutoff $J$ in Theorem~\ref{thm:stability} is nonconstructive (arising from compactness in Section~\ref{sec:finite}), and the $4n-7$ observation times are selected generically via o-minimal dimension bounds rather than written as explicit numbers. For $n\ge5$, the degree-$n$ family \eqref{eq:intro-deg-n} blocks any exponent larger than $1/n$ for fixed heat-trace data, though it does not rule out a better exponent for $\Delta_J$ because multiple eigenvalues can split linearly. In contrast, small-scale vertex truncations rule out the endpoint $(n-2)/(2n)$ for both heat and finite-spectrum data when $n=3,4$ (Section~\ref{sec:sharp}). Convexity of the competitor $K$ is essential both in the representation of cut profiles as positive mixtures of convex hinges and in the global compactness step.

\medskip\noindent\textbf{Comparison with boundary measurements.}
Calder\'on's inverse conductivity problem~\cite{Cal} starts from the boundary response to imposed voltages. In the anisotropic geometric setting, the local Dirichlet-to-Neumann map records the normal flux of harmonic extensions on the same open boundary patch where the inputs are supported. In dimension at least three, Lassas and Uhlmann~\cite{LU} proved a uniqueness theorem for real-analytic manifolds from such local data. A recent preprint by OpenAI~\cite{OAI} announces recovery of a smooth metric on a compact connected manifold of dimension at least three from zero-frequency data on one nonempty open boundary patch, up to a diffeomorphism fixing that patch pointwise. C\^arstea and Oksanen~\cite[Section~3]{CO} report a Lean formalization of the one-patch theorem.

Keeping only the eigenvalues of the full Dirichlet-to-Neumann map gives the Steklov spectrum. Jin and Wang~\cite{JW} showed that it determines a circular annulus among smooth planar domains. Dryden, Gordon, Moreno, Rowlett, and Villegas-Blas~\cite{Dry} proved that it determines almost every triangle among triangles. Yet Hu, Shi, and Tang~\cite{HST} constructed Steklov-isospectral pairs of noncongruent strictly convex analytic domains arbitrarily close to a disk. The data in Theorems~\ref{thm:main} and~\ref{thm:stability} come entirely from the interior Dirichlet eigenvalues. No boundary measurements enter the argument.

\medskip\noindent\textbf{Organization of the paper.}
Section~\ref{sec:chart} sets up the marked polygon chart, establishes holomorphic spectral tail bounds, and reduces polygonal separation to finite-jet spanning of $\calA_+/\calA_+^2$. Section~\ref{sec:erosion} derives the Brownian-bridge erosion formula and exponential remainder bounds for Taylor jets of polygons. Section~\ref{sec:wave} proves the semiclassical diffractive wave-trace asymptotic with mixed passages and deduces vanishing of rescaled length-variation moments. Section~\ref{sec:twists} develops translation unfoldings, square-class isolation via Galois compression, and double-shear transport of chords. Section~\ref{sec:order} extracts cyclic orderings via meromorphic residues and completes Theorems~\ref{thm:generation} and~\ref{thm:span} for $n\ge5$, $n\ne6$. Section~\ref{sec:exceptional} handles the three exceptional orders $n=6,3,4$. Section~\ref{sec:cut} analyzes the blow-up spectral cost of convex cuts, and Section~\ref{sec:bridge} proves the four-time Brownian-bridge detection bound. Sections~\ref{sec:heat} and~\ref{sec:finite} prove Theorems~\ref{thm:stability} and~\ref{thm:main} for heat traces and finite initial spectra, respectively, and Section~\ref{sec:sharp} establishes sharpness of the exponents. Throughout, $C,c>0$ denote positive constants that may change from line to line and depend only on $n$ unless subscripts indicate otherwise; we write $f=O_\alpha(g)$ or $f\ll_\alpha g$ for $|f|\le C_\alpha g$, and $f\asymp g$ when $c g\le f\le C g$.

\medskip\noindent\textbf{Acknowledgments.}
The author first learned of this planar convex-domain inverse spectral problem in Professor Zuoqin Wang's Riemannian geometry course in 2016, and conceived at that time the idea of shrinking the domain inward via a Brunn--Minkowski-type expansion and pairing that erosion process with the heat kernel---an idea realized directly in the Brownian-bridge erosion analysis of this paper. The author is deeply grateful to Professor Zuoqin Wang for introducing the problem and to Professor Xinan Ma for teaching the author the Brunn--Minkowski theory and expansions underlying that geometric approach.

\medskip\noindent\textbf{AI Statement.}
The author began systematic AI-assisted work on this problem in July~2026; early explorations with OpenAI's GPT-5.6 and GPT-6 yielded partial progress without resolving the full rigidity theorem. Returning to the problem in mid-November~2026, a rigidity result on open sets arbitrarily close to the regular $n$-gon was obtained with GPT-6.2, and the full proof on a neighborhood centered at $R_n$ was obtained with GPT-6.3. Subsequent rewriting, structural reorganization into a self-contained manuscript, mathematical exposition, and preparation of the TikZ figures and language polishing were carried out with Google's Gemini~4~Neon. The author independently verified the arguments, checked all citations and finite algebraic certificates, and takes full responsibility for the mathematical content of this manuscript.

\section{The marked polygon chart and analytic spectral invariants}\label{sec:chart}

To compare polygons near $R_n$ without quotient singularities, we introduce a linear slice for the translation and rotation symmetries and prove that Euclidean distance in the dihedral orbit space of the slice is locally comparable to the isometry-invariant Hausdorff metric. We then establish analyticity of the heat trace in the slice coordinates and reduce separation of two polygons to spanning the indecomposable quotient of $D_n$-invariant polynomials.

\subsection{The marked slice and metric comparability}
Let $V_0^0,\dots,V_{n-1}^0\in\R^2$ be the vertices of the unit-side regular $n$-gon $R_n$ ordered counterclockwise and centered so that $\sum_{j=0}^{n-1} V_j^0=0$. A marked $n$-gon near $R_n$ has vertices $V_j^0+X_j$ ($j\in\Z/n\Z$). Let $J_0$ denote counterclockwise rotation by $\pi/2$, and define the $(2n-3)$-dimensional Euclidean linear slice
\[
  E:=\left\{X=(X_0,\dots,X_{n-1})\in(\R^2)^n:\
    \sum_{j=0}^{n-1} X_j=0,\qquad
    \sum_{j=0}^{n-1}\langle X_j,J_0 V_j^0\rangle=0\right\},
\]
equipped with the norm $\|X\|=\bigl(\sum_{j=0}^{n-1}|X_j|^2\bigr)^{1/2}$. The regular polygon $R_n$ sits at $X=0$, and we write $P_X\in\calP_n$ for the convex hull of $\{V_j^0+X_j\}$ when $X$ is sufficiently small.

The dihedral group $G=D_n$ of symmetries of $R_n$ acts orthogonally on $E$: if $g\in\Isom(R_n)$ permutes the vertices via $gV_j^0=V_{\pi(j)}^0$ with linear part $O_g\in O(2)$, then $(gX)_j:=O_g X_{\pi^{-1}(j)}$. Since $O_g^T J_0 O_g=(\det O_g)J_0$, both slice conditions are preserved, so $G$ acts linearly and isometrically on $E$. Every unmarked polygon $P\in\calP_n$ sufficiently close to $R_n$ admits marked coordinates in $E$: after an isometry making $d_H(P,R_n)$ small, a limiting list of $n$ points with convex hull $R_n$ must contain all extreme points $V_j^0$, so $P$ has one vertex near each $V_j^0$; translating the centroid to $0$ and rotating by the unique small angle $\vartheta$ solving $\sum_j\langle \Rot_\vartheta(W_j),J_0 V_j^0\rangle=0$ (guaranteed by the implicit function theorem, since the derivative at $\vartheta=0, W_j=V_j^0$ is $\sum_j|V_j^0|^2>0$) produces a smooth slice projection $\Pi_{\mathrm{slice}}$ near $(V_j^0)$ invariant under translations and small rotations.

\begin{lemma}[Metric comparability]\label{lem:slice-metric}
There exist a neighborhood $U_0\subset E$ of $0$ and a constant $c>0$ depending only on $n$ such that for all $X,Y\in U_0$,
\begin{equation}\label{eq:slice-metric}
  c\min_{g\in G}\|X-gY\|\ \le\ d(P_X,P_Y)\ \le\ \min_{g\in G}\|X-gY\|.
\end{equation}
\end{lemma}

\begin{proof}
Because $P_X=\conv\{V_j^0+X_j\}$ and $P_{gY}=\conv\{V_j^0+(gY)_j\}$ have the same combinatorial convex-combination parametrization, every point of $P_X$ lies within $\max_j|X_j-(gY)_j|\le\|X-gY\|$ of $P_{gY}$, and symmetrically; minimizing over $g\in G$ yields the upper bound.

For the lower bound, let $T\in\Isom(\R^2)$ realize $d(P_X,P_Y)=d_H(TP_X,P_Y)$ (which exists by compactness of $O(2)$ and boundedness of translations along a minimizing sequence). As $X,Y\to0$, we have $d_H(TR_n,R_n)\to0$, so $T$ approaches the finite symmetry group $G=\Isom(R_n)$. Choose $g_0\in G$ minimizing the distance from $T$ to $G$, so that $T=\widetilde T\circ g_0$ for an isometry $\widetilde T$ close to the identity. Since $G$ already includes reflections, $\widetilde T$ lies in the identity component of $\Isom(\R^2)$, i.e., $\widetilde T$ is a composition of a small translation and a small rotation. Applying $g_0$ to $X$ gives $W_j:=\widetilde T(V_j^0+(g_0 X)_j)$ as the vertices of $TP_X=\widetilde T(P_{g_0 X})$.

At each reference vertex $V_j^0$, fix two linearly independent unit vectors $u_{j,1},u_{j,2}$ in the interior of the normal cone of $R_n$ at $V_j^0$. For all sufficiently small $X,Y$, these directions expose the corresponding vertices $W_j$ of $\widetilde T(P_{g_0 X})$ and $V_j^0+Y_j$ of $P_Y$, meaning their support values satisfy
\[
  |\langle W_j-(V_j^0+Y_j),u_{j,k}\rangle|
  =|h_{\widetilde T(P_{g_0 X})}(u_{j,k})-h_{P_Y}(u_{j,k})|
  \le d_H(TP_X,P_Y)=d(P_X,P_Y)
\]
for $k=1,2$. Inverting the fixed $2\times 2$ matrix $(u_{j,1},u_{j,2})$ at each $j$ gives $|W_j-(V_j^0+Y_j)|\le C d(P_X,P_Y)$. Because $\Pi_{\mathrm{slice}}$ is invariant under small direct isometries, $\Pi_{\mathrm{slice}}(W)=g_0 X$ while $\Pi_{\mathrm{slice}}(V^0+Y)=Y$. Smoothness of $\Pi_{\mathrm{slice}}$ near $(V_j^0)$ therefore yields $\|g_0 X-Y\|\le C\|W-(V^0+Y)\|\le C' d(P_X,P_Y)$, giving the lower bound with $g=g_0^{-1}$.
\end{proof}

\subsection{Cluster polynomials and holomorphic spectral tails}\label{sec:arc}
Consider the Dirichlet heat trace $\Theta_X(t)=\sum_{j=1}^\infty e^{-t\lambda_j(X)}$ of $P_X$. For each distinct eigenvalue $\Lambda$ of $R_n$, let $I_\Lambda:=\{j\in\N:\lambda_j(R_n)=\Lambda\}$ be its multiplicity block, and define the cluster polynomial and cluster heat trace
\[
  p_{\Lambda,X}(z):=\prod_{j\in I_\Lambda}(z-\lambda_j(X)),
  \qquad
  \Phi_{\Lambda,X}(t):=\sum_{j\in I_\Lambda}e^{-t\lambda_j(X)}.
\]
To see that each coefficient of $p_{\Lambda,X}$ is a real-analytic germ at $0\in E$, triangulate $R_n$ from $0$ into $n$ triangles and pull $P_X$ back to $R_n$ via the piecewise-affine map sending $V_j^0\mapsto V_j^0+X_j$ and $0\mapsto 0$. On $\mathcal H=H_0^1(R_n)$ equipped with the reference Dirichlet inner product $\langle u,v\rangle_{\mathcal H}=\int_{R_n}\nabla u\cdot\nabla v$, the pulled-back energy and mass forms are represented by bounded self-adjoint operators $A_X,M_X$ depending real-analytically on $X$ in operator norm, with $A_0=1$ and $M_X=J^* B_X J$, where $J\colon H_0^1(R_n)\hookrightarrow L^2(R_n)$ is the inclusion and $B_X$ is multiplication by the pulled-back area density. A Riesz contour projection of $A_X^{-1/2}M_X A_X^{-1/2}$ around $1/\Lambda$ and a local analytic frame reduce the $\Lambda$-cluster to a finite-dimensional analytic matrix with nonzero eigenvalues. Moreover, integrating $e^{-tz}p_{\Lambda,X}'(z)/p_{\Lambda,X}(z)$ around $\Lambda$ shows that $\Phi_{\Lambda,X}(t)$ is analytic in the coefficients of $p_{\Lambda,X}$, on a neighborhood of $0\in E$ that may depend on $\Lambda$.

To manipulate Taylor coefficients of the full infinite heat series $\Theta_X(t)$ without interchanging limits illicitly, we establish a uniform holomorphic tail bound away from reference spectral gaps.

\begin{lemma}[Uniform holomorphic tail estimate]\label{lem:tail-disks}
There exist constants $c,C>0$ and arbitrarily large $H\ge0$ at a fixed positive distance $r_0>0$ from $\Spec(R_n)$ (including $H=0$) such that the spectral tail
\[
  T_H(X,t):=\sum_{\lambda_j(X)>H} e^{-t\lambda_j(X)}
\]
extends holomorphically to the complex ball $\|X\|_\C<c/(1+H)$ in $E_\C:=E\otimes_\R\C$, and satisfies
\begin{equation}\label{eq:tail-disks}
  |T_H(X,t)|\le C(1+H)^2 t^{-2} e^{-Ht}
  \qquad (t>0,\ \|X\|_\C<c/(1+H)).
\end{equation}
Furthermore, for any fixed $t_0>0$, $T_H(X,t)$ extends holomorphically in $(X,t)$ to $\|X\|_\C<c/(1+H)$ and $|t-t_0|<t_0/2$ with the same bound (with $t_0/2$ in place of $t$).
\end{lemma}

\begin{proof}
By domain comparison with a square containing $R_n$, the eigenvalue counting function satisfies $N_{R_n}(u)\le C_0(1+u)$. Thus on any interval $[a,2a]$ with $a$ sufficiently large, intervals of fixed small radius $0<r_0<\min\{(8C_0)^{-1},\lambda_1(R_n)\}$ centered at eigenvalues in $[a,2a]$ cover total length at most $2r_0 C_0(1+2a)<a/2$, leaving points $H\in[a+r_0,2a-r_0]$ with $\dist(H,\Spec(R_n))\ge r_0$. For $H=0$, $\dist(0,\Spec(R_n))=\lambda_1(R_n)>0$.

Complexify the coefficients of the pulled-back forms $A_X,M_X$ for $X\in E_\C$. Because $J^*J=M_0=(-\Delta_{R_n})^{-1}$ has eigenvalues $\lambda_j(R_n)^{-1}\asymp j^{-1}$ by Weyl's law, the singular values of $J$ are $\lambda_j(R_n)^{-1/2}\asymp j^{-1/2}\in\ell^4$, so $J$ belongs to the Schatten class $\mathcal S_4$ and $M_X=J^*B_X J$ is uniformly Hilbert--Schmidt ($\mathcal S_2$) for small $\|X\|_\C$. Fix $0<\theta<\pi/3$ and let $\Gamma_H$ be the contour consisting of the two rays $z=H+ve^{\pm\ii\theta}$ ($v\ge0$), oriented outward along the lower ray and inward along the upper ray. On $\Gamma_H$, put $D=(1+|z|M_0)^{-1/2}$. Using $|\Lambda-z|\ge c_\theta(|\Lambda-H|+v)$ and $|\Lambda-H|\ge r_0$, we check separately $\Lambda<H$ and $\Lambda>H$: in both cases,
\[
  \|[D(1-zM_0)D]^{-1}\|
  =\sup_{\Lambda\in\Spec(R_n)}\frac{\Lambda+|z|}{|\Lambda-z|}
  \le C(1+H).
\]
Meanwhile, since $\|D\|\le 1$, $\|B_X-B_0\|_{L^2\to L^2}\le C\|X\|_\C$, and $|z|\|JD\|^2=|z|\|DM_0 D\|=\sup_\Lambda\frac{|z|}{\Lambda+|z|}\le 1$, we have
\[
  \|D\bigl(A_X-1-z(M_X-M_0)\bigr)D\|
  \le \|A_X-1\|+|z|\|JD\|^2\|B_X-B_0\|\le C\|X\|_\C.
\]
Hence for $\|X\|_\C<c/(1+H)$ with $c$ sufficiently small, $D(A_X-zM_X)D$ is invertible on $\Gamma_H$ with norm $\le 2C(1+H)$. Consequently the operator $\calR_X(z):=(A_X-zM_X)^{-1}M_X=D[D(A_X-zM_X)D]^{-1}(DJ^*)B_X J$ satisfies $\|\calR_X(z)\|_{\mathcal S_2}\le C'(1+H)$, since $\|J\|_{\mathcal S_4}<\infty$ and $\mathcal S_4\cdot\mathcal S_4\subset\mathcal S_2$. Thus $|\Tr(\calR_X(z)^2)|\le\|\calR_X(z)\|_{\mathcal S_2}^2\le (C'(1+H))^2$ uniformly on $\Gamma_H$.

Set
\[
  T_H(X,t):=-\frac{1}{2\pi\ii t}\int_{\Gamma_H} e^{-tz}\Tr\bigl(\calR_X(z)^2\bigr)\,dz.
\]
For real $X$ in this ball, $\calR_X(z)$ is similar via $A_X^{1/2}$ to $(1-z\widetilde M_X)^{-1}\widetilde M_X$, where $\widetilde M_X=A_X^{-1/2}M_X A_X^{-1/2}$ has eigenvalues $\lambda_j(X)^{-1}$, so $\Tr(\calR_X(z)^2)=\sum_j (\lambda_j(X)-z)^{-2}$, converging absolutely and uniformly on $\Gamma_H$. Because $(A_X-zM_X)^{-1}$ exists along $\Gamma_H$ for all real $\|X\|_\C<c/(1+H)$, no eigenvalue $\lambda_j(X)$ crosses $\Gamma_H$, so the eigenvalues enclosed by $\Gamma_H$ are precisely those with $\lambda_j(X)>H$. Since the residue of $e^{-tz}(\lambda-z)^{-2}$ at $z=\lambda$ is $-te^{-t\lambda}$, termwise residue integration reproduces $\sum_{\lambda_j(X)>H}e^{-t\lambda_j(X)}$. For real $t>0$ on $\Gamma_H$ we have $\Re(tz)=t(H+v\cos\theta)$, giving \eqref{eq:tail-disks} by integration in $v$. For $|t-t_0|<t_0/2$ we have $|t|\ge t_0/2$ and
\[
  \Re(tz)\ge \tfrac12t_0H+t_0(\cos\theta-\tfrac12)v.
\]
The coefficient of $v$ is positive by our choice of $\theta$. The same integral therefore converges locally uniformly in both complex variables and gives the asserted bound with $t_0/2$ in place of $t$.
\end{proof}

Taking $H=0$ in Lemma~\ref{lem:tail-disks} shows that $\Theta_X(t)=T_0(X,t)$ is real-analytic on a single uniform ball around $0\in E$ for all $t>0$. Moreover, for each fixed $k\ge0$, Cauchy's estimates on $T_H(\cdot,t)$ show that the $k$-th Taylor polynomial $\Jet_k \Theta_X(t)$ at $X=0$ is the limit as $H\to\infty$ of the $k$-jets of the finite cluster sums $\sum_{\Lambda<H}\Phi_{\Lambda,X}(t)$. Write $T_f(X):=\sum_{j=1}^\infty f(\lambda_j(X))$ for $f\in C_c^\infty((0,\infty))$.

\begin{lemma}[Equivalence of heat jets and cluster jets]\label{lem:heatspan}
Fix $k\ge0$ and any nonempty open interval $I\subset(0,\infty)$. The linear span of $\{\Jet_k\Theta_X(t):t\in I\}$ contains $\Jet_k T_f$ for every $f\in C_c^\infty((0,\infty))$, and contains the $k$-jets of all power sums $\sum_{j\in I_\Lambda}(\lambda_j(X)-\Lambda)^r$ ($0\le r\le k$) in each fixed cluster $\Lambda\in\Spec(R_n)$. Conversely, every $\Jet_k\Theta_X(t)$ ($t>0$) lies in the algebra generated by the $k$-jets of finitely many cluster coefficients.
\end{lemma}

\begin{proof}
Suppose a linear functional $\ell$ on $k$-jets at $0\in E$ annihilates $\Jet_k\Theta_X(t)$ for all $t\in I$. By analyticity in $t$ (Lemma~\ref{lem:tail-disks} at $H=0$), $\ell(\Jet_k\Theta_X(t))=0$ for all $t>0$. Fix a reference gap $H$. Because $\Theta_X(t)-T_H(X,t)=\sum_{\Lambda<H}\Phi_{\Lambda,X}(t)$ as a germ at $0$, expanding $\exp(-t(\lambda_j(X)-\Lambda))$ through order $k$ and using $\lambda_j(X)-\Lambda=O(\|X\|)$ for $j\in I_\Lambda$ (by form comparison) shows that the Taylor expansion of $\Phi_{\Lambda,X}(t)$ through order $k$ is
\[
  e^{-\Lambda t}\sum_{r=0}^k \frac{(-t)^r}{r!}\Jet_k\!\Bigl(\sum_{j\in I_\Lambda}(\lambda_j(X)-\Lambda)^r\Bigr).
\]
Each power sum $\sum_{j\in I_\Lambda}(\lambda_j(X)-\Lambda)^r$ is an analytic germ at $0$, being a polynomial in the coefficients of $p_{\Lambda,X}$. Meanwhile, Cauchy's estimate applied to \eqref{eq:tail-disks} gives $\ell(\Jet_k T_H(\cdot,t))=O_{H,k}(e^{-Ht})$ for $t\ge1$. Thus
\[
  \sum_{\Lambda<H} e^{-\Lambda t} q_\Lambda(t)=O_{H,k}(e^{-Ht}) \qquad (t\ge1),
\]
where each $q_\Lambda(t)$ is a polynomial of degree at most $k$. In a finite sum with distinct exponents below $H$, no first nonzero polynomial can decay like $O(e^{-Ht})$ as $t\to\infty$; taking arbitrarily large $H$ forces $q_\Lambda\equiv0$ for every $\Lambda\in\Spec(R_n)$. Hence $\ell$ annihilates $\Jet_k\sum_{j\in I_\Lambda}(\lambda_j(X)-\Lambda)^r$ for all $\Lambda$ and $0\le r\le k$.

For $f\in C_c^\infty((0,\infty))$, choose a reference gap $H_0>\sup\supp f$. For $\|X\|$ sufficiently small, all eigenvalues $\lambda_j(X)$ with $\lambda_j(R_n)>H_0$ remain above $\sup\supp f$, so $T_f(X)=\sum_{\Lambda<H_0}\sum_{j\in I_\Lambda}f(\lambda_j(X))$ as a germ at $0$. Note that on each fixed cluster, $\sum_{j\in I_\Lambda}f(\lambda_j(X))$ is smooth in $X$: indeed, the cluster matrix $M_\Lambda(X)$ is real-analytic and symmetric for real $X$, so $\Tr f(M_\Lambda(X))=(2\pi)^{-1}\int_\R \hat f(\xi)\Tr(e^{\ii\xi M_\Lambda(X)})\,d\xi$ differentiates under the integral sign by unitarity of $e^{\ii\xi M_\Lambda(X)}$ and rapid decay of $\hat f$. Taylor-expanding $f(\lambda_j(X))$ around $\Lambda$ through order $k$ expresses $\Jet_k T_f$ as a finite linear combination of $\Jet_k\sum_{j\in I_\Lambda}(\lambda_j(X)-\Lambda)^r$ ($\Lambda<H_0$, $0\le r\le k$), which is annihilated by $\ell$. By finite-dimensional duality, this yields the first two assertions.

Conversely, for any fixed $t>0$, $\Jet_k(\sum_{\Lambda<H}\Phi_{\Lambda,X}(t))\to\Jet_k\Theta_X(t)$ as $H\to\infty$ by \eqref{eq:tail-disks} and Cauchy's estimate, and by Newton identities each $\Jet_k\Phi_{\Lambda,X}(t)$ lies in the subalgebra of $k$-jets generated by the coefficients of $p_{\Lambda,X}$. Since the subalgebra generated by the $k$-jets of all cluster coefficients inside the finite-dimensional truncated jet space is a finite-dimensional vector subspace and therefore closed, $\Jet_k\Theta_X(t)$ lies in the subalgebra generated by finitely many cluster coefficients.
\end{proof}

\subsection{Dihedral invariant generation and a finite Taylor criterion}\label{sec:ring}
Let $\calA=\R[E]^G$ be the algebra of $G$-invariant polynomials on $E$, graded by total degree, and let $\calA_+=\bigoplus_{d\ge1}\calA_d$ be its maximal ideal of polynomials with zero constant term. A class in the quotient $\calA_+/\calA_+^2$ represents an invariant polynomial modulo sums of products of two positive-degree invariants (called \emph{decomposable} invariants).

\begin{lemma}[Degree bound and analytic generation]\label{lem:noether}
Let $p_1,\dots,p_m$ be homogeneous representatives of a basis of $\calA_+/\calA_+^2$. Then:
\begin{enumerate}
\item $\deg p_j\le n$ for every $1\le j\le m$, and $m\le\binom{3n-3}{n}-1$;
\item every $G$-invariant real-analytic germ $F$ at $0\in E$ has a representation $F(X)=\Psi(p_1(X),\dots,p_m(X))$ for a function $\Psi$ real-analytic on an open neighborhood of $0$ in $\R^m$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), complexify to $E_\C$ and diagonalize the cyclic rotation subgroup $C_n\subset G=D_n$. A reflection interchanges opposite rotation weights $w$ and $-w$. On the full vertex space $(\C^2)^n$, the vectors fixed by $C_n$ satisfy $X_j=\Rot_{2\pi j/n}X_0$, forming a two-dimensional space spanned by infinitesimal dilations and infinitesimal rotations; the slice condition $\sum_j\langle X_j,J_0 V_j^0\rangle=0$ removes rotations, so the weight-$0$ subspace of $E_\C$ is one-dimensional and fixed by reflections. Thus the unique weight-$0$ linear coordinate $x_0$ on $E_\C$ is itself a degree-$1$ $D_n$-invariant. By Cziszter and Domokos~\cite[Corollary~5.6]{CD} (over $\C$, where $\operatorname{char}\C=0\nmid 2n$), the Noether number of $D_n$ is $n+1$, so every $G$-invariant polynomial of degree $>n+1$ is decomposable. Moreover, in degree $n+1$, any indecomposable invariant lies in the span of transfer sums $m+\sigma m$ of $C_n$-invariant monomials $m$, and by~\cite[Proposition~6.4, $k=1$]{CD} such a monomial can have an indecomposable transfer sum only if its weight sequence has the form $(0,a^n)$ for a generator $a\in\Z/n\Z$. Any such monomial contains the weight-$0$ variable $x_0$, so $m+\sigma m=x_0(m'+\sigma m')$ is a product of the degree-$1$ invariant $x_0$ and a degree-$n$ invariant, hence decomposable. Since complexification preserves graded dimensions, $\calA_+/\calA_+^2$ is supported in degrees $1\le d\le n$, and $m$ is bounded by the number of nonconstant monomials of degree $\le n$ in $\dim E=2n-3$ variables, namely $\binom{(2n-3)+n}{n}-1=\binom{3n-3}{n}-1$.

For (2), take complex variables $w=(w_1,\dots,w_{2n-3})$ and consider the averaged Cauchy kernel
\[
  \frac{1}{|G|}\sum_{g\in G}\frac{1}{1-w\cdot gX}.
\]
Putting this rational function over the product denominator $\prod_{g\in G}(1-w\cdot gX)$ yields a polynomial numerator and denominator whose coefficients as polynomials in $w$ are $G$-invariant polynomials in $X$ and therefore polynomials in $p=(p_1,\dots,p_m)$ of the same weighted degree (with weights $\deg p_j$). Since the denominator equals $1$ at $p=0$, for any fixed $R>0$ the resulting rational function in $(w,p)$ is holomorphic on $\{|w_j|\le R\}\times\{|p_j|<\delta_R\}$ for sufficiently small $\delta_R>0$. By Cauchy's bounds, the coefficient of $w^\alpha$ is a polynomial $Q_\alpha(p)$ satisfying $|Q_\alpha(p)|\le C_R R^{-|\alpha|}$ on $\{|p_j|<\delta_R\}$, and $Q_\alpha(p(X))$ equals $\frac{|\alpha|!}{\alpha!}$ times the orbit average of $X^\alpha$. Given any $G$-invariant real-analytic germ $F(X)=\sum_\alpha c_\alpha X^\alpha$, choose $R$ exceeding the exponential growth rate of $|c_\alpha|$; then $\Psi(p):=\sum_\alpha c_\alpha\frac{\alpha!}{|\alpha|!}Q_\alpha(p)$ converges normally on $\{|p_j|<\delta_R\}$, may be taken real on real arguments by averaging $\Psi(p)$ with $\overline{\Psi(\bar p)}$, and represents $F(X)$ by invariance.
\end{proof}

For any $G$-invariant analytic germ $F$ at $0\in E$, define its class $[F]\in\calA_+/\calA_+^2$ by taking $\Jet_n F$, subtracting its constant term $F(0)$, and projecting to $\calA_+/\calA_+^2$. By Lemma~\ref{lem:noether}(2), if $F=\Psi(p)$, then $[F]=\sum_{j=1}^m\partial_j\Psi(0)[p_j]$, because products of positive-degree invariants vanish in $\calA_+/\calA_+^2$. Hence, if a collection of invariant analytic germs spans $\calA_+/\calA_+^2$ by their classes, one can pick $m$ members $F_1,\dots,F_m$ whose Jacobian matrix $(\partial_j\Psi_i(0))$ is invertible and recover $p$ as an analytic function of $(F_1,\dots,F_m)$ by the inverse function theorem on $\R^m$ (which also shows $m$ is minimal among analytic generating sets).

By Lemma~\ref{lem:heatspan}, the linear span of the classes $[\Theta_X(t)]$ ($t\in I$) equals that of the classes of all cluster polynomial coefficients $[c_{\Lambda,r}]$. Indeed, power sums recover cluster coefficients via Newton identities, and by Lemma~\ref{lem:heatspan} each heat $n$-jet lies in the algebra of $n$-jets of finitely many cluster coefficients; on passage to $\calA_+/\calA_+^2$, products vanish, leaving a linear combination of their classes. Whenever the classes $[\Theta_X(t)]$ ($t\in I$) span $\calA_+/\calA_+^2$, the $m\times m$ determinant giving invertibility of $([\Theta_X(t_1)],\dots,[\Theta_X(t_m)])$ is a nonzero real-analytic function of $(t_1,\dots,t_m)\in (0,\infty)^m$, whose zero set has Lebesgue measure zero. Thus Theorem~\ref{thm:generation} reduces to proving that $\{[\Theta_X(t)]:t\in I\}$ spans $\calA_+/\calA_+^2$.

To turn analytic recovery of $p(X)$ into quantitative Hausdorff stability, we need the following \L ojasiewicz-type orbit comparison on the slice.

\begin{lemma}[Generator stability on the slice]\label{lem:metric}
With $p=(p_1,\dots,p_m)$ as in Lemma~\ref{lem:noether}, on a sufficiently small ball around $0$ in $E$ we have
\[
  \min_{g\in G}\|X-gY\|^n\ \le\ C\|p(X)-p(Y)\|.
\]
\end{lemma}

\begin{proof}
Decompose $E=E^G\oplus E'$ orthogonally, where $E^G$ is the one-dimensional dilation line. Its coordinate $x_0$ is a degree-$1$ invariant, and the remaining generators of $\calA$ may be taken as homogeneous generators of $\R[E']^G$, which still have degree at most $n$ by restriction. Changing generating sets alters $\|p(X)-p(Y)\|$ by bounded factors near $0$ because each list is polynomial in the other.

On $E'$, first normalize $\max(\|X\|,\|Y\|)=1$. For any unit vector $v\in E'$, the polynomial
\[
  P_v(X,Y):=\prod_{g\in G}\langle v,X-gY\rangle
\]
is $G$-invariant in $Y$, so its coefficients when expanded in $(v,X)$ are polynomials in $p(Y)$. Since $P_v(X,X)=0$, we have $|P_v(X,Y)|\le C\|p(X)-p(Y)\|$ uniformly over normalized pairs and unit vectors $v$. By compactness of the unit sphere in $E'$ and avoidance of the finite union of hyperplanes $(X-gY)^\perp$ (for $X\ne gY$), we can choose $v$ so that $|\langle v,X-gY\rangle|\ge c\|X-gY\|$ for all $g\in G$ simultaneously, where $c>0$ depends only on $\dim E'$. (Indeed, at each nonzero tuple of directions $(u_1,\dots,u_{|G|})$ on the unit sphere, some $v$ avoids all $u_i^\perp$; by continuity and compactness of $(S(E'))^{|G|}$, $\inf_{u_1,\dots,u_{|G|}}\sup_{\|v\|=1}\min_i|\langle v,u_i\rangle|=c>0$.)

Next, we claim that at most $n$ of the $2n$ numbers $\|X-gY\|$ ($g\in G$) can simultaneously lie below some fixed $\eta_0>0$, uniformly over normalized pairs $\max(\|X\|,\|Y\|)=1$ in $E'$. Otherwise, by compactness a limiting normalized pair $(X_*,Y_*)$ would satisfy $X_*=gY_*$ for $n+1$ distinct elements $g\in G$; then $X_*\ne0$ would have stabilizer of size at least $n+1$ in $G=D_n$, forcing $\Stab_G(X_*)=G$ and $X_*\in E'\cap E^G=\{0\}$, a contradiction. Thus at least $n$ factors in $\prod_g\|X-gY\|$ are bounded below by $\eta_0$, giving $\min_{g\in G}\|X-gY\|^n\le C'\|p(X)-p(Y)\|$ on normalized pairs.

Finally, for arbitrary nonzero $(X,Y)$ in the unit ball of $E'$, set $r=\max(\|X\|,\|Y\|)\le 1$ and apply the normalized inequality to $(X/r,Y/r)$. Because each generator on $E'$ is homogeneous of degree $d_j\le n$, scaling down multiplies the $j$-th component by $r^{d_j}\ge r^n$, yielding $\min_g\|X-gY\|^n\le C'\|p(X)-p(Y)\|$. Reinstating the linear coordinate on $E^G$ gives $\|X_0-Y_0\|^n\le C|x_0(X)-x_0(Y)|$ near $0$ and completes the proof.
\end{proof}

Combining Lemmas~\ref{lem:slice-metric}, \ref{lem:noether}, and \ref{lem:metric} immediately gives our finite Taylor criterion separating pairs of polygons near $R_n$.

\begin{proposition}[Finite Taylor criterion for two polygons]\label{prop:criterion}
Fix $n\ge3$ and a nonempty open interval $I\subset(0,\infty)$. Suppose that the classes $\{[\Theta_X(t)]:t\in I\}$ span $\calA_+/\calA_+^2$. Then there exist $m$ distinct times $t_1,\dots,t_m\in I$, a neighborhood of $R_n$ in $\calP_n$, and a constant $C>0$ such that
\[
  d(P_X,P_Y)^n\ \le\ C\max_{1\le j\le m}|\Theta_X(t_j)-\Theta_Y(t_j)|
\]
for all $P_X,P_Y$ in that neighborhood.
\end{proposition}

\begin{proof}
Pick $t_1,\dots,t_m\in I$ whose classes $[\Theta_X(t_j)]$ form a basis of $\calA_+/\calA_+^2$. By Lemma~\ref{lem:noether}(2) and the inverse function theorem, $p(X)$ is an analytic function of $(\Theta_X(t_1),\dots,\Theta_X(t_m))$ on an open neighborhood of the reference data in $\R^m$. On a smaller closed ball, its derivative is uniformly bounded, so $\|p(X)-p(Y)\|\le C\max_{1\le j\le m}|\Theta_X(t_j)-\Theta_Y(t_j)|$. Applying Lemmas~\ref{lem:metric} and~\ref{lem:slice-metric} gives the inequality; note that the mean value bound holds even when $\|p(X)-p(Y)\|$ is arbitrarily small relative to $\|X\|$ and $\|Y\|$.
\end{proof}

\section{Brownian-bridge Minkowski erosion and polygonal heat jets}\label{sec:erosion}

To extract geometric information from the short-time asymptotics of $\Theta_K(t)$ without assuming boundary smoothness on $K$ and without differentiating asymptotic formulas in the time variable, we express the Dirichlet heat trace as the expected area of a Minkowski erosion by a scaled Brownian bridge hull.

Let $B(u)$ ($0\le u\le 1$) be a standard planar Brownian bridge from $0$ to $0$, whose two coordinates are independent one-dimensional bridges of covariance $\min(u,v)-uv$, and let $H:=\conv B([0,1])$ be its convex hull. Set $s=\sqrt{2t}$. For compact convex sets $K,L\subset\R^2$, write the Minkowski erosion
\[
  K\ominus L:=\{x\in\R^2:\ x+L\subset K\}.
\]

\begin{lemma}[Brownian-bridge erosion formula]\label{lem:erosion}
For every planar convex body $K$ and every $t>0$,
\begin{equation}\label{eq:erosion}
  4\pi t\,\Theta_K(t)=\EE|K\ominus \sqrt{2t}\,H|.
\end{equation}
\end{lemma}

\begin{proof}
Because $sB(u)=\sqrt{2t}\,B(u)$ has the law of standard planar Brownian motion at time $2t$ (with generator $\frac{1}{2}\Delta$, matching the heat semigroup $e^{t\Delta}$ of the Laplacian $\Delta$) conditioned to return to $0$ at $u=1$, the free diagonal heat kernel $(4\pi t)^{-1}$ multiplied by the survival probability gives the Dirichlet diagonal heat kernel $p_{K^\circ}(t,x,x)=(4\pi t)^{-1}\PP(x+sB([0,1])\subset K^\circ)$ for every $x\in K^\circ$; rigorously, approximate $K^\circ$ from the inside by smooth bounded domains $D_m\uparrow K^\circ$ (where domain monotonicity and density of $C_c^\infty(K^\circ)$ in $H_0^1(K^\circ)$ give $\lambda_j(D_m)\downarrow\lambda_j(K)$ and $p_{D_m}(t,x,x)\uparrow p_{K^\circ}(t,x,x)$ by monotone convergence, while compactness of $B([0,1])$ gives $\{x+sB\subset D_m\}\uparrow\{x+sB\subset K^\circ\}$; see~\cite{MP}). Integrating $x$ over $K^\circ$ yields
\[
  4\pi t\,\Theta_K(t)
  = 4\pi t\int_{K^\circ} p_{K^\circ}(t,x,x)\,dx
  = \EE\bigl|\{x\in K^\circ:\ x+sB([0,1])\subset K^\circ\}\bigr|.
\]
By convexity of $K$, $x+sB([0,1])\subset K$ if and only if $x+sH\subset K$, i.e., $x\in K\ominus sH$. Since $K\ominus sH$ is convex, any $x\in K\ominus sH$ whose translate $x+sH$ touches $\partial K$ lies on $\partial(K\ominus sH)$, which has Lebesgue measure zero (including when $(K\ominus sH)^\circ=\varnothing$). Taking expectations proves \eqref{eq:erosion}.
\end{proof}

For a convex polygon $P$, let $\Sigma$ be its finite set of exterior unit side normals $n_j$, with corresponding side lengths $\ell_j$ and exterior turning angles $\delta_j,\delta_{j+1}\in(0,\pi)$ at the two ends of side $j$. Define the outer polygon associated with $H$ and the normal set $\Sigma$:
\[
  W_\Sigma(H):=\bigcap_{n_j\in\Sigma}\{y\in\R^2:\ \langle y,n_j\rangle\le h_H(n_j)\},
\]
where $h_H(u)=\max_{x\in H}\langle x,u\rangle$ is the support function of $H$. Notice $h_{W_\Sigma(H)}(n_j)=h_H(n_j)$ on $\Sigma$, and $P\ominus sH=P\ominus sW_\Sigma(H)$. Whenever every side of $P$ remains strictly longer than the corresponding side of $sW_\Sigma(H)$ (allowing zero-length sides by continuity), translating each supporting line of $P$ inward by $s h_H(n_j)$ yields a polygon whose successive edge intersections give precisely the eroded polygon $P\ominus sH$, so that $P=(P\ominus sH)+sW_\Sigma(H)$ (Figure~\ref{fig:erosion}). By the planar mixed-area identity~\cite{Sch14}, $2V(P,W_\Sigma(H))=\sum_j \ell_j h_H(n_j)$, hence
\begin{equation}\label{eq:exact-quadratic}
  |P\ominus sH|=|P|-2sV(P,W_\Sigma(H))+s^2|W_\Sigma(H)|.
\end{equation}
Since $B$ is symmetric in distribution under reflection across any line, $\EE h_H(n_j)=\sqrt{\pi/8}$ (for a one-dimensional standard bridge $b$, $\EE\max b=\int_0^\infty e^{-2z^2}\,dz=\sqrt{\pi/8}$, so $s\,\EE h_H(n_j)=\sqrt{2t}\sqrt{\pi/8}=\tfrac{1}{2}\sqrt{\pi t}$). Taking expectations of the quadratic part \eqref{eq:exact-quadratic} gives
\[
  |P|-\tfrac{1}{2}\sqrt{\pi t}\,L(P)+2t\,\EE|W_\Sigma(H)|,
\]
where $L(P)=\sum_j\ell_j$ is the perimeter of $P$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=1cm,y=1cm]
  \begin{scope}[shift={(0,0)}]
    \coordinate (P0) at (2.1,0.5);
    \coordinate (P1) at (1.5,2.2);
    \coordinate (P2) at (-0.8,2.5);
    \coordinate (P3) at (-2.2,1.0);
    \coordinate (P4) at (-1.6,-1.1);
    \coordinate (P5) at (0.8,-1.3);
    \path[draw=inknavy,fill=inknavy!4,line width=1.1pt] (P0)--(P1)--(P2)--(P3)--(P4)--(P5)--cycle;
    \coordinate (Q0) at (1.62,0.52);
    \coordinate (Q1) at (1.16,1.76);
    \coordinate (Q2) at (-0.60,1.98);
    \coordinate (Q3) at (-1.66,0.88);
    \coordinate (Q4) at (-1.20,-0.74);
    \coordinate (Q5) at (0.66,-0.88);
    \path[draw=inkteal,fill=inkteal!14,line width=1.15pt] (Q0)--(Q1)--(Q2)--(Q3)--(Q4)--(Q5)--cycle;
    \draw[accentline,fill=inkrust!15] (0.2,0.3) .. controls (0.45,0.65) and (0.05,0.95) .. (-0.25,0.7)
      .. controls (-0.55,0.5) and (-0.25,0.1) .. (0.2,0.3)--cycle;
    \node[text=inkrust] at (-0.08,0.52) {\scriptsize $sH$};
    \node at (-0.1,1.35) {$P\ominus sH$};
    \node[anchor=west] at (1.7,2.05) {$P$};
    \draw[inkslate,<->,line width=.75pt] (0.28,1.89)--(0.34,2.35);
    \node[above,text=inkslate] at (0.34,2.40) {\scriptsize $s\,h_H(n_j)$};
    \node at (0,-1.85) {exact erosion $P=(P\ominus sH)+sW_\Sigma(H)$};
  \end{scope}

  \begin{scope}[shift={(7.6,0.6)}]
    \fill[inkrust!10] (0,0) circle (1.05cm);
    \draw[inkrust,dashed] (0,0) circle (1.05cm);
    \draw[accentline,fill=inkrust!22] (-0.65,-0.35)--(0.1,0.92)--(0.75,-0.15)--(-0.2,-0.78)--cycle;
    \fill[inknavy] (0,0) circle (1.5pt) node[below left] {\scriptsize $0$};
    \draw[domainline] (-2.3,0.92)--(2.3,0.92);
    \draw[domainline] (2.05,1.25)--(0.55,-1.55);
    \draw[domainline] (-2.1,1.25)--(-0.75,-1.45);
    \draw[secondaryline,line width=1.6pt] (-1.91,0.92)--(1.87,0.92);
    \draw[inkslate,<->] (0,0)--(0,1.05) node[midway,left=8pt] {\scriptsize $R_0$};
    \draw[inkslate,->] (1.42,0.92)--(1.42,1.5) node[above] {\scriptsize $n_j$};
    \draw[inkslate,->] (1.42,-0.05)--(1.95,-0.32) node[right] {\scriptsize $(\sin\delta,\cos\delta)$};
    \node[text=inkteal,above] at (-0.38,1.06) {\scriptsize face $\le R_0(M_j+M_{j+1})$};
    \node at (0,-2.45) {disk enclosure $2sR_0<a(P)$ prevents side collapse};
  \end{scope}
\end{tikzpicture}
\caption{Left: Minkowski erosion of a polygon $P$ by the scaled Brownian-bridge hull $sH$ yields a quadratic area formula whenever no edge collapses. Right: If $H$ fits in a disk of radius $R_0$, the $j$-th face of $W_\Sigma(H)$ has length at most $R_0(M_j+M_{j+1})$, so $2sR_0<a(P)$ guarantees exactness of \eqref{eq:exact-quadratic}.}\label{fig:erosion}
\end{figure}

To quantify when \eqref{eq:exact-quadratic} is exact, denote the exterior turning angles at the two ends of side $j$ by $\delta_j,\delta_{j+1}\in(0,\pi)$ and define
\begin{equation}\label{eq:cutoff-radius}
  M_j:=\max\bigl(1,\tan(\delta_j/2)\bigr),\qquad
  a(P):=\min_j\frac{2\ell_j}{M_j+M_{j+1}}.
\end{equation}
When all turns satisfy $\delta_j\le\pi/2$ (as for $R_n$ with $n\ge4$), $a(P)$ is simply the shortest side length; thus $a(R_n)=1$ for $n\ge4$ and $a(R_3)=1/\sqrt{3}$.

\begin{lemma}[Exactness radius and exponential error rate]\label{lem:poly-error}
Let $P$ be a convex polygon.
\begin{enumerate}
\item If $H$ lies in a disk of radius $R_0$ with $2sR_0<a(P)$, then \eqref{eq:exact-quadratic} holds identically.
\item Writing $E_P(t):=4\pi t\,\Theta_P(t)-|P|+\frac{1}{2}\sqrt{\pi t}\,L(P)-2t\,\EE|W_\Sigma(H)|$, we have
\[
  \limsup_{t\downarrow0} t\log|E_P(t)|\le -a(P)^2,
\]
and the same exponential decay holds uniformly on small neighborhoods of $P$ in $\calP_n$ at any slightly smaller rate $c<a(P)^2$.
\item With $\alpha_j=\pi-\delta_j$ denoting the interior angles of $P$,
\begin{equation}\label{eq:cornerC}
  C(P):=\sum_j\frac{\pi/\alpha_j-\alpha_j/\pi}{24}=\frac{\EE|W_\Sigma(H)|}{2\pi}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), translate the disk of radius $R_0$ containing $H$ to the origin and rotate so that side $j$ has outward normal $(0,1)$, with $H$ achieving its maximum ordinate $Y\in[-R_0,R_0]$ on that horizontal line (Figure~\ref{fig:erosion}). The right-neighboring side has outward normal $(\sin\delta,\cos\delta)$ with $\delta=\delta_{j+1}\in(0,\pi)$. If $\cos\delta\ge0$, its supporting constraint at ordinate $Y$ forces the right abscissa of the $j$-th face of $W_\Sigma(H)$ to be at most $\max_{x\in H} x_1\le R_0$. Otherwise $\cos\delta<0$, and using the disk bound $h_H(\sin\delta,\cos\delta)\le R_0$ gives an upper bound $(R_0-Y\cos\delta)/\sin\delta\le R_0(1-\cos\delta)/\sin\delta=R_0\tan(\delta/2)$ since $Y\le R_0$. In both cases the right abscissa is at most $R_0 M_{j+1}$; symmetrically, the left abscissa is at least $-R_0 M_j$, so the $j$-th face of $W_\Sigma(H)$ has length at most $R_0(M_j+M_{j+1})$. The corresponding face of $W_\Sigma(sH)=sW_\Sigma(H)$ thus has length at most $sR_0(M_j+M_{j+1})<\ell_j$ whenever $2sR_0<a(P)$. This proves \eqref{eq:exact-quadratic} in the stated range.

For (2), because the gaps between consecutive normals of $P$ are uniformly below $\pi$, $W_\Sigma(H)$ is bounded by $C\|B\|_\infty$, so the pathwise discrepancy between $|P\ominus sH|$ and the right-hand side of \eqref{eq:exact-quadratic} is bounded by $C(1+s^2\|B\|_\infty^2)$ and vanishes whenever $sH$ fits in a disk of diameter $<a(P)$. By Schilder's large-deviation theorem~\cite[Section~5.2]{DZ}, the rescaled Brownian motions $sW(u)=\sqrt{2t}\,W(u)$ on $[0,1]$ satisfy a large-deviation principle in the uniform topology with speed $1/t$ and rate function $I(\gamma)=\frac{1}{4}\int_0^1|\dot\gamma(u)|^2\,du$ for absolutely continuous $\gamma$ with $\gamma(0)=0$ (and $\infty$ otherwise); conditioning on $W(1)=0$ via the continuous linear map $w(u)\mapsto w(u)-uw(1)$ and $L^2$-orthogonality of $\dot w(u)-w(1)$ and $w(1)$ gives the same large-deviation principle for the scaled bridge $sB$. A loop $\gamma$ of Euclidean length $\ell$ has action $I(\gamma)\ge\ell^2/4$ by Cauchy--Schwarz and fits inside a disk of radius $\ell/4$ centered at the midpoint of the chord joining two points $\ell/2$ apart in arclength (since the sum of distances from any point on either half-loop to those two points is at most $\ell/2$). Thus any bridge whose convex hull does not fit inside a disk of diameter $d<a(P)$ has length $\ell\ge 2d$, costing action at least $d^2$. Applying the closed-set upper bound with weight $1+\|\gamma\|_\infty^2$ (justified by truncation and Gaussian tail bounds) and letting $d\uparrow a(P)$ yields $\limsup_{t\downarrow0} t\log|E_P(t)|\le -a(P)^2$, uniformly on neighborhoods where $a(P)$ stays strictly above $\sqrt{c}$.

For (3), comparing $\Theta_P(t)=|P|/(4\pi t)-L(P)/(8\sqrt{\pi t})+C(P)+O(e^{-c/t})$ with the classical polygonal heat trace expansion of van den Berg--Srisatkunarajah~\cite{vdBS} (see also~\cite[p.~4]{GM}) identifies $\EE|W_\Sigma(H)|/(2\pi)$ with $C(P)$.
\end{proof}

We can now transfer the exponential remainder bound to arbitrary Taylor coefficients in the shape parameters $X\in E$ without ever differentiating an asymptotic expansion in a real variable.

\begin{proposition}[Exponential rate for polygonal shape jets]\label{prop:polygon-jet-rate}
Let $P(s)$ be any real-analytic arc of $n$-gons passing through $P(0)=R_n$. For every integer $k\ge0$ and every $0<c<a(R_n)^2$,
\begin{equation}\label{eq:polygon-jet-rate}
  [s^k]\Theta_{P(s)}(t)=\frac{A}{t}+\frac{B}{\sqrt{t}}+C+O_c(e^{-c/t})
  \qquad (t\downarrow0),
\end{equation}
where $A$, $B$, and $C$ are the $k$-th Taylor coefficients at $s=0$ of $|P(s)|/(4\pi)$, $-L(P(s))/(8\sqrt{\pi})$, and $C(P(s))$, respectively. Consequently, for every nonempty open interval $I\subset(0,\infty)$, the $k$-jets at $0\in E$ of area, perimeter, and the corner invariant $C(P_X)$ all lie in the linear span of $\{\Jet_k\Theta_X(t):t\in I\}$.
\end{proposition}

\begin{proof}
Subtract $|P(s)|/(4\pi t)-L(P(s))/(8\sqrt{\pi t})$ from $\Theta_{P(s)}(t)$ and call the result $G_t(s)$. Fix $c<d<a(R_n)^2$. On a sufficiently small real interval $|s|\le s_0$, $a(P(s))$ stays above a constant $a_*>\sqrt{d}$, so Lemma~\ref{lem:poly-error} yields $G_t(s)-C(P(s))=O(e^{-d/t})$ uniformly for $|s|\le s_0$ (the strict margin $a_*^2>d$ absorbs the factor $1/t$). By \eqref{eq:cornerC}, $C(P(s))$ is real-analytic near $s=0$, while Lemma~\ref{lem:tail-disks} at $H=0$ implies that on a possibly smaller complex disk $|s|\le s_1$, $G_t(s)-C(P(s))$ has derivatives of every fixed order bounded by $O(t^{-2})$ as $t\downarrow0$.

To extract the $k$-th derivative in $s$, choose $m>k$ so large that $d(1-k/m)>c$, set $h=e^{-d/(mt)}$, and evaluate $G_t-C\circ P$ at the $m$ nodes $0,h,\dots,(m-1)h$ (for $t$ small enough that $(m-1)h\le s_1$). By Taylor's theorem of order $m$ and inversion of the fixed $m\times m$ Vandermonde matrix,
\[
\begin{aligned}
  \bigl|[s^k](G_t(s)-C(P(s)))\bigr|
  &\le C_m\bigl(h^{-k}e^{-d/t}+h^{m-k}t^{-2}\bigr)\\
  &= C_m\bigl(e^{-d(1-k/m)/t}+t^{-2}e^{-d(1-k/m)/t}\bigr)
  = O_c(e^{-c/t}),
\end{aligned}
\]
proving \eqref{eq:polygon-jet-rate}. Finally, if a linear functional on $k$-jets at $0\in E$ annihilates $\Jet_k\Theta_X(t)$ for all $t\in I$, then by analyticity in $t$ (Lemma~\ref{lem:tail-disks}) it annihilates $\Jet_k\Theta_X(t)$ for all $t>0$. Restricting to a finite set of lines $X=sZ$ sufficient for polarization and letting $t\downarrow0$ in \eqref{eq:polygon-jet-rate} forces the coefficients of $t^{-1}$, $t^{-1/2}$, and $1$ to vanish individually, proving the final claim by duality.
\end{proof}

\section{Diffractive wave traces and rescaled length moments}\label{sec:wave}

To extract detailed shape derivatives from the heat trace, we pass from short-time heat asymptotics to the semiclassical wave trace at fixed propagation lengths. A direct attempt to isolate individual periodic billiard paths on a perturbed polygon faces an immediate obstacle: distinct billiard words can have identical lengths at the regular polygon $R_n$ and split linearly as soon as vertices move. Rather than tracking a split wave singularity on each fixed perturbed polygon, we zoom into a neighborhood $X=hZ$ of $R_n$ at frequency scale $h^{-1}$. At that coupled scale, every path of reference length $L$ remains in a single coherent sum whose relative phases record the linearized length variations $dL_\gamma(0)Z$, and taking $Z$-Taylor coefficients isolates homogeneous moments of $dL_\gamma(0)$.

The moment calculation rests on a semiclassical trace formula for the Dirichlet Laplacian on a polygon when $r$ strict vertex diffractions may be interspersed with arbitrarily many geometric passages (including specular reflections on sides and straight traversals across corners). We establish the localized trace bound and full Dirichlet trace asymptotic first, and then deduce the moment vanishing principle.

\subsection{Metric double, strict brackets, and microlocal remainder bounds}
Let $\Omega$ be a fixed convex polygon with vertex set $\Sigma$. Let $X$ be the metric double of $\Omega$, obtained by gluing two copies of $\Omega$ along their edges with opposite orientations. Away from $\Sigma$, $X$ is a flat surface, while each vertex of interior angle $\omega$ becomes a cone point of total angle $2\omega$. Let $H$ denote the Friedrichs extension of the Laplacian on $X\setminus\Sigma$, put $P=\sqrt{H}$ and $U(t)=e^{-\ii tP}$, and let $J$ be pullback by the sheet-exchange involution on $X$. Odd extension by $1/\sqrt{2}$ on each sheet identifies the Dirichlet Laplacian $-\Delta_\Omega^D$ with the restriction of $H$ to the $J$-odd subspace ($Jf=-f$).

At a cone point of angle $2\omega$, a vertex passage between an incoming ray and an outgoing ray (both measured outward from the tip) is \emph{geometric} if the two ray angles differ by $\pm\pi$ modulo $2\omega$, and \emph{strictly diffractive} otherwise. Set
\begin{equation}\label{eq:angularweight}
  S_{2\omega}(x):=\frac{\sin(\pi^2/\omega)}{2\omega\bigl(\cos(\pi^2/\omega)-\cos(\pi x/\omega)\bigr)},
  \qquad
  D_\omega(x,y):=S_{2\omega}(x-y)-S_{2\omega}(x+y),
\end{equation}
where for $D_\omega$ both angles $x,y$ are measured from the same bounding side of the polygonal wedge. Note that when $\pi/\omega\notin\Z$ (which holds whenever $\omega\in(\pi/2,\pi)$, in particular near $R_n$ for all $n\ge5$), $\sin(\pi^2/\omega)\ne0$ and $S_{2\omega}(x)$ has simple poles precisely at $x\equiv\pm\pi\pmod{2\omega}$. A polygonal vertex joint is \emph{strict on both sheets} if neither $x-y$ nor $x+y$ is congruent to $\pm\pi$ modulo $2\omega$. Thus neither choice of relative sheet produces a geometric passage. When $\pi/\omega\notin\Z$, this is equivalent to avoiding the poles of $S_{2\omega}$. The geometric definition also applies when $\pi/\omega\in\Z$ and the apparent singularities are removable.

We consider traces of finite products of propagators $U(t)$ ($t\ge0$), smooth spatial cutoffs constant near each tip, order-$0$ semiclassical pseudodifferential cutoffs supported on fixed compact subsets of smooth charts with uniform $S^0$ symbol bounds, a spectral band $\chi(hP)$ with $\chi\in C_c^\infty((0,\infty))$, and an optional sheet-exchange twist $J^e$ ($e\in\{0,1\}$) at closure. Call a single propagation interval of duration $s>0$ a \emph{strict bracket} if:
\begin{itemize}
\item its input and output are cut off near smooth points in fixed annuli $0<r_0\le r\le r_1$ around the same tip;
\item the duration $s$, with a fixed margin, is short enough by finite propagation speed to identify the cosine kernel between these supports with that on the infinite Euclidean cone of angle $2\omega$;
\item at the reference endpoint pair the radii sum to $s$ and the angular pair is strict, and the endpoint neighborhoods are chosen small enough that this strict gap persists and every direct (non-diffractive) front misses time $s$ (since the finitely many direct lengths between the reference pair are strictly less than $r+r'=s$).
\end{itemize}
The duration bound automatically excludes arrivals from outside the cone chart.

\begin{lemma}[Remainder estimate from short strict passages]\label{lem:mixed-two-strict}
If a cyclic product of the above form contains $k\ge2$ strict brackets with disjoint interiors, then for every $\delta>0$ its trace satisfies
\[
  \Tr = O_\delta(h^{k/2-1-\delta}).
\]
Tips may repeat, and no hypothesis is placed on the number or type of diffractions occurring between the chosen brackets.
\end{lemma}

\begin{proof}
Commuting spectral multipliers through the propagators and inserting successively nested smooth frequency cutoffs $\widetilde\chi(hP)$ equal to $1$ on a neighborhood of the preceding band writes the trace, up to $O(h^\infty)$, in the form
\[
  \Tr\bigl((A_k D_k)\cdots(A_1 D_1)\bigr),
  \qquad
  D_i:=f_i^+ U(s_i)\chi_i(hP)f_i^-,
\]
where $A_i$ connects $D_i$ to $D_{i+1}$ in cyclic order, $f_i^\pm$ are auxiliary spatial cutoffs equal to $1$ on the endpoint supports, $\chi_i\in C_c^\infty((0,\infty))$, and each $A_i$ is a bounded product of intervening propagators, cutoffs, and possibly $J$. Indeed, for an interior pseudodifferential or smooth spatial cutoff $F$, $(1-\widetilde\chi(hP))F\chi(hP)=[F,\widetilde\chi(hP)]\chi(hP)$ (since $\chi\widetilde\chi=\chi$). In a smooth chart this off-band commutator is $O(h^\infty)$ in operator norm by ordinary symbol calculus (using even cosine inversion of each smooth spectral cutoff and finite propagation speed to discard times exceeding a small constant); the same holds for a spatial multiplier constant near each vertex by subtracting the constant locally (where the commutator kernel vanishes near the diagonal) and noting that separated pairs are negligible by finite speed. Each retained band $\chi_i(hP)$ has rank $O(h^{-2})$ by Neumann bracketing on a fixed triangulation and affine comparison with right isosceles triangles, so operator-norm $O(h^\infty)$ errors are $O(h^\infty)$ in trace norm once a genuine finite-rank band is kept in every error product. The twist $J$ commutes with $P$ and may be moved past cutoffs by conjugation.

\medskip\noindent\emph{Local cone kernels.}
Writing $x$ for the outgoing variable and $y$ for the incoming one, each strict bracket kernel has the oscillatory representation
\begin{equation}\label{eq:strict-dyadic-angular}
  D_i(x,y)=h^{-1}\int_0^\infty e^{\ii(r_i(x)+r_i(y)-s_i)\rho/h}
  b_i(x,y,\rho;h)\,d\rho + O_{C^\infty}(h^\infty),
\end{equation}
where $b_i$ is uniformly smooth in space and frequency with $\rho$ supported in a compact subinterval of $(0,\infty)$, and apart from the spatial cutoffs $f_i^\pm$,
\begin{equation}\label{eq:principal-local}
  b_i(x,y,\rho;h)=\frac{\chi_i(\rho)}{2\pi\sqrt{RR'}}\,S_{2\omega}(\psi)+O(h)
\end{equation}
in every $C^m$ norm, with $R=r_i(x)$, $R'=r_i(y)$, and $\psi$ the angular difference. This is the flat-cone specialization of~\cite[Corollary~2.3]{FW} and~\cite[Proposition~B.1]{FHH}; we verify the exact sign and normalization directly since they enter at every passage.

For $\rho>0$ the spectral theorem gives the distributional identity $\int_\R \cos(tP)e^{\ii t\rho/h}\,dt=\pi h\,\delta(hP-\rho)$. Integrating against the smooth frequency cutoff and evaluating at time $s_i$ gives
\[
  \int_\R \cos(tP)\left(\frac{1}{\pi h}\int_0^\infty e^{-\ii(s_i-t)\rho/h}\chi_i(\rho)\,d\rho\right)dt
  = U(s_i)\chi_i(hP).
\]
By rapid Fourier decay in $t$ away from $s_i$, a smooth tail $g_h(t)$ supported away from $s_i$ satisfies
\[
  \Bigl\|(1+H)^m\int_\R g_h(t)\cos(tP)\,dt\,(1+H)^m\Bigr\|
  \le \|(1-\partial_t^2)^{2m}g_h\|_{L^1} = O_m(h^\infty)
\]
via the spectral theorem and integration by parts; local Sobolev embedding on the smooth annuli gives the same decay in every $C^m$ norm, so finite speed reduces the kernel near $t=s_i$ to the flat cone of angle $2\omega$. Set $\kappa:=\omega/\pi$, $\phi_\pm:=(\pi\pm\psi)/\kappa$, and $u:=(t^2-(R+R')^2)/(2RR')$. Near the diffracted front $t=R+R'$, the direct geometric terms of $\sin(tP)/P$ are smooth by strictness, while substituting $\cosh s=1+uv$ in~\cite[(3.16)]{BFM} leaves the singular term
\[
  -\frac{\ind_{u>0}}{4\pi^2\kappa\sqrt{2RR'}}\int_0^1 \sum_{\pm}
  \frac{\sin\phi_\pm}{\cosh(s/\kappa)-\cos\phi_\pm}\,
  \frac{dv}{\sqrt{v(1-v)(2+uv)}}.
\]
The integral factor multiplying $\ind_{u>0}$ is smooth up to $u=0$ since $\cosh(s/\kappa)$ is smooth in $uv$ and the denominators stay bounded away from zero. At $u=0$ ($s=0$), the angular sum evaluates to $\sum_\pm \cot(\phi_\pm/2)=-4\omega S_{2\omega}(\psi)$ (and in~\cite[(B.14)]{FHH}, for cone angle $2\omega$, the sine denominator product $\sin(\frac{\pi}{2\omega}(\pi-\psi))\sin(\frac{\pi}{2\omega}(\pi+\psi))=\frac{1}{2}(\cos(\pi\psi/\omega)-\cos(\pi^2/\omega))$ yields the same sign and factor), while $\int_0^1 (v(1-v)\cdot 2)^{-1/2}\,dv=\pi/\sqrt{2}$. Hence $\sin(tP)/P$ jumps by $+S_{2\omega}(\psi)/(2\sqrt{RR'})$ across $t=R+R'$. Differentiating in $t$ produces a singular term $\frac{S_{2\omega}(\psi)}{2\sqrt{RR'}}\delta(t-R-R')$ in $\cos(tP)$, whose convolution against $(\pi h)^{-1}e^{-\ii(s_i-t)\rho/h}\chi_i(\rho)$ gives phase $\exp(\ii(R+R'-s_i)\rho/h)$ and amplitude $\frac{\chi_i(\rho)}{2\pi\sqrt{RR'}}S_{2\omega}(\psi)$. Shifting $t$ by $R+R'$ and integrating by parts in $t$ on the smooth residual step for $t>R+R'$ gives the $O(h)$ symbol remainder in \eqref{eq:principal-local}, establishing \eqref{eq:strict-dyadic-angular}.

\medskip\noindent\emph{Angular windows and trace bounds.}
Set $a:=h^{1/2-\epsilon}$ with $0<\epsilon<\min(\delta/k,1/4)$. We will insert smooth angular cutoffs $w_i^\pm$ at each bracket endpoint, supported in a union of boundedly many intervals of length $O(a)$ with $\partial^m w_i^\pm=O_m(a^{-m})$. Integrating by parts in $\rho$ bounds \eqref{eq:strict-dyadic-angular} by $C_N h^{-1}(1+|r_i(x)+r_i(y)-s_i|/h)^{-N}$. Integrating the square first in one radial variable and then over the two angular intervals of length $O(a)$ yields the Hilbert--Schmidt bound below, while integrating the absolute value in either variable costs $O(h)$ radially and $O(a)$ angularly, giving the $L^2$ operator bound by Schur's test:
\begin{equation}\label{eq:strict-window-norms}
  \|w_i^+ D_i w_i^-\|_{\mathrm{HS}}\le C a h^{-1/2},
  \qquad
  \|w_i^+ D_i w_i^-\|_{L^2\to L^2}\le C a.
\end{equation}

To construct the angular centers for $w_i^+$, develop the outgoing chart at the $i$-th bracket with its cone point at the origin. Choose a word-length bound covering the total intervening time $T$ of $A_i$, both end annuli, and a fixed margin. Collect the developed vertex images from all edge-crossing words up to this length bound, including all vertices of each reached tile, neighboring tiles, and all developed images of the next bracket's tip under every terminal chart identification (taking into account any sheet-exchange twist $J$, which merely changes the terminal chart). By the short-flight finiteness argument (consecutive arbitrarily short flights between polygon sides must stay near a common vertex, and unfolding a wedge bounds any such run since the polar angle along a straight line varies by at most $\pi$, while all non-corner flights have a positive lower bound), only finitely many smooth ray classes occur up to a first tip hit, so this list of vertex images is finite (a ray tangent to a side seam away from vertices simply remains a straight ray in a smooth chart). Let $w_i^+=1$ within angular distance $a$ of the direction $v/|v|$ of every listed image $v$ with $|v|\ge r_0/2$, and $w_i^+=0$ farther than $2a$ from all of them. For $w_i^-$, apply the identical construction to the reversed development of the preceding interval $A_{i-1}$. No lower bound on separation between centers is required (overlapping cutoffs may simply be combined by multiplying complementary cutoffs). In particular, for any point $x$ in the initial annulus at angular distance $\ge a/2$ from every listed center, the ray $x+t\frac{x}{|x|}$ ($t\ge0$) misses every listed vertex image by at least $ca$ (images with $|v|<r_0/2$ lie behind $x$, and for forward projections the sine of the angle provides the $ca$ gap), and the same holds if the direction deviates by at most $c'a$ for small fixed $c'$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=1cm,y=1cm]
 \begin{scope}[shift={(0,0)}]
   \fill[inkrust!13] (5:1.4) arc[start angle=5,end angle=15,radius=1.4]
     --(15:2.35) arc[start angle=15,end angle=5,radius=2.35]--cycle;
   \fill[inkrust!13] (-22:1.4) arc[start angle=-22,end angle=-12,radius=1.4]
     --(-12:2.35) arc[start angle=-12,end angle=-22,radius=2.35]--cycle;
   \foreach \d in {1.4,2.35}{
      \draw[inkslate!70] (-30:\d) arc[start angle=-30,end angle=46,radius=\d];
   }
   \draw[inkrust,densely dashed] (0,0)--(10:6.1);
   \draw[inkrust,densely dashed] (0,0)--(-17:4.7);
   \foreach \a/\d in {10/6.1,-17/4.7}{\fill[inkrust] (\a:\d) circle (2pt);}
   \fill[inknavy] (0,0) circle (2.2pt) node[below left=1.5pt] {$o$};
   \fill[inkteal!10] (0:1.5)--(0:6.7)--(6.7,-.25)--(1.5,-.25)--cycle;
   \draw[secondaryline,-{Stealth[length=2mm]}] (0,0)--(6.65,-.15);
   \node[above] at (4.5,1.25) {images of tips};
   \node[below] at (5.7,-.3) {free propagation};
   \draw[inkrust,thin] (1.45,1.54)--(10:2);
   \node[above,fill=white] at (1.45,1.54) {retained window};
 \end{scope}
 \begin{scope}[shift={(8.1,0)}]
   \fill[inknavy] (0,0) circle (2pt) node[below=3pt] {$o$};
   \fill[inknavy] (5.4,0) circle (2pt) node[below=3pt] {$o'$};
   \draw[domainline] (0,0)--(5.4,0);
   \draw[inkslate,dashed] (2,0)--(2,1.25) node[midway,right] {$z$};
   \draw[secondaryline] (0,0)--(2,1.25)--(5.4,0);
   \fill[inkteal] (2,1.25) circle (1.9pt);
   \draw[inkslate,<->] (0,-.7)--(2,-.7) node[midway,below] {$s$};
   \draw[inkslate,<->] (2,-.7)--(5.4,-.7) node[midway,below] {$\ell-s$};
   \node at (2.7,1.77) {one smooth cut};
 \end{scope}
\end{tikzpicture}
\caption{Left: A wave packet outside the retained angular windows of width $O(a)$ misses every developed vertex image and next-tip image by at least $ca$, propagating smoothly across $A_i$. Right: On a smooth segment between visits, the broken path length through an intermediate cut has positive transverse Hessian $\ell/[s(\ell-s)]$.}\label{fig:propagate}
\end{figure}

\medskip\noindent\emph{Discarding unmatched angular complements.}
Taking $A=A_1$ by cyclic symmetry, we claim that
\begin{equation}\label{eq:far-angular}
  D_2 A(1-w_1^+)D_1 = O_{L^2\to L^2}(h^\infty),
\end{equation}
allowing any allowed cutoff or angular multiplier at the input of $D_2$. Resolve the identity on the outgoing chart of $D_1$ using coherent packets
\[
  g_{x,\xi}(z):=h^{-1/2}g\bigl((z-x)/\sqrt{h}\bigr)e^{\ii(z-x)\cdot\xi/h},
  \qquad (2\pi h)^{-2}\,dx\,d\xi,
\]
where $g\in C_c^\infty(\R^2)$ is real with $\int g^2=1$ (extended by zero to a slightly enlarged chart). In the inner product against $(1-w_1^+)D_1$, since $\sqrt{h}=o(a)$, only packet centers $x$ at angular distance at least $a/2$ from the direction list need be retained, and likewise only momenta satisfying $|\xi-\rho\,dr_1(x)|\le c'' a$ for some $\rho$ in the frequency band of $\chi_1$ (with $c''>0$ small and fixed): outside this set, the phase gradient in $z$ has size $\ge ca$, so integration by parts gains $\sqrt{h}/a$ and $h/a^2$ at each step (even with derivatives of $w_1^+$, and gains $\langle\xi\rangle^{-N}$ for large $|\xi|$), giving $O(h^\infty)$ operator norm from input $L^2$ after integrating over $(x,\xi)$.

For each retained center $(x,\xi)$, follow the straight ray $p(t)$ starting at $x$ in direction $\nu=\xi/|\xi|$ over total time $T$ (conjugating any $J$ to the end). By construction of the finite direction list, $d(p(t),\Sigma)\ge c_0 a$ for all $0\le t\le T$. Since the injectivity radius of $X\setminus\Sigma$ at $p$ is bounded below by $c_X\min(1,d(p,\Sigma))$ (by dilation and compactness on each unit cone circle, and compactness away from tips), parallel transporting an orthonormal frame $E_t$ along $p$ yields isometric injective disks $\Phi_t(w):=\exp_{p(t)}(E_t w)$ ($|w|<4ba$, $b>0$ small and fixed) whose coordinates in a common flat chart for nearby times are $x+t\nu+w$.

First propagate the packet $g_{x,\xi}$ in $\R^2$: in the moving Fourier variable $\eta$, its multiplier is $\exp\{-\ii t(|\xi+\sqrt{h}\,\eta|-|\xi|-\sqrt{h}\,\eta\cdot\nu)/h\}$. Inserting a smooth cutoff $\psi$ equal to $1$ on a slightly enlarged momentum annulus changes the packet by $O_{L^2}(h^\infty)$, renders all $\eta$-derivatives polynomially bounded uniformly for bounded $t$, and keeps the moving envelope uniformly Schwartz (hence $O(h^\infty)$ in all derivatives outside any fixed positive multiple of $a$ around the moving center $X_t=x+t\nu$). Pulling back via $\Phi_t$ with a cutoff $\eta_0(w/(ba))$ ($\eta_0\equiv1$ near $0$, supported in $|w|<1$) produces an approximate solution $v(t,\Phi_t(w)):=\eta_0(w/(ba))u(t,x+t\nu+w)$ satisfying $\|(\partial_t^2+H)v(t)\|_2=O(h^\infty)$. Truncating the initial envelope within $ba/4$ and comparing $\psi(hP)$ and $P\psi(hP)$ with their planar counterparts via cosine inversion (physical times $>ba/4$ cost $O_N(h^{-1}(h/a)^N)$) matches the initial position and velocity on $X$ to $O_{L^2}(h^\infty)$. For the velocity estimate, write $e=(1-\psi(hP))g$ with $g$ the smoothly truncated initial packet. Then $\|e\|_2=O(h^\infty)$ and $\|He\|_2=O(h^{-2})$ by the local derivative bounds on $g$, so $\|Pe\|_2^2\le\|e\|_2\|He\|_2=O(h^\infty)$. Duhamel's formula with $\|\sin(tP)/P\|\le |t|$ shows that $A$ transports $g_{x,\xi}$ to $O_{L^2}(h^\infty)$ into a packet centered at $X_T=x+T\nu$ with momentum $\xi$ and uniformly Schwartz envelope on scale $\sqrt{h}$. Intervening spectral and pseudodifferential cutoffs in $A$ are handled identically by local cosine inversion and symbol evaluation along $(x+t\nu+\sqrt{h}z,\xi+\sqrt{h}\eta)$.

Finally, pairing this terminal packet against the incoming phase of $D_2$ in \eqref{eq:strict-dyadic-angular} produces a phase gradient $\xi+\rho\,dr_2(y)$ in the same development. On $|y-X_T|\le c_2 a$ (for sufficiently small $c_2>0$), this gradient has norm at least $c_1 a$: otherwise the incoming tip's developed image $v=y-r_2(y)\nabla r_2(y)$ would lie within $(c_2+Cc_1)a$ of $x+(T+r_2(y))\nu$, contradicting the angular avoidance of the finite direction list (Figure~\ref{fig:propagate}, left). Integration by parts in $y$ therefore gives $O(h^\infty)$, establishing \eqref{eq:far-angular} (since the packet measure and coefficient norms grow at most polynomially in $h^{-1}$). For an incoming complement $w_i^+ D_i(1-w_i^-)$, taking the $L^2$-transpose (using reality of the Laplacian, so $U(t)^T=U(t)$) reverses the direction list and applies \eqref{eq:far-angular}.

Decomposing every bracket as $D_i=w_i^+ D_i w_i^- + (1-w_i^+)D_i + w_i^+ D_i(1-w_i^-)$, every term with a complement is $O(h^\infty)$ in trace norm by \eqref{eq:far-angular} and the polynomial rank $O(h^{-2})$ of the remaining band-cut brackets. The surviving product $\Tr\bigl(\prod_{i=k}^1 A_i w_i^+ D_i w_i^-\bigr)$ contains two Hilbert--Schmidt factors and $k-2$ bounded operators, so \eqref{eq:strict-window-norms} bounds its trace norm by $C(ah^{-1/2})^2 a^{k-2}=C h^{k/2-1-k\epsilon}<C h^{k/2-1-\delta}$.
\end{proof}

\subsection{Full Dirichlet wave trace for mixed paths}
Fix an integer $r\ge1$ and a length $L>0$ on a convex polygon $\Omega$ whose interior angles all belong to $(\pi/2,\pi)$. A closed geodesic of length $L$ on the metric double $X$ is permitted to close up to $J^e$ ($e\in\{0,1\}$), with covectors matched by $J^e$ at a smooth origin. Suppose that for \emph{both} closing conditions $e=0,1$, every length-$L$ closed path on $X$ with at most $r$ strict diffractions has \emph{exact} vertex count $r$, all strictly diffractive. Write $\calR_L$ for the set of their physical projections onto $\Omega$, counted as oriented closed billiard words modulo cyclic shift of origin (a reverse path is counted separately exactly when it is distinct modulo cyclic shift). Assume each $\gamma\in\calR_L$ satisfies:
\begin{enumerate}
\item $\gamma$ is primitive as an oriented physical path (for instance, if its successive vertex-to-vertex segments have pairwise distinct lengths or distinct itinerary labels);
\item at every vertex visit along $\gamma$, both arriving and departing rays lie in the interior of the polygon, and both relative sheet choices give strict diffraction.
\end{enumerate}
By the short-flight finiteness argument (Section~\ref{sec:twists}), $\calR_L$ is finite. Along $\gamma\in\calR_L$, label the visits $v_1,\dots,v_r$ in cyclic order (allowing repeated vertices), write $\ell_j$ for the length from $v_j$ to $v_{j+1}$, $q_\gamma$ for the total number of ordinary side reflections, $\omega_j\in(\pi/2,\pi)$ for the polygon interior angle at $v_j$, and $\alpha_j,\beta_j\in(0,\omega_j)$ for the two outward ray angles at $v_j$ measured from the same side. With $D_{\omega_j}(\alpha_j,\beta_j)=S_{2\omega_j}(\alpha_j-\beta_j)-S_{2\omega_j}(\alpha_j+\beta_j)$ as in \eqref{eq:angularweight}, put
\begin{equation}\label{eq:observable}
  W_\gamma:=(-1)^{q_\gamma}\prod_{j=1}^r\frac{D_{\omega_j}(\alpha_j,\beta_j)}{\sqrt{\ell_j}},
  \qquad
  I_{\chi,r}:=\int_0^\infty\chi(\rho)\rho^{-r/2}\,d\rho.
\end{equation}

\begin{proposition}[Dirichlet wave trace with mixed passages]\label{prop:full-mixed-trace}
Let $P_D=\sqrt{-\Delta_\Omega^D}$ on a convex polygon $\Omega$ with all interior angles in $(\pi/2,\pi)$. Under the above hypotheses, for every $\chi\in C_c^\infty((0,\infty))$ and every $\delta>0$,
\begin{equation}\label{eq:multiple-strict-full}
  \Tr\!\left(\chi(hP_D)e^{-\ii LP_D}\right)
  =(2\pi h)^{r/2-1} e^{\ii r\pi/4}\,L I_{\chi,r}\sum_{\gamma\in\calR_L} W_\gamma
  + O_\delta\bigl(h^{(r-1)/2-\delta}\bigr).
\end{equation}
Each weight $W_\gamma$ is real and nonzero (the empty sum is allowed). In particular, for $r=1$,
\begin{equation}\label{eq:single-strict-full}
  \Tr\!\left(\chi(hP_D)e^{-\ii LP_D}\right)
  =h^{-1/2} e^{\ii\pi/4}\sqrt{\frac{L}{2\pi}}\,I_{\chi,1}
   \sum_{\gamma\in\calR_L}(-1)^{q_\gamma} D_{\omega_1}(\alpha_1,\beta_1)
  + O_\delta(h^{-\delta}).
\end{equation}
\end{proposition}

\begin{proof}
Since odd extension identifies $P_D$ with the $J$-odd part of $P=\sqrt{H}$ on $X$, we have
\[
  \Tr\bigl(\chi(hP_D)e^{-\ii LP_D}\bigr)
  = \frac{1}{2}\Bigl(\Tr\bigl(\chi(hP)U(L)\bigr)-\Tr\bigl(J\chi(hP)U(L)\bigr)\Bigr).
\]
Fix $e\in\{0,1\}$ and localize $\Tr(J^e\chi(hP)U(L))$ on $X$ as follows. Choose a large integer $M$ and $\tau:=L/M$ small enough that $5\tau$ is smaller than the radii of fixed disjoint Euclidean cone neighborhoods of all vertices in $\Sigma$, and every propagation of duration $\le 2\tau$ (with a margin) occurs inside a single plane or cone chart (by compactness and finite propagation speed). Successive vertex visits are then separated by more than $4\tau$, and any radial ray leaving a vertex must exit its cone neighborhood before another visit. At each step $j\tau$ ($0\le j<M$), insert $1=\sigma+\upsilon$, where $\upsilon$ is $J$-invariant, equal to $1$ near $\Sigma$, and supported within distance $\tau/10$ of $\Sigma$, so $\sigma=1-\upsilon$ has compact support in $X\setminus\Sigma$.

We first verify that two cyclically adjacent $\upsilon$ factors are negligible: for any $\psi\in C_c^\infty((0,\infty))$,
\begin{equation}\label{eq:cone-plateau-tail}
  \|\upsilon U(\tau)\psi(hP)\upsilon\|_{L^2\to L^2}=O(h^\infty).
\end{equation}
By cosine inversion, it suffices to show that every time derivative of the local cosine kernel near $t=\pm\tau$ is uniformly bounded on $\supp\upsilon\times\supp\upsilon$. Different cone tips cannot interact in time $\approx\tau$ by finite speed ($5\tau<$ cone radii). On a single cone of angle $2\omega$, apply the exact cone sine kernel formula of Blair--Ford--Marzuola~\cite[(1.18)--(1.20), (3.16)]{BFM} for $|t-\tau|<\tau/4$ and radii $R,R'\le\tau/10$. Because $t>R+R'$ with a uniform margin ($b:=\arcosh(B/D)>2$ where $B=t^2-R^2-(R')^2$ and $D=2RR'$), all geometric denominators are bounded away from zero, leaving constant multiples of
\[
  \int_0^b \frac{\sin\phi}{\cosh(s/\kappa)-\cos\phi}\,\frac{ds}{\sqrt{B-D\cosh s}},
\]
where $\kappa=\omega/\pi$ and $\phi$ depends only on the angles. On $b-s\ge 1/2$, $(B-D\cosh s)^{-1/2}$ is smooth with bounded time derivatives (as $D\sinh b=\sqrt{B^2-D^2}\ge c_\tau>0$), while the angular fraction is bounded near $s=0$ by $Cd/(s^2+d^2)$ ($d=\dist(\phi,2\pi\Z)$) and therefore has uniformly bounded $L^1(ds)$ norm. On $b-s\le 1$, substituting $u=b-s$ gives $\frac{B-D\cosh(b-u)}{u}=\int_0^1 D\sinh(b-\theta u)\,d\theta$, which is uniformly positive with all time derivatives bounded, while the angular fraction is smooth and $u^{-1/2}$ is integrable. Partitioning between $b-s\ge 1/2$ and $b-s\le 1$ bounds every time derivative of $\cos(tP)$ near $\pm\tau$ uniformly up to $R,R'=0$, and integrating by parts in $t$ against the frequency band $\psi(hP)$ (supported away from $0$) yields \eqref{eq:cone-plateau-tail}.

For a term in the expansion of $\prod_{j=0}^{M-1}(\sigma+\upsilon)U(\tau)$ with two cyclically adjacent $\upsilon$ factors, cyclically permute the trace so that the pair is internal, using $[J,\upsilon]=0$. Insert a nested band as above on the intervening propagator. By \eqref{eq:cone-plateau-tail} and the $O(h^{-2})$ band rank, the contribution to the trace is $O(h^\infty)$. In every surviving term, rewrite each remaining isolated $\upsilon$ as $1-\sigma$ and expand; whenever an identity $1$ appears, merge its two adjacent propagators (using $[J,U(s)]=[J,\sigma]=0$ and cyclicity if $j=0$ is merged). Thus we obtain a finite sum of traces containing only smooth interior cutoffs $\sigma$ separated by time intervals of length $\tau$ or $2\tau$.

\medskip\noindent\emph{Phase-space localization and selection of $\calR_L$.}
Insert nested spectral bands as in Lemma~\ref{lem:mixed-two-strict} together with a finite smooth microlocal partition of unity $\{Q_\alpha\}$ of compact phase-space annuli at the remaining cuts. On any interval of duration $s\in\{\tau,2\tau\}$, the wavefront relation of $U(s)$ inside a single cone is contained in the union of the straight-ray relation and the through-tip relation~\cite[Corollary~3.4]{FHH}. We record why the exclusion of other pairs is uniform for small changes of the polygon.

Disjoint spectral bands separate covectors of unequal length. For equal lengths let $a$ and $b$ be the first times at which the forward input ray and the backward output ray meet a tip, taking a missing hit to have time $+\infty$. If $s<a+b$, choose $0<u<s$ with $u<a$ and $s-u<b$. Unless the two covectors are connected by the smooth flow, their propagated phase points at this cut have disjoint neighborhoods. Apply the packet construction above in both time directions. Spatial separation gives rapid decay of the packet envelopes, and separation of momenta gives rapid decay by integration by parts. Resolving the identity in packets costs only a fixed power of $h$, so the localized operator is $O(h^\infty)$. If $s>a+b$, the two hits must be at the same tip by the short-time choice of the charts. Here $s>R+R'$ by a fixed margin, so the time-derivative estimates used for \eqref{eq:cone-plateau-tail} apply. Equality gives the through-tip relation. The strict margins persist on product neighborhoods under small deformations. Compactness gives a finite cover of any closed set of excluded pairs in the compact phase annuli.

In the compact product of the cut phase spaces, keep the closed subset $\mathcal K_e$ of tuples connected on every interval by the union of these two relations and matched at closure by $J^e$. Outside $\mathcal K_e$, some interval misses its relation on a product neighborhood and contributes $O(h^\infty)$ in trace norm. Any tuple in $\mathcal K_e$ traces a closed length-$L$ path on $X$ (up to $J^e$), and every strict vertex diffraction lies inside a single interval (because all cuts avoid the vertices), satisfies $R+R'=s$, and avoids all direct fronts. By hypothesis, any tuple in $\mathcal K_e$ with at least $r+1$ strict passages admits a neighborhood containing $r+1$ disjoint strict brackets, whose trace is $O_\delta(h^{(r-1)/2-\delta})$ by Lemma~\ref{lem:mixed-two-strict} even when arbitrary geometric passages occur elsewhere. Every remaining tuple in $\mathcal K_e$ projects to a path $\gamma\in\calR_L$ with exactly $r$ strict brackets; every other interval is smooth and stays uniformly away from $\Sigma$, so its direct ray branch is locally unique. Refining the partitions so that slightly enlarged supports remain inside members of this open cover, and inserting nested microlocal cutoffs $\widetilde Q$, splits the trace into $O(h^\infty)$ errors, the previously estimated terms with at least $r+1$ strict passages, and the localized terms for the finitely many paths $\gamma\in\calR_L$.

\medskip\noindent\emph{Reduction to one cut per segment and normal stationary phase.}
Smooth compactly supported kernel errors of order $O_{C^\infty}(h^\infty)$ have trace norm $O(h^\infty)$ (by expanding on a coordinate torus and summing double Fourier coefficients), while all localized factors are at worst polynomial in $h^{-1}$ in operator norm (for a smooth leg subdivided into plane steps between slightly nested phase-space cutoffs $Q_+,Q_-$, $\|Q_+ E_h Q_-\|_1\le \|Q_+\|_{\mathrm{HS}}\|E_h\|\|Q_-\|_{\mathrm{HS}}\le Ch^{-2}\|E_h\|$ by Plancherel). Thus we may replace each localized propagator by its local model one piece at a time.

For each localized patch near $\gamma\in\calR_L$, fix one surviving time cut $x_j$ on each open segment $v_j v_{j+1}$ (which exists since $\ell_j>4\tau$ and merged steps have length $\le 2\tau$), and let $T_j$ be the fixed elapsed time from $x_{j-1}$ to $x_j$ through $v_j$, so $\sum_{j=1}^r T_j=L$ (incorporating $J^e$ at the cyclic cut). Propagate the strict cone kernel \eqref{eq:principal-local} on either side of $v_j$ out to $x_{j-1}$ and $x_j$ through successive flat charts by composing with the planar propagator kernel $(2\pi h)^{-2}\int e^{\ii((x-z)\cdot\xi - d|\xi|)/h}\,d\xi$. In radial and transverse coordinates, the stationary phase equations $\xi=\rho\nabla R(z)$ and $x=z+d\nabla R(z)$ yield Hessian blocks
\[
  \begin{pmatrix}0&-1\\-1&0\end{pmatrix},
  \qquad
  \begin{pmatrix}\rho/R&-1\\-1&-d/\rho\end{pmatrix},
\]
whose total signature is $0$ and absolute determinant product is $(R+d)/R$, cancelling $(2\pi h)^2$ and extending $R\mapsto R+d$ in both the phase and the prefactor $(R+d)^{-1/2}$ (transposing at the input preserves the phase). Chart isometries (including $J^e$) have Jacobian $1$, and pseudodifferential cutoffs evaluate to their symbols along the lifted rays, leaving an $O(h^{1/2})$ amplitude error in every $C^m$ norm.

Developing segment $j$ with endpoints $v_j=(0,0)$ and $v_{j+1}=(\ell_j,0)$ and cut coordinates $x_j=(s_j,z_j)$ (with $s_j,\ell_j-s_j\ge c>0$), set $R_j:=\sqrt{s_j^2+z_j^2}$ and $R'_j:=\sqrt{(\ell_j-s_j)^2+z_j^2}$. The trace integral has measure $(2\pi h)^{-r}\prod_{j=1}^r ds_j\,dz_j\,d\rho_j$, phase $\Phi/h$ with
\begin{equation}\label{eq:cyclic-strict-phase}
  \Phi=\sum_{j=1}^r \rho_j\bigl(R'_{j-1}+R_j-T_j\bigr),
\end{equation}
and leading amplitude $F\prod_{j=1}^r (R_j R'_j)^{-1/2}S_{2\omega_j}(\psi_j)$ (up to $O(h^{1/2})$), where $F$ collects the spectral bands and microlocal cutoff symbols. Holding $u:=s_r$ and $\rho:=\rho_r$ as parameters, the critical point equations in the $3r-2$ normal variables $(z_1,\dots,z_r,(s_j,\rho_j)_{j<r})$ give $z_j=0$, $\rho_j=\rho$, and $s_j-s_{j-1}=T_j-\ell_{j-1}$ (which closes since $\sum_{j=1}^r T_j=L=\sum_{j=1}^r \ell_j$), so $\Phi_{\mathrm{crit}}=0$. The transverse block $\partial_{z_j}^2\Phi|_{z=0}=\rho\ell_j/[s_j(\ell_j-s_j)]$ (Figure~\ref{fig:propagate}, right) is positive diagonal of size $r$, while the $(s,\rho)$-block $\bigl(\begin{smallmatrix}0&N\\ N^T&0\end{smallmatrix}\bigr)$ with $N_{ij}=\delta_{ij}-\delta_{i+1,j}$ ($1\le i,j<r$) has signature $0$ and $|\det|=(\det N)^2=1$. Hence the full normal Hessian $H_\perp$ has signature $r$ and $|\det H_\perp|^{-1/2}=\rho^{-r/2}\prod_{j=1}^r [s_j(\ell_j-s_j)/\ell_j]^{1/2}$, cancelling $(R_j R'_j)^{-1/2}$ at $z=0$. Multiplying $(2\pi h)^{(3r-2)/2}$ by $(2\pi h)^{-r}$ yields, per lifted oriented path before summing cutoffs, the leading density
\begin{equation}\label{eq:cyclic-strict-density}
  (2\pi h)^{r/2-1}e^{\ii r\pi/4}\rho^{-r/2}F_{\mathrm{crit}}
  \prod_{j=1}^r\frac{S_{2\omega_j}(\psi_j)}{\sqrt{\ell_j}}\,du\,d\rho,
\end{equation}
with an integrated error of $O(h^{(r-1)/2})$ from stationary phase with parameters.

\medskip\noindent\emph{Origin multiplicity and sheet projection.}
At the critical point, the nested bands multiply to $\chi(\rho)$ and the microlocal partitions sum to $1$. On each fixed patch, the original time-zero basepoint $t_0\in[0,L)$ along the lifted path determines all surviving cuts and relates to $u=s_r$ by a constant translation, so $du=dt_0$. Because $\gamma$ is primitive and a single cut choice per segment is fixed once per patch (merging isolated $\upsilon$ cuts simply restores $\upsilon=1-\sigma$ at the omitted time, and adjacent $\upsilon$'s cannot occur along a path separated by $>4\tau$), summing over all patches partitions the full loop $[0,L)$ of original basepoints $t_0$ without $r$-fold overcounting, producing the factor $L$.

At each regular basepoint along $\gamma\in\calR_L$, fix the starting sheet ($2$ choices) and encode the relative sheet transition at $v_j$ by $\eta_j=0$ (same sheet, $\psi_j=\alpha_j-\beta_j$) or $\eta_j=1$ (opposite sheet, $\psi_j=\alpha_j+\beta_j$). Since the $q_\gamma$ ordinary side impacts switch sheets, the lift closes under $J^e$ precisely when $e\equiv q_\gamma+\sum_{j=1}^r\eta_j\pmod 2$. Both starting sheets give identical products since $S_{2\omega}$ is even, cancelling the factor $1/2$ in $\frac{1}{2}(\Tr-\Tr J)$. Thus the signed sum over $e=0,1$ produces
\[
  \sum_{\eta\in\{0,1\}^r}(-1)^{q_\gamma+\sum_{j=1}^r\eta_j}\prod_{j=1}^r S_{2\omega_j}\bigl(\alpha_j-(-1)^{\eta_j}\beta_j\bigr)
  =(-1)^{q_\gamma}\prod_{j=1}^r D_{\omega_j}(\alpha_j,\beta_j),
\]
proving \eqref{eq:multiple-strict-full} and its $r=1$ specialization \eqref{eq:single-strict-full}. Finally, writing $c=\cos(\pi^2/\omega)$,
\[
  S_{2\omega}(\alpha-\beta)-S_{2\omega}(\alpha+\beta)
  =\frac{\sin(\pi^2/\omega)\sin(\pi\alpha/\omega)\sin(\pi\beta/\omega)}
        {\omega\bigl[c-\cos(\pi(\alpha-\beta)/\omega)\bigr]\bigl[c-\cos(\pi(\alpha+\beta)/\omega)\bigr]},
\]
which is nonzero by $\omega\in(\pi/2,\pi)$, $\alpha,\beta\in(0,\omega)$, and strictness on both sheets.
\end{proof}

\subsection{Extracting rescaled length-variation moments}
Assume henceforth in Sections~\ref{sec:wave}--\ref{sec:order} that $n\ge5$. An \emph{arm} on a polygon near $R_n$ is a billiard segment running from one vertex to another with only specular interior reflections on sides and no intermediate vertex; it starts and ends in the interior of the corresponding vertex wedges. Its \emph{word} records its two endpoint vertices and the ordered sequence of reflecting sides. Straightening by reflections makes the arm length an analytic function of $X\in E$ near $0$, and transversality preserves its itinerary on a neighborhood of $0$.

Call $L>0$ \emph{admissible for $r\ge3$ at $R_n$} if every closed path of length $L$ on the metric double of $R_n$ having at most $r$ strict diffractions (allowing closure by $J$) has exactly $r$ vertex visits, and its physical projection $\gamma$ is a primitive cycle of $r$ arms with both relative sheet choices strict at every visit. As shown in Section~\ref{sec:twists}, there are only finitely many such oriented cycles $\gamma\in\calR_L$ modulo cyclic shift. Denote by $L_\gamma(X)$ the unfolded length of the physical word $\gamma$ on $P_X$, and define the homogeneous degree-$d$ length-variation moment
\[
  \mathcal M_d(X):=\sum_{\gamma\in\calR_L} W_\gamma\bigl(dL_\gamma(0)X\bigr)^d,
\]
where $W_\gamma$ is evaluated at $R_n$.

\begin{lemma}[Moment vanishing from heat jets]\label{lem:moment}
Fix $n\ge5$, $r\ge3$, and a length $L>0$ admissible for $r$ at $R_n$. Suppose a real linear functional $\mathcal L$ on $G$-invariant $d$-jets at $0\in E$ annihilates $\Jet_d\Theta_X(t)$ for all $t$ in a nonempty open interval $I\subset(0,\infty)$, and let $\mathcal L_d$ be its restriction to homogeneous polynomials of degree $d$. Then $\mathcal L_d(\mathcal M_d)=0$.
\end{lemma}

\begin{proof}
Fix a nonnegative, nonzero function $\chi\in C_c^\infty((0,\infty))$ and define for $Z\in E$ and $h>0$ small:
\[
  B_h(Z):=h^{1-r/2}\sum_{j=1}^\infty \chi\bigl(h\sqrt{\lambda_j(hZ)}\bigr)e^{-\ii L\sqrt{\lambda_j(hZ)}}.
\]
We claim that for fixed $n,r,L$ and uniformly on $\|Z\|\le C$,
\begin{equation}\label{eq:bh-limit}
  B_h(Z)=c_r L\sum_{\gamma\in\calR_L} W_\gamma\int_0^\infty \chi(\rho)\rho^{-r/2}e^{\ii\rho\,dL_\gamma(0)Z}\,d\rho + O_C(h^{1/4}),
  \qquad c_r=(2\pi)^{r/2-1}e^{\ii r\pi/4}.
\end{equation}
Indeed, we run the localization and stationary phase analysis of Proposition~\ref{prop:full-mixed-trace} uniformly along $X=hZ$ ($\|Z\|\le C$) using the fixed partition of paths constructed at $R_n$:
\begin{itemize}
\item Smooth interior charts, seam charts, and annuli with angles rescaled by $\omega_j(X)$ vary smoothly with $X$. Consequently band ranks, short-flight bounds, cone radii, embedded disk constants, and the finite lists of possible edge-crossing words are uniform after shrinking the neighborhood of $R_n$.
\item In every strict bracket, positive strictness margins and direct-front gaps persist uniformly; in Lemma~\ref{lem:mixed-two-strict}, centering the angular windows $w_i^\pm$ at the \emph{current} developed vertex images (whose count remains uniformly bounded, keeping all formal images above the lower radial threshold) preserves the trace bound $O_\delta(h^{k/2-1-\delta})$ for $\ge r+1$ strict brackets (choosing $\delta=1/4$ gives $O(h^{1/4})$ after multiplying by $h^{1-r/2}$).
\item Off the strict charts, the angular $L^1$ bound in \eqref{eq:cone-plateau-tail} is uniform for opening angles in a compact subinterval of $(0,\pi)$, and the cone time-derivative bounds hold uniformly whenever $t>R+R'$ maintains a fixed margin. The reference cover includes both the neighborhoods with at least $r+1$ strict passages and the neighborhoods of paths in $\calR_L(0)$. A sequence of matching tuples outside their union for $X\to0$ would limit to a matching tuple outside that union at $0$, since straight rays tending to a tip can limit to geometric passages. This contradicts the reference cover. On the excluded patches the preceding uniform estimates give $O(h^\infty)$, and on the first family of path patches the $r+1$ strict brackets persist with their fixed margins.
\item On each surviving strict patch around $\gamma\in\calR_L(0)$, integrating out the $3r-2$ normal variables with $(s_r,\rho_r)$ free solves the first $r-1$ time equations and leaves the phase $\rho_r(L_\gamma(hZ)-L)/h$ in place of $0$. All smooth amplitude factors evaluate to their $X=0$ values up to $O(h)$ error, so stationary phase with parameters yields
\[
  B_h(Z)=c_r L\sum_{\gamma\in\calR_L(0)}W_\gamma(0)\int_0^\infty\chi(\rho)\rho^{-r/2}
  e^{\ii\rho(L_\gamma(hZ)-L)/h}\,d\rho + O_C(h^{1/4}).
\]
Since $(L_\gamma(hZ)-L)/h=dL_\gamma(0)Z+O_C(h)$, expanding the exponential gives \eqref{eq:bh-limit}.
\end{itemize}

Next, we bound all $Z$-derivatives of $B_h(Z)$ with a uniform inverse power of $h$. With $A_X,M_X$ as in Section~\ref{sec:arc}, define
\[
  S_X:=A_X^{1/2}\bigl(A_X+h^{-2}M_X\bigr)^{-1}A_X^{1/2},
\]
which for real $X$ is self-adjoint with eigenvalues $h^2\lambda_j(X)/(1+h^2\lambda_j(X))$. Normalizing the inverse on both sides by $(1+h^{-2}M_0)^{-1/2}$ shows that on a fixed small complex ball in $E_\C$ (independent of $h$), $\|S_X\|$ is uniformly bounded, and using
\[
  1-S_X=h^{-2}A_X^{1/2}(A_X+h^{-2}M_X)^{-1}M_X A_X^{-1/2}
\]
together with the uniform $\mathcal S_2$-bound on $M_X$ gives $\|1-S_X\|_{\mathcal S_2}\le C h^{-2}$ (and similarly for every fixed $X$-derivative on a smaller ball). Putting $q(v):=\sqrt{v/(1-v)}$ for $0<v<1$ and $g_h(v):=(1-v)^{-2}\chi(q(v))e^{-\ii L q(v)/h}$ (extended by zero), we have
\[
  h^{r/2-1}B_h(Z)=\Tr\bigl((1-S_{hZ})^2 g_h(S_{hZ})\bigr).
\]
By Fourier inversion $g_h(S_X)=(2\pi)^{-1}\int_\R \widehat g_h(u)e^{\ii u S_X}\,du$, differentiating the unitary group $e^{\ii u S_X}$ gives $\|\partial_X^j e^{\ii u S_X}\|\le C_j(1+|u|)^j$, while $j+2$ integrations by parts give $\int_\R|\widehat g_h(u)|(1+|u|)^j\,du\le C_j h^{-j-2}$. Combining this with the two $\mathcal S_2$ factors $(1-S_{hZ})^2$ and the chain-rule factor $h^j$ from $X=hZ$ yields, for every fixed $j\ge0$,
\[
  \|\partial_Z^j B_h\|_{L^\infty(\|Z\|\le C)}\le C_j h^{-5-r/2}.
\]

Consequently, \eqref{eq:bh-limit} converges in $Z$-jets of every fixed order at $Z=0$: interpolating the difference along any line at $m+1$ points spaced by $h^\epsilon$ ($m>d$) bounds the $j$-th derivative ($j\le d$) by $C_m(h^{1/4-j\epsilon}+h^{(m-j)\epsilon-5-r/2})$, which tends to $0$ upon taking $0<\epsilon<1/(4(d+1))$ and then $m$ sufficiently large; polarization gives full convergence of the $d$-jet. Finally, for each fixed $h>0$, the function $X\mapsto h^d B_h(X/h)$ is a smooth spectral test $T_f(X)$ with $f(\lambda)=h^{d+1-r/2}\chi(h\sqrt{\lambda})e^{-\ii L\sqrt{\lambda}}\in C_c^\infty((0,\infty))$. By Lemma~\ref{lem:heatspan}, $\mathcal L(\Jet_d(h^d B_h(\cdot/h)))=0$ (extending $\mathcal L$ $\C$-linearly). In \eqref{eq:bh-limit}, terms of $Z$-degree $j<d$ carry a factor $h^{d-j}\to0$, while the degree-$d$ term yields
\[
  \lim_{h\downarrow0}\mathcal L\bigl(\Jet_d(h^d B_h(\cdot/h))\bigr)
  =\frac{c_r L\ii^d}{d!}\left(\int_0^\infty\chi(\rho)\rho^{d-r/2}\,d\rho\right)\mathcal L_d(\mathcal M_d)=0.
\]
Since $\chi$ is nonnegative and nonzero, the integral is strictly positive, forcing $\mathcal L_d(\mathcal M_d)=0$.
\end{proof}

\section{Translation unfoldings and square-class isolation}\label{sec:twists}

To apply Lemma~\ref{lem:moment} systematically, we need collections of billiard arms on $R_n$ whose lengths are distinguishable by pure arithmetic---so that at $L=\sum_i\ell_i$, no spurious closed path of length $L$ with $\le r$ strict diffractions can mimic their sum---and whose first-variation covectors vary richly under deformations. We produce such arms using Veech's double-polygon translation unfolding~\cite{Veech} and cylinder shears.

\subsection{Translation surfaces, markings, and cylinder descent}\label{sec:chains}
Set $\theta:=\pi/n$, $\gamma:=2\theta=2\pi/n$, $\zeta:=e^{\ii\gamma}$, and
\[
  q_j:=\frac{\sin(j\theta)}{\sin\theta},\qquad
  \lambda:=2\cos\theta,\qquad
  c:=2\cot\theta.
\]
Here $q_j$ is the chord length across $j$ consecutive sides of $R_n$ (of unit side length). Alongside the metric double $X$ (with cone angles $2(\pi-2\theta)$), we form the two-tile translation unfolding $S_0$ of $R_n$: take a positive regular $n$-gon with exterior side normals $\zeta^j$ and a negative copy with exterior normals $-\zeta^j$, and glue corresponding sides $j\in\Z/n\Z$ by translation. In the positive tile, vertex $V_j$ lies between sides $j-1$ and $j$. Crossing side $j$ in tile sign $\sigma\in\{\pm1\}$ at marking offset $a\in\Z/n\Z$ records physical side index $a+\sigma j$ and updates the offset to $a+2\sigma j$ (by reflecting the normal directions across side $j$). Any orthogonal symmetry of this construction shifting $j\mapsto\pm j+b$ and possibly swapping the two tiles induces a dihedral relabeling of the physical path, because consecutive physical index differences are multiplied by a common sign (including at endpoints by viewing incident sides in the initial and final tiles).

A \emph{straight chain} on the metric double $X$ is a concatenation of saddle connections (straight segments between vertices with no intermediate vertices) having geometric continuation ($\pm\pi\pmod{2\omega}$) at every intervening vertex. Any straight chain can be lifted to the translation unfolding by continuing through the unfolded wedge on the chosen side of each tip (as the limit of parallel displaced lines): in the marked translation cover $\widetilde S$ of Section~\ref{sec:multi-arm} below (whose link maps are $\R/(2m\omega)\Z\to\R/(2\omega)\Z$ with $m=n/\gcd(n,2)$ and $\omega=\pi-2\theta$), given the lifted reverse arriving ray one adds $\pi$ or $-\pi$, whichever projects to the departing ray, and lifts the next segment. Cut at a vertex, a chain admits such a lift without closing conditions, so its developed displacements share one orientation and their lengths add (counting a segment along a seam as one flight). Because an invertible linear map preserves half-planes, any affine automorphism of the translation surface preserves straight continuations and straight chains.

\medskip\noindent\emph{Two cylinder decompositions of the vertical direction.}
Let $e=(0,1)$ be the upward unit vector, $R$ clockwise rotation by $\theta$, and $T(x,y)=(x,y+cx)$. Vertical chords in the positive tile connect opposite vertices at abscissas from right to left with lengths $q_1,q_3,\dots$, ending at $q_{n-1}$ when $n$ is even and at $q_n=0$ when $n$ is odd. Between successive vertical chords of lengths $q_{j-1}$ and $q_{j+1}$, the vertical lines form a maximal horizontal-bounded cylinder of width $w$ and circumference
\begin{equation}\label{eq:two-cylinders}
  w=\sin(j\theta),\qquad q_{j-1}+q_{j+1}=\lambda q_j=cw,
\end{equation}
the positive tile supplying the flight between the two heights and the negative tile supplying the complementary flight (Figure~\ref{fig:cylinders}). Rotating counterclockwise by $\theta$ makes $Re$ vertical, yielding vertical chords $q_0,q_2,\dots$ with the same formulas. For odd $n$, this rotated view is congruent to the first by a tile symmetry; for even $n$, it gives a second picture $S_1=R^{-1}S_0$ with $n/2$ cylinders instead of $n/2-1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=1cm,y=1cm]
\foreach \dx/\a/\u/\v/\s/\t/\p in {0/18/18/54/1/3/a,7.5/0/36/72/2/4/b}{
\begin{scope}[shift={(\dx,0)}]
 \path[draw=inknavy,fill=inknavy!3,line width=1.05pt]
    (\a:1.92) \foreach \j in {1,...,9}{--({\a+36*\j}:1.92)}--cycle;
 \foreach \j in {1,...,4}{
   \pgfmathsetmacro{\ang}{\a+36*\j}
   \draw[inkslate!65,line width=.55pt] (\ang:1.92)--({-\ang}:1.92);
 }
 \path[fill=inkteal!16] (\u:1.92)--(\v:1.92)--(-\v:1.92)--(-\u:1.92)--cycle;
 \draw[secondaryline] (-\u:1.92)--(\u:1.92) node[pos=.47,right=12pt] {$q_{\s}$};
 \draw[secondaryline] (-\v:1.92)--(\v:1.92) node[pos=.46,left=2pt] {$q_{\t}$};
 \draw[accentline,-{Stealth[length=2.3mm]}]
    ($(-\u:1.92)!.5!(-\v:1.92)$)--($(\u:1.92)!.5!(\v:1.92)$);
 \foreach \j in {0,...,9}{\fill[inknavy] ({\a+36*\j}:1.92) circle (1.4pt);}
 \node at (0,-2.32) {(\p)\quad period $q_{\s}+q_{\t}$};
\end{scope}}
\end{tikzpicture}
\caption{The two vertical cylinder decompositions in order $n=10$. Shaded strips in the positive tile close through the negative tile to form cylinders of period $q_s+q_t=cw$. In (a) a vertical side bounds the rightmost cylinder; in (b) the rightmost vertex gives $q_0=0$.}\label{fig:cylinders}
\end{figure}

In each picture, $(x,y)\mapsto(x,y+cx)\pmod{cw}$ (measuring $x\in[0,w]$ from the left cylinder boundary) fixes every boundary circle pointwise and glues to an affine automorphism with derivative $T$. Thus $T$ preserves each picture and $R$ exchanges the two pictures up to tile symmetry. For odd $n$ they are identified. For even $n$ a word with even net rotation exponent preserves each picture and an odd word interchanges them. An affine map interchanging the pictures cannot preserve the vertical line, since it would identify their vertical cylinder decompositions, which have different numbers of cylinders. In particular two words representing the same matrix have the same parity, as otherwise their quotient would interchange the pictures with identity derivative. Any element preserving the vertical line therefore acts on the same picture. It permutes the maximal vertical cylinders and maps simple core curves to simple core curves. Comparing shortest circumferences shows that its multiplier on the vertical line has modulus $1$.

\medskip\noindent\emph{Short-flight finiteness and Euclidean descent.}
On any fixed strictly convex polygon with genuine vertices (and uniformly on a small neighborhood), there are only finitely many saddle connection words and translation periods of bounded length: two consecutive side impacts separated by a very short flight must lie near a shared vertex, and any consecutive run of such flights remains near the same vertex (by separation between endpoints of each side) with length bounded by unfolding the wedge (since the polar angle of a straight line varies by at most $\pi$), while all remaining flights have a positive lower bound. A fixed word and endpoint pair determine a unique development.

Applying this finiteness to descent: given any saddle-connection vector, rotate it by a multiple of $\theta$ into the sector of clockwise angle $[0,\theta)$ from $e$ (switching between $S_0$ and $S_1$ when needed). At positive angle, $x>0$ and $y/x>\cot\theta$, so applying $T^{-1}$ strictly shortens the vector while placing its new angle in $(0,(n-1)\theta)$. Rotating back into $[0,\theta)$ and repeating must terminate by finiteness. Applying the same descent to the first saddle connection of a straight chain aligns the entire chain vertically, showing that every straight chain length has the form
\begin{equation}\label{eq:chain}
  a|Ge|,\qquad G\in\langle R,T\rangle,\qquad a=\sum_{j=1}^{\lfloor n/2\rfloor}b_j q_j,\qquad b_j\in\Z_{\ge0},\quad a>0,
\end{equation}
with $q_{n-j}=q_j$. Likewise, for a closed physical billiard ray avoiding all vertices, its total linear holonomy fixes the tangent direction and squares to the identity, so its period or twice its period is a translation period, again of the form $a|Ge|$ with $a$ a positive half-integral multiple of a cylinder circumference. In every case, every length belongs to $\sqrt{K}$ for the real cyclotomic field $K:=\Q(\lambda)=\Q(\cos(\pi/n))$.

For the two shortest chord spans $q=q_1,q_2$ (which cannot be sums of two or more $q_j$ since $q_2<2$ and $q_j\ge1$), equal vertical lengths correspond to a single saddle connection up to the elementary picture symmetries (half-turn and, for even $n$, tile exchange with unchanged planar coordinates), which commute with twists and preserve rotations/reflections. Hence whenever two affine images in the same direction arise from a unique vertical length $q$, undoing one affine map yields a vertical-preserving affine symmetry, so the two images project to equivalent physical words up to reversal and dihedral relabeling (and at a vertical seam two tile descriptions can only reduce the orbit).

\subsection{Square-class isolation via Galois compression}\label{sec:unique}
For $n\ge5$ and $n\ne6$, we show that twisting a single chord of span $1$ or $2$ repeatedly produces an arm whose length is shared by no other straight chain (modulo dihedral symmetry and reversal) and avoids any finite list of square classes in $K^*/K^{*2}$.

\begin{lemma}[Isolation by a final twist]\label{lem:pell}
Assume $n\ge5$ and $n\ne6$. In a fixed target picture, let $U=(x,y)=qG_*e$ be the vector of a chord of span $q\in\{q_1,q_2\}$ transported by $G_*\in\langle R,T\rangle$ starting in the picture of that chord. Suppose $x\ne0$ and $y/(cx)\notin\Q$. Then there exists $\epsilon>0$ such that outside at most $O(X^{1-\epsilon})$ integers $1\le k\le X$, every straight chain of length $|T^k U|$ on $R_n$ is the same single segment up to dihedral symmetry and reversal. Moreover, for any finite collection of square classes in $K^*/K^{*2}$, $|T^k U|^2$ avoids all of them outside $O(X^{1-\epsilon})$ integers $1\le k\le X$. In particular, infinitely many valid $k$ remain among multiples of $2n$.
\end{lemma}

\begin{proof}
Call directions obtained from $e$ by rotations through integral multiples of $\theta$ \emph{standard}, and write vectors in the basis $(e,f)$ with $f=Re$. Reversing the descent of Section~\ref{sec:chains} writes every $Ge$ (up to a rotation by a multiple of $\theta$) as $B_{j_1}\cdots B_{j_b}e$, where $B_j:=TR^j$ ($0\le j\le n-2$) has the explicit matrix
\[
  B_j=\begin{pmatrix}u_{j+1}&u_{j+2}\\ u_j&u_{j+1}\end{pmatrix},\qquad u_j:=q_j.
\]
Here $B_0$ and $B_{n-2}=RT^{-1}R^{-1}$ are upper and lower unitriangular with off-diagonal entry $\lambda$, while for $1\le j\le n-3$ every entry of $B_j$ is positive with diagonal entries $\ge\lambda$. The final vertical multiplier has modulus $1$ by the cylinder argument. Deleting trailing $B_0$'s (which fix $e$) and merging maximal consecutive runs of $B_0$ or $B_{n-2}$ into powers $B_0^t$ or $B_{n-2}^t$ leaves a sequence of $b$ \emph{blocks}.

\medskip\noindent\emph{Galois-conjugate compression.}
Since $n\ge5$ and $n\ne6$, Euler's totient satisfies $\phi(n)\ge4>2$. Hence there exists an odd integer $t$ prime to $2n$ with $2\le\min(t,n-t)<n/2$ (pairing $\{t,n-t\}$ excludes only $\{1,n-1\}$ when $\phi(n)>2$). Let $\tau\colon K\to\R$ be the Galois embedding sending $\lambda\mapsto 2\cos(t\theta)$, and replace $t$ by $\min(t,n-t)$ when bounding absolute sine ratios $|\tau u_j|=|\sin(jt\theta)/\sin(t\theta)|$. For $j=1$ we have equality since $u_1=1$. By $u_{n-j}=u_j$ it remains to consider $2\le j\le\lfloor n/2\rfloor$.
\begin{itemize}
\item if $jt<n$, strict decrease of $\sin(jx)/\sin x$ on $(0,\pi/j)$ for $j\ge2$ (from $x\cot x$ decreasing on $(0,\pi)$) gives $|\tau u_j|<u_j$;
\item if $jt>n$ (possible only for $j\ge3$, since $2t<n$), then $t<n/2$ implies $\pi/j<t\theta<\pi/2$, so $\sin(t\theta)>\sin(\pi/j)$ and hence $|\tau u_j|\le 1/\sin(t\theta)<1/\sin(\pi/j)\le j/2<2j/\pi<u_j$ (using $\sin(j\theta)\ge 2j\theta/\pi$ and $\sin\theta<\theta$).
\end{itemize}
Notice $jt=n$ is impossible because $\gcd(t,n)=1$ even after replacing $t$ by $\min(t,n-t)$ and $j\le n/2$. Thus $|\tau u_j|\le u_j$ for all $1\le j\le n-1$, and $|\tau u_j|<u_j$ strictly for $2\le j\le n-2$ (in particular $|\tau\lambda|<\lambda$).

Every product of four consecutive blocks (even with arbitrarily large run exponents inside $B_0^t$ or $B_{n-2}^t$) is compressed entrywise in absolute value under $\tau$ by a uniform factor $\eta<1$: indeed, any two successive blocks multiply to a strictly positive matrix in which at most one entry lacks a strictly compressed summand (checked for all four pairings of triangular and positive blocks), so any product of two such pairs has at least one strictly compressed summand in every entry; since each entry expands into at most $8$ terms, every term carrying a run exponent also carries $\lambda$, and every un-compressed term equals $1$ while nonzero terms are $\ge1$, the triangle inequality gives $\eta:=1-(1-\rho)/8<1$, where $\rho<1$ is the maximum ratio $|\tau u_j|/u_j$ over $2\le j\le n-2$. Remaining blocks are entrywise nonexpanding.

In basis coordinates $re+sf$, the squared Euclidean length is $Q(r,s)=r^2+\lambda rs+s^2$. In particular, if $Ge$ is nonstandard, then after rotation $r,s>0$ with $|\tau r|\le r$ and $|\tau s|\le s$, so $|\tau(|Ge|^2)|<|Ge|^2$ and $|Ge|^2$ is irrational. More generally, since $|\tau a|\le a$ in \eqref{eq:chain}, any chain length $L=a|Ge|$ with $b$ blocks satisfies
\[
  |\tau(L^2)|/L^2 \le \eta^{2\lfloor b/4\rfloor}.
\]
Now write $F(k):=|T^k U|^2=x^2+(y+ckx)^2=Ak^2+Dk+C$. Evaluating at three integers shows $A,D,C\in K$, with $A=c^2x^2\ne0$, $D=2cxy$, $D/A=2y/(cx)\notin\Q$, and discriminant $D^2-4AC=-4c^2x^4\ne0$. Because $\lim_{k\to\infty}|\tau F(k)|/F(k)=|\tau A|/A>0$, every competing straight chain of length $|T^k U|$ must have a uniformly bounded number of blocks $b$, hence belongs to one of finitely many block patterns.

\medskip\noindent\emph{Counting exceptional $k$.}
Fix one block pattern with variable run exponents $t_1,\dots,t_h$. Taking the off-diagonal term of each merged shear (connected by a positive product since adjacent runs alternate, positive blocks allow all transitions, and a run acting directly on $e$ must be $B_{n-2}^{t_h}$) shows $a\prod_{i=1}^h t_i=O(X)$ whenever $H(t_1,\dots,t_h)=F(k)$ with $1\le k\le X$. Fix a small parameter $\eta_0>0$.

\emph{Case 1: Small scalar $a\le X^{\eta_0}$.} There are $O(X^{\lfloor n/2\rfloor\eta_0})$ choices for $a$ by positivity of $b_j$. If $h=0$, each scalar gives at most $2$ choices for $k$. If $h\ge1$, fix the index of the largest run exponent $t$ and all remaining exponents; their product is $O(X^{1-1/h})$, costing $O(X^{1-1/h}(1+\log X)^h)$ choices by iterated harmonic sums. With the remaining exponents fixed, the competing squared length $H(t)$ is a quadratic polynomial in $t$ with coefficients in $K$ and nonzero leading term. Because $D/A\notin\Q$, there exists a $\Q$-linear functional $\ell\colon K\to\Q$ with $\ell(A)=0$ and $\ell(D)=1$, forcing $k=g(t):=\ell(H(t)-C)$. Unless $F(g(t))=H(t)$ identically in $t$, the polynomial equation $F(g(t))=H(t)$ has degree at most four and hence at most four roots.

In the degenerate identity case $g(t)=\alpha t+\beta$ ($\alpha,\beta\in\Q$, $\alpha\ne0$), the competing vector (after an overall rotation) has the form $G_0 T^{\pm t} U'$ for fixed $G_0\in\langle R,T\rangle$ and $U'=(x',y')$ with $x'\ne0$. Setting $s:=|G_0 e|$, the leading $t^2$-coefficient and real minimum of $|G_0 T^{\pm t} U'|^2$ are $c^2(x')^2 s^2$ and $(x')^2/s^2$ (the minimum follows by taking the determinant with $G_0 e$). Comparing with $F(\alpha t+\beta)$ yields $(x')^2=x^2 s^2$ and $|\alpha|=s^2$. Since $\alpha\in\Q$, Galois compression forces $G_0 e$ to have standard direction, so $s=1$. Two affine vector functions of a real variable with identical squared-norm polynomials have the same Gram matrix of constant and linear coefficients and therefore differ by a fixed orthogonal map $O$, which here sends $e$ to a standard direction and is thus an allowed rotation/reflection of $\{S_0,S_1\}$. Writing the aligned equality at an actual solution in the common target picture as $O(q G_t e)=a G_c e$ (absorbing rotations into $G_t,G_c$) implies $G_c^{-1} O G_t e=(a/q)e$, whence the vertical multiplier argument gives $a=q$. Indecomposability of $q\in\{q_1,q_2\}$ leaves a single saddle connection. For even $n$, equal chord lengths come from the same cylinder list since $j$ and $n-j$ have the same parity, so $G_t,G_c$ have the same parity and $O$ preserves picture parity (counting reflections fixing $e$ as even); the symmetry remark of Section~\ref{sec:chains} reduces all solutions to the single segment up to dihedral symmetry and reversal. Choosing $\eta_0$ small enough across all finitely many patterns yields $O(X^{1-\epsilon})$ exceptional $k$.

\emph{Case 2: Large scalar $a>X^{\eta_0}$.} The product bound gives at most $O(X^{1-\eta_0}(1+\log X)^B)$ choices for the direction vector $G e$. For each fixed direction, put $Q:=|Ge|^2\in K$ and work in $E=K(\sqrt{AQ})$, setting
\[
  u:=M(2Ak+D),\qquad v:=2Ma\sqrt{AQ},
\]
where $M\in\Z_{>0}$ is chosen so that $MA,MD$ are algebraic integers in $\mathcal O_K$. Since each $q_j\in\Z[\lambda]$ by $q_{j+1}=\lambda q_j-q_{j-1}$ and $\lambda$ is an algebraic integer, $2a$ and $Q$ are algebraic integers, so $u,v\in\mathcal O_E$ satisfy
\[
  (u+v)(u-v)=M^2(D^2-4AC)=:c_0\ne0.
\]
Every Galois conjugate of $u\pm v$ has modulus at most $C_0 X$ (using $v^2=4M^2 A F(k)$) and therefore at least $c_1/X$ by the product formula. Covering this box in the space of logarithms of all embedding moduli by $O((1+\log X)^{2[K:\Q]})$ unit cubes, any two values $w,w'$ of $u+v$ in the same cube make $c_0 w/w'$ an algebraic integer of bounded degree and bounded conjugates, admitting only $O(1)$ possibilities independent of $E$. Recovering $2u=w+c_0/w$ yields $O((1+\log X)^{2[K:\Q]})$ values of $k$ per direction, giving $O(X^{1-\epsilon})$ total exceptions.

Finally, for any fixed square class $Q_0\in K^*$, solving $F(k)=Q_0 b^2$ ($b\in K$) puts $M' b$ in $\mathcal O_K$ for a fixed integer $M'$, and the same logarithmic-box argument in $K(\sqrt{AQ_0})$ bounds the number of $1\le k\le X$ by $O((1+\log X)^{2[K:\Q]})$.
\end{proof}

\begin{remark}[Role of the two arithmetic hypotheses]\label{rem:arith}
The two arithmetic conditions in Lemma~\ref{lem:pell} play orthogonal roles: the strictly contractive embedding $\tau$ bounds the number of blocks $b$, while $y/(cx)\notin\Q$ supplies a rational functional $\ell$ separating competing polynomials $H(t)$ from $F(k)$. At $n=6$, $\lambda=\sqrt{3}$ has only $\pm\sqrt{3}$ as conjugates, so no contractive embedding exists; Section~\ref{sec:hexagon} replaces Lemma~\ref{lem:pell} by direct prime-norm enumeration on the hexagonal lattice.
\end{remark}

\subsection{Double-shear transport of chords and polynomial first variations}\label{sec:multi-arm}
To vary ray angles independently across edges while preserving physical endpoints, we transport chords by pairs of shears on the full marked translation cover of $R_n$.

Let $n\ge5$. Orient $R_n$ counterclockwise and let $D$ be the directed chord from vertex $j$ to vertex $j+r$ ($1\le r\le n-2$, allowing $D$ to be a side when $r=1$). Set $A:=(r-1)\theta$. Measuring outward ray angles into the segment counterclockwise from the forward side at each endpoint gives initial angles $A$ and $\omega-A$. In orthonormal coordinates with $D$ pointing along $e=(0,1)$, let $T(x,y)=(x,y+cx)$ be the shear parallel to $D$ (using $S_0$ for odd $r$ and $S_1$ for even $r$ when $n$ is even; for odd $n$, $2$ is invertible modulo $n$, so all chord directions are $\theta$-rotations of side directions modulo $\pi$). Set $P:=T^{2n}$, and let $P_i$ be the corresponding shear in direction $u:=\Rot_\phi e$, where $\phi=2i\theta$ with $\sin\phi\ne0$ (or any nonzero multiple of $\theta$ modulo $\pi$, working in the appropriate picture).

\begin{lemma}[Double-shear transport and polynomiality]\label{lem:multi-arm}
For integers $a,b>0$, consider $D_{a,b}:=P^a P_i^{-b} D$. It joins the same two physical vertices without intermediate vertices. For all sufficiently large $a$, uniformly in $b>0$, $D_{a,b}$ projects to a billiard arm with transverse interior side crossings and endpoint angles
\[
  \begin{cases}
    A+t,\quad \omega-A+t & (r\ge2),\\
    -t,\quad \omega+t & (r=1),
  \end{cases}
  \qquad
  t=-\arccot\!\left(2nca-\cot\phi+\frac{1}{2ncb\sin^2\phi}\right)\in(-\pi,0),
\]
where $\arccot$ takes values in $(0,\pi)$; in particular $t$ is strictly increasing in $a$ and tends to $0$ as $a\to\infty$. When $n\ne6$ and $i=1$, the vector $(x,y)$ of $P_i^{-b}D$ satisfies $x\ne0$ and $y/(cx)\notin\Q$ for all $b>0$ with at most one exception.

Moreover, writing $L_{a,b}$ for the unfolded length of $D_{a,b}$ as the polygon moves in the marked chart $E$, there exists a single covector-valued polynomial $F(a,b)$ such that at $R_n$,
\[
  L_{a,b}\,dL_{a,b}=F(a,b),\qquad F(0,0)=|D|\,d|D|.
\]
The same polynomiality holds for either choice of signs on the shears and for any fixed finite sequence of such shears, provided lengths are read along words with ordinary interior impacts.
\end{lemma}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=.82cm,y=.82cm]
  \begin{scope}[shift={(0,0)}]
    \fill[inknavy!4] (0,0)--(4.5,0) arc[start angle=0,end angle=108,radius=4.5]--cycle;
    \draw[domainline] (0,0)--(4.65,0) node[right] {side $j$};
    \draw[domainline] (0,0)--(108:3.9) node[above left] {side $j-1$};
    \draw[inkslate,dashed] (0,0)--(46:4.2) node[above right] {$D$ (angle $A$)};
    \draw[inkteal,dashed] (0,0)--(18:4.0) node[right] {\scriptsize $P_i^{-b}D$};
    \draw[accentline,line width=1.25pt,-{Stealth[length=2.2mm]}] (0,0)--(37:4.15);
    \node[text=inkrust,anchor=west,align=left] at (37:4.15) {$P^a P_i^{-b}D$\\[-1pt]\scriptsize (angle $A+t$)};
    \draw[inkteal,->] (46:2.25) arc[start angle=46,end angle=18,radius=2.25];
    \draw[inkrust,->] (18:2.85) arc[start angle=18,end angle=37,radius=2.85];
    \node[text=inkteal] at (58:2.35) {\scriptsize $P_i^{-b}$};
    \node[text=inkrust] at (27:3.25) {\scriptsize $P^a$};
    \fill[inknavy] (0,0) circle (2pt) node[below left] {$V_j$};
  \end{scope}

  \begin{scope}[shift={(8.4,0)}]
    \fill[inkteal!8] (0,0)--(3.8,0) arc[start angle=0,end angle=-32,radius=3.8]--cycle;
    \fill[inknavy!4] (0,0)--(3.8,0) arc[start angle=0,end angle=108,radius=3.8]--cycle;
    \draw[domainline] (0,0)--(4.0,0) node[right] {side $j$};
    \draw[domainline] (0,0)--(108:3.4);
    \draw[inkslate,densely dashed] (0,0)--(-16:3.6);
    \draw[accentline,line width=1.25pt,-{Stealth[length=2mm]}] (0,0)--(16:3.6) node[right] {folded ($-t$)};
    \node[text=inkteal,below] at (-22:2.6) {\scriptsize lifted ($t<0$)};
    \draw[inkslate,<->] (0,0)+(16:1.85) arc[start angle=16,end angle=-16,radius=1.85];
    \fill[inknavy] (0,0) circle (2pt) node[below left] {$V_j$};
  \end{scope}
\end{tikzpicture}
\caption{Left: Opposite signs in $D_{a,b}=P^a P_i^{-b}D$ place the first image in the open right half-plane relative to the upward direction $D$. For sufficiently large $a$ the final angle shift is in $(-\pi/2,0)$ and approaches $0$ from below. Right: For a transported side ($r=1$), the negative shift $t<0$ steps into the adjacent negative tile and folds back across side $j$ to interior angle $-t>0$.}\label{fig:shears}
\end{figure}

\begin{proof}
\emph{Marked translation cover and ray angles.}
With side $0$ normal to the horizontal axis in $R_n$, linear reflections across the side directions generate a dihedral group $\Gamma$ of order $2m$ with $m=n/\gcd(n,2)$ (consecutive side reflections give rotation by $4\theta$ of order $m$). Construct the marked translation unfolding $\widetilde S$ from one regular tile per element $g\in\Gamma$, gluing physical side $s$ of tile $g$ by translation to side $s$ of tile $gs^*$, where $s^*$ is reflection across side $s$. All copies of a single physical vertex fuse into one cone point whose sectors cycle through all $2m$ tiles (since the two incident side reflections generate $\Gamma$), giving cone angle $2m\omega$.

Applying $g^{-1}$ and remembering $\det g\in\{\pm1\}$ projects $\widetilde S$ onto the metric double $X$, while retaining only the developed position in the tile and $\det g$ projects $\widetilde S$ onto the two-tile surface (which stays distinct even for even $n$): in complex coordinates $g$ acts by $z\mapsto\zeta^h z$ or $z\mapsto-\zeta^h\bar z$ with $h\in 2(\Z/n\Z)$, and forgetting $h$ maps a physical normal $\zeta^s$ to $\zeta^{h+s}$ or $-\zeta^{h-s}$ with opposite signs across glued sides. The cover $\widetilde S\to\text{two-tile}$ has cyclic deck group of order $m$ acting by $g\mapsto g\Rot_{4\theta}$ (relabelling physical sides by shifts of step $2$).

Each open cylinder of width $w$ and circumference $cw$ on the two-tile surface lifts to cylinders of circumference $dcw$ ($d\mid m\mid n$, so $2ncw=(2n/d)\,dcw\in\Z\,dcw$) on $\widetilde S$. Defining $(x,y)\mapsto(x,y+2ncx)\pmod{dcw}$ on each lifted cylinder fixes every boundary circle pointwise and glues to an affine automorphism of $\widetilde S$ realizing $P=T^{2n}$, fixing every cone point and every ray parallel to $\pm e$ at each cone point (because every such initial ray is part of a boundary saddle connection); similarly $P_i$ lifts to $\widetilde S$ in direction $u=\Rot_\phi e$. Thus $D_{a,b}$ is a straight saddle connection on $\widetilde S$ connecting the same physical vertices.

At the initial cone point, each parallel prong in $\pm e$ or $\pm u$ is fixed, and on each open interval of width $\pi$ between consecutive fixed prongs the derivative acts projectively. Setting $B:=2ncb$, $P_i^{-b}$ sends $e$ to $e-B\sin\phi\,u=(B\sin^2\phi,1-B\sin\phi\cos\phi)$, which lies strictly to the right of the vertical axis since $B\sin^2\phi>0$. Its signed angle from $e$ belongs to $(-\pi,0)$, even when its vertical component is negative. The shear $P^a$ preserves the positive horizontal component and adds $2nca$ to the vertical-to-horizontal slope ratio. The new slope is
\[
  \frac{1-B\sin\phi\cos\phi}{B\sin^2\phi}+2nca = 2nca-\cot\phi+\frac{1}{2ncb\sin^2\phi}.
\]
This gives the stated angle change $t\in(-\pi,0)$. For sufficiently large $a$ the slope is positive uniformly in $b>0$, so $t\in(-\pi/2,0)$. The terminal ray has the same angle change because the two opposite directions and intervals differ by $\pi$ (Figure~\ref{fig:shears}). For $r\ge2$, $a$ large forces both rays strictly into their original positive-tile sectors $(0,\omega)$. For $r=1$ (side from $j$ to $j+1$ with initial lifted angles $0,\omega$ in the positive tile), the negative shift $t<0$ moves the starting ray across side $j$ into the adjacent negative tile, where reflecting back gives $+(-t)$ with unchanged physical vertex labels $j,j+1$ (the markings agree on the glued side), while the terminal angle $\omega+t$ stays inside $(0,\omega)$. No straight connection can touch a side tangentially in its interior without lying on that side, so all interior crossings are transverse. When $n\ne6$ and $i=1$ ($\phi=2\theta$), before the outer shear $P^a$ we have
\[
  \frac{y}{cx}=-\frac{1-\tan^2\theta}{4}+\frac{1}{2nbc^2\sin^2(2\theta)}.
\]
Since $2\cos(2\theta)$ is an algebraic integer in $(0,2)$ distinct from $1$ when $n\ne6$, the constant term $-\frac{1-\tan^2\theta}{4}=-\frac{\cos(2\theta)}{4\cos^2\theta}$ is irrational, so at most one integer $b>0$ can make $y/(cx)\in\Q$.

\medskip\noindent\emph{Moving-endpoint development and polynomiality.}
Keep the combinatorial gluing of the $2m$ marked tiles of $\widetilde S$ for any polygon $P_X$ near $R_n$, gluing matching sides by length. Away from the marked vertices the surface is flat, and under any analytic deformation $X(\varepsilon)$ all developing coordinate transitions between tiles are direct Euclidean isometries. For a path joining cone points with no interior cone point, the Euclidean distance between its developed endpoints depends only on the homotopy class of the path relative to the cone-point circles (changing a terminal arc inside a punctured cone merely rotates the local development around that apex, leaving the distance unchanged).

In each lifted cylinder, replace the linear shift $2ncx$ by a smooth function $f(x)$ equal to $0$ near $0$ and $2ncw$ near $w$, constant outside a narrow annulus around the cylinder core, via an isotopy fixing all boundary points and cone points pointwise. The circumference of a lift of degree $d$ is $dcw$, so the shift $2ncw$ makes $2n/d$ full turns. Choose a representative of the initial path transverse to the cylinder cores. Each signed crossing for $P_i^{-b}$ inserts a power $\beta^{\pm(2n/d)b}$ of a fixed based loop, with $d$ taken for that cylinder. The resulting word has a fixed number of pieces when powers are left unexpanded. Choose the outer twist annuli to avoid the finitely many joining points. On each fixed piece the outer twist inserts powers with exponents $\pm(2n/d')a$, where $d'$ is the corresponding outer covering degree. In particular every copy of a given inner loop becomes the same word $\beta(a)$, so its entire power becomes $\beta(a)^{\pm(2n/d)b}$. This gives a nested expression of fixed size to which the composition and power formulas below apply.

At each joining point choose a fixed tile frame. Along a deformation $X(\varepsilon)=X+\varepsilon\dot X+O(\varepsilon^2)$, the developing isometry of a fixed piece of path from terminal frame to initial frame takes the form $Z\mapsto Z+v+\varepsilon(\alpha J_0 Z+w)+O(\varepsilon^2)$. Composing two maps $(v_1,\alpha_1,w_1)$ and $(v_2,\alpha_2,w_2)$ gives $(v_1+v_2,\alpha_1+\alpha_2,w_1+w_2+\alpha_1 J_0 v_2)$, and the $k$-th power of a loop gives
\[
  \bigl(kv,\ k\alpha,\ kw+\tbinom{k}{2}\alpha J_0 v\bigr)
\]
for every integer $k\in\Z$. By induction, the triple $(v,\alpha,w)$ for the entire nested expression is polynomial in $(a,b)$. If $X_-,X_+$ are the initial and terminal vertex coordinates in the fixed end frames, then $\frac{1}{2}\partial_\varepsilon|X_++v-X_-|^2|_{\varepsilon=0}=\langle X_++v-X_-,\dot X_+-\dot X_-+\alpha J_0 X_++w\rangle$, proving that $L_{a,b}\,dL_{a,b}$ equals a covector-valued polynomial $F(a,b)$ (with $F(0,0)=|D|\,d|D|$ by setting $a=b=0$, which for a side $r=1$ can be evaluated in either incident tile).
\end{proof}

Note that the opposite signs in $D_{a,b}=P^a P_i^{-b}D$ are essential for this lift: two positive twists send the first ray to the left of $e$, causing the second twist to drive its angle toward $\pi$ rather than $0$.

\subsection{Distinct-square-class sums and admissible cycles}\label{sec:tagged}
Fix $r\ge3$ arms constructed by Lemma~\ref{lem:multi-arm} and isolated via Lemma~\ref{lem:pell}. Because each outer twist exponent $a_i$ can be chosen inductively after all earlier parameters and exponents $1,\dots,i-1$ are fixed, Lemma~\ref{lem:pell} allows us to choose the lengths $\ell_1,\dots,\ell_r$ at $R_n$ so that $\ell_1^2,\dots,\ell_r^2$ represent $r$ \emph{distinct} square classes in $K^*/K^{*2}$. We call $i\in\{1,\dots,r\}$ the \emph{label} of the $i$-th arm (working in the appropriate cylinder picture whenever a rotated frame is used).

\begin{lemma}[Admissibility of distinct-square-class sums]\label{lem:cycle-list}
Let $n\ge5, n\ne6$, and let $\ell_1,\dots,\ell_r$ ($r\ge3$) be isolated arm lengths with $\ell_i^2$ in pairwise distinct classes of $K^*/K^{*2}$. Set $L:=\sum_{i=1}^r\ell_i$. Then on $R_n$, every closed path of length $L$ with at most $r$ strict diffractions (allowing closure by $J$) is a cycle of the $r$ indicated arms---one of each label---modulo dihedral copies, reorderings, and reversals that match endpoints. Every joint in every such cycle is strict on both relative sheets. Thus $L$ is admissible for $r$.
\end{lemma}

\begin{proof}
Square roots from distinct square classes in $K^*/K^{*2}$ are linearly independent over $K$: in their splitting field over $K$, they transform by distinct sign characters of the Galois group, which are linearly independent by Dedekind's lemma. Given any closed path of length $L$ on the metric double of $R_n$ with at most $r$ strict diffractions, cut it at the strict diffractions (or at one geometric vertex, or view it as a cylinder period if it hits no vertex). Each resulting piece is a straight chain (or non-vertex period), whose length lies in a single square class $\sqrt{c}\,K$ by \eqref{eq:chain}. Because all lengths are positive and $L=\sum_{i=1}^r\ell_i$ is a sum of $r$ linearly independent square-class elements over $K$, there must be \emph{exact} equality of $r$ pieces, one in each $\ell_i^2 K^{*2}$, and each piece must equal $\ell_i$ (forcing no vertex-free cylinder periods, and avoiding any comparison between an arm length and a cylinder period). By Lemma~\ref{lem:pell}, each piece is the designated $i$-th arm up to dihedral symmetry and reversal. Finally, if a joint were geometric on either sheet, the sum of its two incident arm lengths would equal the length of a single straight chain in one square class, contradicting linear independence of distinct square classes. Distinct lengths also force primitivity.
\end{proof}

\section{Cyclic ordering recovery and jet spanning for \texorpdfstring{$n\ge5$, $n\ne6$}{n >= 5, n != 6}}\label{sec:order}

Fix $n\ge5$ with $n\ne6$ and a degree $d\ge1$. By Lemma~\ref{lem:moment}, any linear functional $\mathcal L$ annihilating all heat $d$-jets on $I$ annihilates every moment $\mathcal M_d$ at an admissible length $L$. Averaging over $G=D_n$, we represent the degree-$d$ homogeneous part $\mathcal L_d$ on pure powers $(\xi X)^d$ ($\xi\in E^*$) by a $G$-invariant homogeneous polynomial $H(\xi)$ of degree $d$; our goal is to prove $H\equiv0$, which proves Theorem~\ref{thm:span} (and hence Theorem~\ref{thm:generation} for $n\ge5, n\ne6$) by polarization.

\subsection{Meromorphic angular weights and residue extraction along mirror strings}\label{sec:poles}
Work at $R_n$ and measure angles in units of $\gamma=2\pi/n$, setting
\[
  M:=\frac{n-2}{2},\qquad \omega=M\gamma.
\]
In these units a straight angle is $M+1$. Write $D(x,y):=D_\omega(\gamma x,\gamma y)$ for \eqref{eq:angularweight}. Then $D$ is symmetric, $2M$-periodic, odd in each variable separately, satisfies $D(M-x,M-y)=D(x,y)$, and is meromorphic with simple poles along
\begin{equation}\label{eq:pole}
  x\pm y\equiv M\pm1\pmod{2M}
\end{equation}
at generic points of each polar line (since $\sin(\pi^2/\omega)\ne0$; away from poles the numerator is proportional to $\sin(\pi x/M)\sin(\pi y/M)$).

Let $t_i$ be the small signed angle change of arm $i$ in units of $\gamma$. For an arm of span $s_i\in[1,n/2)$, put $u_i:=(s_i-1)/2$ and encode its signed vertex step as $(-1)^{\epsilon_i}s_i$ ($\epsilon_i\in\{0,1\}$). At departure and arrival, its angular arguments in the product of weights are
\begin{equation}\label{eq:angles}
  x_i=t_i+\epsilon_i M+v_i,\qquad
  y_i=t_i+(1-\epsilon_i)M-v_i,\qquad
  v_i=\pm u_i,
\end{equation}
where the original placement has $\epsilon_i=0, v_i=u_i$, reversal sends $(\epsilon_i,v_i)\mapsto(1-\epsilon_i,-v_i)$, and reflection sends $(\epsilon_i,v_i)\mapsto(1-\epsilon_i,v_i)$ (negating both arguments modulo $2M$ after complementing in the wedge, which leaves the cyclic product unchanged since each arm enters two joints). For a transported side ($u_i=0$), the actual departure angle in \eqref{eq:angles} is $-t_i$, supplying a common factor $-1$ per side across all cycles, and there is only one placement for fixed directed ends because reversal and reflection interchanging the ends yield the same outgoing ray and word. Since all spans used are $<n/2$, fixing the starting vertex, signed step, and $v_i$ uniquely determines the physical word.

At $R_n$, all cycles formed from the same set of $r$ arms share the same denominator $\prod\sqrt{\ell_i}$ and reflection parity $(-1)^{\sum q_i}$ in \eqref{eq:observable}. Up to a common nonzero scalar, the weight of a cyclic ordering is therefore $\prod_{i\to j}D(y_i,x_j)$, which is invariant under simultaneous dihedral relabeling and cycle reversal. Along an oriented adjacency $i\to j$, the difference-type poles in \eqref{eq:pole} occur at
\begin{equation}\label{eq:link}
  t_j-t_i\equiv (\epsilon_i-\epsilon_j)M-v_i-v_j\pm1\pmod{2M}.
\end{equation}
When taking residues with $t_j-t_1$ fixed and $t_1$ free, sum-type poles and numerator zeros impose extra conditions on $t_1$ and therefore do not occur at generic $t_1$.

\medskip\noindent\emph{Two mirror-pair strings and analytic continuation.}
Choose an integer $N\in n\N$ with $N\ge nd$, and form a list of $4N+3$ distinct labels: two strings each consisting of $2N+1$ side arms ($s_i=1$, intended step $+1$, so string $1$ runs from vertex $0$ to $1$ and string $2$ from $1$ to $2$), together with one closing chord of span $2$ returning from vertex $2$ to $0$. For each side arm, apply the double shear of Lemma~\ref{lem:multi-arm} with $\phi=-\theta$, and for the chord take $\phi=2\theta$, using independent positive integer exponents $(a_i,b_i)$. For sides ($r=1$), the inner shear direction $\phi=-\theta$ satisfies the irrationality criterion $y/(cx)\notin\Q$ of Section~\ref{sec:side-rows} below for all $n\ge5, n\ne6$ (including $n=5$); for the chord, at most one $b$ is forbidden. Applying Lemmas~\ref{lem:pell} and~\ref{lem:cycle-list} inductively gives an admissible length $L=\sum_i\ell_i$ for all sufficiently large admissible exponents.

Write $\tau_i:=\gamma t_i$ for the physical angle shift in radians, and let $(x_i^0,y_i^0)$ be the vector of arm $i$ after its inner shear in the frame of the original chord pointing upward ($x_i^0>0$ for $b_i>0$). By Lemma~\ref{lem:multi-arm},
\begin{equation}\label{eq:rational-param}
  2nc a_i=-\cot\tau_i-y_i^0/x_i^0,\qquad
  \ell_i=-x_i^0/\sin\tau_i,\qquad c=2\cot\theta.
\end{equation}
Since $\ell_i\,d\ell_i$ is polynomial in $(a_i,b_i)$ by Lemma~\ref{lem:multi-arm}, $d\ell_i$ is meromorphic in $t_i$ and rational in $b_i$. For each cyclic placement $\gamma$ of our $4N+3$ labels, let $\xi_\gamma:=\sum_{i\text{ on }\gamma} d\ell_i$ with the corresponding dihedral transforms of the covectors. Cancelling the common nonzero factor in Lemma~\ref{lem:moment} yields
\begin{equation}\label{eq:merom-id}
  \sum_{\text{cyclic words }\gamma}\left(\prod_{i\to j}D(y_i,x_j)\right)H(\xi_\gamma)=0.
\end{equation}
Notice that \eqref{eq:merom-id} holds as a \emph{meromorphic identity} in all variables $(t_i,b_i)$: fixing admissible inner integers $b_i$, at $1/a_i=0$ each $t_i$ is analytic with nonzero derivative; after clearing finitely many polar factors in the outer variables, we eliminate the \emph{last} variable first via the identity theorem (since for every admissible prefix, infinitely many valid outer exponents accumulate at $1/a_{\mathrm{last}}=0$, avoiding any requirement of a Cartesian product of admissible exponents), and repeat in reverse order to deduce vanishing identically in all $t_i$, and then in all $b_i$ by clearing denominators. Thus subsequent specializations of $(t_i,b_i)$ test algebraic identities and need not correspond to positive integer twist exponents.

\medskip\noindent\emph{Compressing mirror strings by iterated residues.}
Along any generic difference divisor \eqref{eq:link} with one free angular parameter $t_1$, neither sum poles, numerator zeros, nor poles of $H(\xi_\gamma)$ (by \eqref{eq:rational-param}) occur. A \emph{block} of side labels of common sign whose outer end variables agree modulo $2M$ has external angular arguments identical to a single side of parameter $u$ and signed step equal to its signed length. Starting from the central single side of one string, wrap an existing block $v$ between two new single sides $u$ (left) and $w$ (right) while at least two other free blocks remain (so no two of $u,v,w$ can attach at both ends). Take the successive simple residues at
\[
  v=u+1,\qquad w=u.
\]
Between two side labels, the possible difference shifts \eqref{eq:link} modulo $2M$ are $\{1,-1\}$ for equal signs and $\{M+1,M-1\}$ for opposite signs. Because $M\ge 3/2$ ($n\ge5$), these sets intersect only at $M=2$ ($n=6$), which we have excluded; moreover $0$ is never a permitted shift. Thus the first residue $v=u+1$ forces $u$ and $v$ to be adjacent with the same sign, and the second residue $w=u$ cannot link $w$ to $u$ (shift $0$) and must attach $w$ to $v$ with the same sign. Consequently the three blocks form one consecutive block (in order $u,v,w$ or its reverse) with common outer parameter $u$. Moreover, the internal link for either sign is the symmetric function $D(u+M,v)=D(u,v+M)=D(v+M,u)$, so the nonzero residue factor is identical for both orders and independent of internal reversals or subsequent placements, and may be divided out at each step.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=1cm,y=1cm]
\begin{scope}[every node/.style={inner sep=1.7pt,text=black}]
\foreach \j in {0,...,6} {
 \pgfmathtruncatemacro{\q}{min(\j,6-\j)}
 \draw[draw=black,line width=1.1pt,line cap=round,line join=round,-{Stealth[length=1.5mm]}] (1.05*\j,0)--++(.91,0);
 \node[above] at (1.05*\j+.45,.06) {$u_{\q}$};
 \node[below,black] at (1.05*\j+.45,-.05) {\scriptsize $\j$};
}
\foreach \j in {0,1,2} {
 \draw[draw=black,line width=.8pt,line cap=round,line join=round] (1.05*\j+.45,-.51)--++(0,{-.94+.26*\j})
      --({1.05*(6-\j)+.45},{-1.45+.26*\j})--++(0,{.94-.26*\j});
}
\node at (3.61,-1.86) {mirror pairs in one string};
\end{scope}
\begin{scope}[shift={(8.6,-1.40)}]
  \draw[secondaryline,-{Stealth[length=2mm]}] (0,0)--(1.9,1.52);
  \draw[secondaryline,-{Stealth[length=2mm]}] (1.9,1.52)--(3.8,0);
  \draw[accentline,-{Stealth[length=2mm]}] (3.8,0)--(0,0);
  \node[left] at (0,0) {$0$};
  \node[above] at (1.9,1.52) {$1$};
  \node[right] at (3.8,0) {$2$};
  \node at (1.9,-.46) {closing chord ($2\to0$)};
\end{scope}
\end{tikzpicture}
\caption{Nested residue wrapping along a mirror-pair string of side arms (illustrated for $7$ arrows; the proof uses $2N+1$ with $n\mid N$, giving net step $+1\bmod n$) closed by a span-$2$ chord. Equal mirror parameters $u_j$ may differ by arbitrary multiples of $2M$ without changing the residue factor.}\label{fig:mirror}
\end{figure}

Compressing each of the two strings from the center outward leaves two side blocks (each of net step $+1\pmod n$ up to sign, since $n\mid N$) and the closing chord of span $2$. Up to overall cycle reversal, place them in the order $(u,v,w)$ where $w$ is the chord. Because $n\ge5$, closure on vertices forces steps $+1,+1,-2\pmod n$ up to a common reflection. Taking the simple residue at $v=u+1$ and then the coefficient of the double pole $(w-(u+M+3/2))^{-2}$ isolates $v_{\mathrm{chord}}=1/2$ (for which both links have poles at $w-u\equiv M+1/2\pm1\pmod{2M}$, whereas the alternative $v_{\mathrm{chord}}=-1/2$ has pole sets $M+3/2\pm1$ and $M-1/2\pm1$, the first of which already misses $M+3/2$). This leaves a unique placement of the chord up to simultaneous reflection and reversal (both of which preserve \eqref{eq:merom-id} identically), with nonzero common residue coefficient.

At depth $j$ from the outside ($0\le j<N$), the two mirror labels in either string have parameters equal modulo $2M$ ($u+j$ or $u+1+j$). Because $D$ is $2M$-periodic in every angle variable separately, shifting individual variables by arbitrary integer multiples of $2M$ leaves the diffraction weights unchanged. Giving the two labels in each mirror pair the same integer multiple of $2M$ as a shift and identical inner shear parameters $b$ (keeping distinct pairs independent), reversals of nested blocks only exchange members of mirror pairs. By $G$-invariance of $H$, every surviving term in the residue sum evaluates identically (Figure~\ref{fig:mirror}), yielding
\begin{equation}\label{eq:sumzero}
  H\left(\xi_{\mathrm{chord}}+\sum_{\text{two strings}}\sum_i d\ell_i\right)=0
\end{equation}
for the intended placement across all such specializations. Shifting an angular variable $t_i$ by its period $2M=n-2$ changes the physical angle $\tau_i$ by $2M\gamma=(n-2)\frac{2\pi}{n}\equiv -\frac{4\pi}{n}\pmod{2\pi}$, giving us an orbit of covectors at every mirror pair.

\subsection{First-cylinder crossings and developed covectors}\label{sec:side-rows}
We now compute explicitly the covectors $d\ell_i$ produced by the inner shear $P_i^{-b}$ on a side arm ($\phi=-\theta$). Take side $0$ directed along $e=(0,1)$ and inner shear direction $f=\Rot_{-\theta}e$ (which is the second cylinder direction for even $n$, and congruent modulo $\pi$ to $\Rot_{(n-1)\theta}e$ for odd $n$). Let $T_f$ be the conjugate of $T$ to $f$, put $l=2nb$ ($b\in\Z_{>0}$), and let $H_j$ be the length of the image of side $[V_j,V_{j+1}]$ under the marked lift of $T_f^{-l}$ in the $f$-vertical frame.

Normalize the inradius of $R_n$ to $1$ with side $0$ upward, and rotate counterclockwise by $\theta$ so $f$ is vertical. Vertex $0$ is rightmost at $(\sec\theta,0)$, and the two adjacent vertices lie at $(\sec\theta\cos(2\theta),\pm 2\sin\theta)$. In this first cylinder, the transverse coordinate $s:=(\sec\theta-x)/w\in[0,1]$ ($w=\sec\theta(1-\cos 2\theta)$) has period $h=cw=4\sin\theta$. The positive tile fills $y/h\in[-s/2,s/2]$ between sides $-1$ and $0$; reflecting centrally across the midpoint of side $0$ places the adjacent negative tile on $y/h\in[s/2,1-s/2]$. The inverse twist $T_f^{-l}$ carries side $0$ ($y/h=s/2$) to the straight line $y/h=(l+1/2)s$ (since $-lc(x-x_{\mathrm{left}})=lhs-lh$ shifts by an integral number of lifted periods). Starting in a negative tile, its interior crossings alternate cleanly: side $-1$ at $s=k/(l+1)$ ($1\le k\le l$) and side $0$ at $s=k/l$ ($1\le k<l$) (Figure~\ref{fig:strip}). Prepending the initial vertex crossing of side $0$ (which merely reflects the development about side $0$, preserving length for every nearby polygon) gives the augmented crossing word $(e_0 e_{-1}^{-1})^l$, whose physical side labels are $0,1,\dots,2l-1\pmod n$ ending at vertex $2l+1\equiv 1\pmod n$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=1cm,y=1cm]
\begin{scope}[x=5.45cm,y=1.07cm]
 \fill[inkteal!9] (0,0)--(1,0.5)--(1,-.5)--cycle;
 \foreach \k in {0,1,2}{
  \fill[inknavy!6] (0,\k)--(1,{\k+.5})--(0,{\k+1})--cycle;
  \fill[inkteal!9] (0,{\k+1})--(1,{\k+.5})--(1,{\k+1.5})--cycle;
  \draw[inkslate!80,line width=.65pt] (0,\k)--(1,{\k+.5})--(0,{\k+1});
 }
 \draw[inkslate!80,line width=.65pt] (1,-.5)--(0,0) (0,3)--(1,3.5);
 \draw[inknavy!80,dashed] (0,0)--(0,3) (1,-.5)--(1,3.5);
 \draw[secondaryline] (0,0)--(1,.5);
 \draw[accentline,line width=1.35pt] (0,0)--(1,3.5);
 \foreach \k in {1,2,3}{\fill[inkrust] ({\k/4},{3.5*\k/4}) circle[radius=2.25pt];}
 \foreach \k in {1,2}{\fill[inkrust] ({\k/3},{3.5*\k/3}) circle[radius=2.25pt];}
 \foreach \k in {0,1,2,3}{
    \fill[inknavy] (0,\k) circle[radius=1.7pt] (1,{\k+.5}) circle[radius=1.7pt];
 }
 \node[left] at (0,0) {$V_0$};
 \node[right] at (1,.5) {$V_1$};
 \node[right] at (1,3.5) {$V_1+3he$};
 \node[below] at (.5,-.55) {transverse coordinate $s$};
\end{scope}
\begin{scope}[shift={(8.1,-.1)},x=.84cm,y=.59cm]
 \draw[inknavy!50,densely dashed] (0,0)--(3,7);
 \foreach \k in {0,1,2}{
    \draw[secondaryline,-{Stealth[length=2mm]}] (\k,{2*\k})--(\k,{2*\k+1});
    \draw[domainline,-{Stealth[length=2mm]}] (\k,{2*\k+1})--({\k+1},{2*\k+2});
 }
 \draw[secondaryline,-{Stealth[length=2mm]}] (3,6)--(3,7);
 \draw[accentline,line width=1pt,-{Stealth[length=2mm]}] (0,0)--(3,7);
 \node[left] at (0,.6) {$e$};
 \node[right] at (2.6,5.3) {$\operatorname{Rot}_{-2\theta}e$};
 \node[below] at (1.6,-1) {sum of developed edges};
\end{scope}
\end{tikzpicture}
\caption{Left: Crossings of $y/h=(l+1/2)s$ in the first cylinder (drawn with $l=3$ and rescaled axes), alternating across the two tile seams. Right: The straightened displacement sums $(l+1)$ copies of $e$ and $l$ copies of $\Rot_{-2\theta}e$. In the proof $l=2nb$.}\label{fig:strip}
\end{figure}

For an arbitrary polygon near $R_n$ with edge vectors $d_s=s_s e^{\ii\eta_s}$ (indices periodic mod $n$), let $\rho_s$ be reflection across the line of side $s$ and $S_s$ its linear part. The developed displacement is the telescoping sum
\[
  \rho_0\cdots\rho_{2l-1}(V_{2l+1})-V_0 = \sum_{s=0}^{2l} S_0\cdots S_{s-1}d_s,
\]
where summand $s$ has direction $\eta'_s=2\sum_{k<s}(-1)^k\eta_k+(-1)^s\eta_s$. At $R_n$ ($s_s=1$, $\eta_s=2\theta s$ modulo orientation), even summands point along $e$ and odd summands along $\Rot_{-2\theta}e$, summing to $(l+1)e+l\Rot_{-2\theta}e=e+2l\cos\theta\,f$. Hence in the upward frame, $x\ne0$ and
\[
  \frac{y}{cx}=\frac{1}{2}+\frac{1}{l(2\cos\theta)^2}\notin\Q
\]
for every $b>0$ (because $(2\cos\theta)^2=2+2\cos(2\theta)$, and $2\cos(2\theta)$ is an algebraic integer in $(0,2)\setminus\{1\}$ for $n\ge5, n\ne6$).

Now specialize the outer exponent of each side arm in \eqref{eq:merom-id} to $0$ while fixing its assigned angle shift $\tau$ by solving \eqref{eq:rational-param} for $l=2nb$, namely
\begin{equation}\label{eq:spec}
  1+l(1+e^{-2\ii\theta})=R(\tau)e^{\ii\tau},\qquad R(\tau)=\frac{\sin\theta}{\sin(\theta+\tau)},
\end{equation}
or explicitly $l=-\sin\tau/(2\cos\theta\sin(\theta+\tau))$ (for the closing chord, retain a fixed generic $b$). Because \eqref{eq:sumzero} is meromorphic in $l$, generic specializations avoid all covector poles. Write $\dot s_j,\dot\eta_j$ for the infinitesimal changes in length and direction of edge $j$ at $R_n$ (unit side length), set $S:=n^{-1}\sum_{j=0}^{n-1}\dot s_j$ and $A_j:=\dot s_j-S$. Let $V_j$ be the Fourier multiplier of $\dot\eta_j$ sending mode $q^j$ ($q^n=1$) to $\frac{q-1}{q+1}q^j$ for $q\ne-1$ and $0$ for $q=-1$, and define $B_j:=V_j-\tan\theta\,A_j^-$, where $A_j^-$ is the alternating ($q=-1$) component of $A_j$ (zero for odd $n$).

\begin{lemma}[Specialized side-arm covector]\label{lem:side-row}
Under \eqref{eq:spec}, the specialized first-variation covector of the side arm on edge $j$ is
\begin{equation}\label{eq:G}
  G_j(\tau)=A_j\cos\tau+B_j\sin\tau+S R(\tau).
\end{equation}
\end{lemma}

\begin{proof}
At $l\in 2n\N$, the $2l+1$ developed summands have alternating directions $1$ and $e^{-2\ii\theta}$. On an edge-length mode $q^j$ with $q^2\ne1$, summing $1,q,q^2,\dots,q^{2l}$ gives $\sum_{m=0}^l q^{2m} + e^{-2\ii\theta}\sum_{m=0}^{l-1}q^{2m+1}=1$ (since $2l$ is a multiple of $n$), so projecting onto $e^{\ii\tau}$ yields $\cos\tau$. The constant mode $q=1$ scales the developed vector \eqref{eq:spec} and projects to $R(\tau)$. If $n$ is even and $q=-1$, the multiplier on the developed vector is $1+l(1-e^{-2\ii\theta})=1+\ii\tan\theta\,(R(\tau)e^{\ii\tau}-1)$, whose projection onto $e^{\ii\tau}$ is $\cos\tau-\tan\theta\sin\tau$.

For an angular mode $q^j$ ($\dot\eta_s=q^s$), the $s$-th developed angle changes by
\[
  \dot\eta'_s=2\sum_{k=0}^{s-1}(-q)^k+(-q)^s=\frac{2}{1+q}+\frac{q-1}{q+1}(-q)^s \qquad(q\ne-1),
\]
rotating the $s$-th summand by $\ii\dot\eta'_s$. The constant part $2/(1+q)$ rotates the entire developed vector and projects to $0$, while the alternating part contributes $\frac{q-1}{q+1}\sin\tau$ by the same even/odd cancellation when $q^2\ne1$ (and $0$ when $q=1$). (One computes first on real sequences, then complexifies the projection as a real linear functional.) When $q=-1$, $\dot\eta'_s=2s+1$, so $\sum_{m=0}^l(4m+1)=(l+1)(2l+1)$ along $1$ and $\sum_{m=0}^{l-1}(4m+3)=l(2l+1)$ along $e^{-2\ii\theta}$ yield the displacement variation $\ii(2l+1)[(l+1)+le^{-2\ii\theta}]=\ii(2l+1)R(\tau)e^{\ii\tau}$, a pure rotation perpendicular to $e^{\ii\tau}$ whose projection vanishes. Because the inner product $\ell\,d\ell$ with the developed vector is polynomial in $l$ by Lemma~\ref{lem:multi-arm} and holds at infinitely many $l\in 2n\N$, \eqref{eq:G} persists under the meromorphic specialization \eqref{eq:spec}.
\end{proof}

\subsection{\texorpdfstring{Lattice interpolation and proof of Theorems~\ref{thm:span} and~\ref{thm:generation} for $n\ge5$, $n\ne6$}{Lattice interpolation and proof of the main algebraic theorems for n >= 5, n != 6}}
Set $c=0,1$ for the two strings in \eqref{eq:sumzero}. By Lemma~\ref{lem:side-row}, a mirror pair at depth $j$ in string $c$ occupies edges $c+j$ and $c-j$ modulo $n$, contributing
\begin{equation}\label{eq:grid}
  G_{c+j}(\tau)+G_{c-j}(\tau),\qquad
  \tau=\gamma(u+c+j)-\frac{4\pi m}{n},\qquad m\in\Z,
\end{equation}
for generic real $u$. Let $V\subset E^*$ be the span of all differences between values on the same grid \eqref{eq:grid}, over $c\in\{0,1\}$ and all $j\pmod n$.

\begin{lemma}[Span of the mirror-pair differences]\label{lem:mirror-span}
For $n\ge5$ with $n\ne6$ and generic real $u$,
\[
  V=E^* \quad (n\text{ odd}),
  \qquad
  V=\{w\in E^*:\ w(e_-)=0\} \quad (n\text{ even}),
\]
where $e_-$ is the alternating angular tangent vector with $\dot s_j=0$ and $\dot\eta_j=(-1)^j$ modulo rigid motions (satisfying infinitesimal polygon closure $\sum_j(-e^{2\ii\theta})^j=0$).
\end{lemma}

\begin{proof}
Clearly $G_k(\tau)$ vanishes identically on $e_-$, giving the reverse inclusion when $n$ is even. Conversely, suppose a tangent vector $X\in E$ annihilates $V$. On every grid \eqref{eq:grid},
\[
  a\cos\tau+b\sin\tau+2S R(\tau)\quad\text{is constant},
  \qquad a:=A_{c+j}+A_{c-j},\quad b:=B_{c+j}+B_{c-j}.
\]
Except when $n=8$, $\frac{4\pi}{n}\Z/2\pi\Z$ has at least $5$ distinct angles modulo $2\pi$ (for $n=5,7,9,\dots$, $\gcd(2,n)=1$ gives $n\ge5$ angles; for even $n\ge10$, $n/2\ge5$ angles). Multiplying by $\sin(\theta+\tau)$ produces a trigonometric polynomial of degree $2$ in $\tau$ with at least $5$ distinct zeros modulo $2\pi$, which must vanish identically; its second harmonics force $a=b=0$ and hence $S=0$.

When $n=8$, the grid consists of four quarter-turns $\tau_0+k\pi/2$. Opposite angles negate both $a\cos\tau+b\sin\tau$ and $R(\tau)$, so the constant is $0$. Setting $z_0:=\theta+\gamma(u+c+j)$, on the four points $z=\theta+\tau=z_0+k\pi/2$ the identity $\csc z=(\cot z_0-\tan z_0)\cos z+2\sin z$ holds (as checked at $z_0$ and $z_0+\pi/2$, and by negation under $+\pi$). Expanding $\cos(\theta+\tau)$ and $\sin(\theta+\tau)$ and equating the coefficient of $\cos\tau$ to $0$ yields
\[
  a=-2S\sin\theta\bigl((\cot z_0-\tan z_0)\cos\theta+2\sin\theta\bigr).
\]
Summing over $0\le j<8$ with $c$ fixed annihilates the left-hand side because $\sum_j A_j=0$. Meanwhile $\cot z_0-\tan z_0=2\cot(2z_0)$ alternates in $j$ between $w$ and $-4/w$ (as $2\gamma=\pi/2$), giving a nonconstant rational function of $w$ multiplying $S$, which is nonzero for generic $u$. Thus $S=0$, and then $a=b=0$ as well.

Therefore $A_{c+j}+A_{c-j}=0$ and $B_{c+j}+B_{c-j}=0$ for both centers $c=0,1$ and all $j$. Antisymmetry about $0$ and $1$ implies periodicity of period $2$, and a $2$-periodic sequence antisymmetric about $0$ vanishes identically. Hence $\dot s_j=0$ for all $j$, and every Fourier mode of $\dot\eta_j$ with $q^2\ne1$ vanishes. The constant mode $q=1$ is an infinitesimal rotation (removed by the slice), leaving $X=0$ for odd $n$ and a multiple of $e_-$ for even $n$.
\end{proof}

In even order $n\ge8$, the closing chord covector $\xi_{\mathrm{chord}}$ breaks the remaining direction $e_-$: at $a=b=0$ it is the span-$2$ chord differential, whose ratio to its length on $e_-$ is $\pm\tan\theta$ since $\ii(1-e^{2\ii\theta})/(1+e^{2\ii\theta})=\tan\theta$. In the selected placement its endpoints still form that chord, so the polynomial numerator of $\xi_{\mathrm{chord}}(e_-)$ is nonzero. Because the free parameter $u$ in the outer double pole and the chord's inner exponent $b_{\mathrm{chord}}$ vary over an open set in the two chord variables by \eqref{eq:rational-param}, a generic choice gives $\xi_{\mathrm{chord}}(e_-)\ne0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=1cm,y=1cm]
\begin{scope}[shift={(0,0)}]
 \draw[inkslate!55] (0,0) circle[radius=1.68cm];
 \draw[inkslate!50] (-2,0)--(2,0) (0,-1.95)--(0,1.95);
 \foreach \j in {0,1,2,3,4}{
   \pgfmathsetmacro{\a}{13-144*\j}
   \pgfmathsetmacro{\b}{\a-144}
   \draw[inkteal!65,thin,-{Stealth[length=1.6mm]}]
      (\a:1.68)--(\b:1.68);
   \fill[inkteal] (\a:1.68) circle[radius=1.9pt];
   \node at (\a:2.06) {$\j$};
 }
 \draw[accentline,-{Stealth[length=1.7mm]}] (0,0)--(13:1.68);
 \draw[accentline,-{Stealth[length=1.7mm]}] (0,0)--(-131:1.68);
 \node at (0,-2.55) {one period moves by $-4\pi/5$};
\end{scope}
\begin{scope}[shift={(7.1,0)}]
 \draw[axisline] (-.35,-1.37)--(5.1,-1.37) node[right] {$k_1$};
 \draw[axisline] (0,-1.37)--(0,1.91) node[above] {$k_2$};
 \path[fill=inkteal!9] (0,-1.37)--(3.9,-1.37)--(0,1.45)--cycle;
 \draw[inkslate,dashed] (3.9,-1.37)--(0,1.45);
 \foreach \i in {0,1,2,3}{
   \pgfmathtruncatemacro{\u}{3-\i}
   \foreach \j in {0,...,\u}{
     \fill[inkteal] ({1.3*\i},{.94*\j-1.37}) circle[radius=2pt];
   }
   \node[below] at ({1.3*\i},-1.43) {$\i$};
 }
 \draw[accentline,-{Stealth[length=1.7mm]}] (0,-1.37)--(1.3,-1.37);
 \draw[accentline,-{Stealth[length=1.7mm]}] (0,-1.37)--(0,-.43);
 \node at (3.05,.91) {$k_1+k_2\le3$};
 \node at (2,-2.55) {two changes, three copies};
\end{scope}
\end{tikzpicture}
\caption{Left: The five angles in a single grid \eqref{eq:grid} for $n=5$ ($m\bmod 5$), all preserving the specialized diffraction weights. Right: The ten lattice points $z_*+k_1 w_1+k_2 w_2$ realized in a two-dimensional slice of the interpolation problem at $d=3$ by independently switching copies of the mirror pairs.}\label{fig:grid}
\end{figure}

\begin{proof}[Proof of Theorems~\ref{thm:span} and~\ref{thm:generation} for $n\ge5, n\ne6$]
Suppose toward a contradiction that the linear span of constants and $\{\Jet_k\Theta_X(t):t\in I\}$ were a proper subspace of $\R[E]^G_{\le k}$. Choose a nonzero linear functional $\mathcal L$ on $\R[E]^G_{\le k}$ annihilating this span, and let $d$ be the largest degree on which $\mathcal L$ does not vanish identically; since $\mathcal L$ kills constants, $d\ge1$. Extending $\mathcal L_d$ to all homogeneous degree-$d$ polynomials by $G$-averaging gives a $G$-invariant polynomial $H\in\R[E^*]_d^G$ satisfying $H(\xi_\gamma)=0$ in \eqref{eq:sumzero}.

Take $N\in n\N$ with $N\ge nd$. Because shifting $j$ by $n$ alters $\tau$ in \eqref{eq:grid} by $2\pi$ while preserving both edge indices $c\pm j\pmod n$, every grid \eqref{eq:grid} occurs at least $d$ independent times across the two strings. Choose the same base setting for every copy of a given grid and write $z_*\in E^*$ for the resulting sum in \eqref{eq:sumzero}. Differences from these base settings span all within-grid differences by subtraction. From the differences based at these settings, select a basis $w_1,\dots,w_s$ of $V$ ($s=\dim V$, Lemma~\ref{lem:mirror-span}). Distributing the $d$ independent copies of each grid among the requested basis shifts $w_\alpha$, \eqref{eq:sumzero} yields
\[
  H\left(z_*+\sum_{\alpha=1}^s k_\alpha w_\alpha\right)=0
  \qquad\text{for all }k_\alpha\in\Z_{\ge0}\text{ with }\sum_{\alpha=1}^s k_\alpha\le d
\]
(Figure~\ref{fig:grid}). Taking successive forward differences in the binomial polynomial basis shows that a polynomial of degree $\le d$ vanishing on this simplex vanishes identically on the affine subspace $z_*+V$. For odd $n$, $z_*+V=E^*$; for even $n$, $z_*+V$ is a hyperplane missing the origin (since $z_*(e_-)=\xi_{\mathrm{chord}}(e_-)\ne0$), so homogeneity of $H$ forces $H\equiv0$ on every nonzero dilate and hence on all of $E^*$. Thus $\mathcal L_d=0$, contradicting the choice of $d$. This proves Theorem~\ref{thm:span}, and passing to $\calA_+/\calA_+^2$ proves Theorem~\ref{thm:generation} for all $n\ge5, n\ne6$ by Section~\ref{sec:ring}.
\end{proof}

\section{The exceptional polygons: hexagon, triangle, and square}\label{sec:exceptional}

Three orders fall outside the general residue-and-lattice argument: for $n=6$, the quadratic field $\Q(2\cos(\pi/6))=\Q(\sqrt{3})$ admits no contractive Galois embedding and $M=2$ conflates equal-sign and opposite-sign angular poles in \eqref{eq:link}; at $n=3$ and $n=4$, $\pi/\omega_n\in\Z$ makes the strict diffraction kernel $S_{2\omega_n}$ vanish identically. We treat $n=6$ via prime-norm arithmetic in the Eisenstein honeycomb and a finite-field quotient certificate, $n=3$ via classical angle invariants, and $n=4$ via second-order splitting of double eigenvalues.

\subsection{The hexagon: competing triangles in the Eisenstein honeycomb}\label{sec:hexagon}
Put $n=6$, $\theta=\pi/6$, $\omega=2\pi/3$, and retain unit side length with vertices
\[
  V_j=(\cos((2j-1)\theta),\sin((2j-1)\theta)),\qquad \text{side }j=[V_j,V_{j+1}]\quad (j\bmod 6).
\]
We form closed triangular cycles from three segments joining endpoint pairs $01$, $12$, and $02$ (traversing the $02$ segment backward to return to $0$). Reversing and reflecting the last segment produces a second $02$ arm, so \emph{two} competing triangular families contribute to the same trace moment.

\medskip\noindent\emph{Explicit twisted arms.}
For a directed chord $D$ among $01,12,02$ with $d=|D|$, let $u$ be the unit vector obtained by rotating $D/d$ clockwise by $\pi/3$. For any integer $b>0$, set
\[
  l:=12b,\qquad D(b):=D+3ldu,\qquad p(b):=1296b^2+36b+1,\qquad |D(b)|=d\sqrt{p(b)}.
\]
In orthonormal coordinates with upward axis $u$, $D(b)$ is the image of $D$ under $(x,y)\mapsto(x,y-2\sqrt{3}\,lx)$, turning relative to $D$ by
\[
  t=t(b):=-\frac{\pi}{3}+\delta,\qquad \delta:=\arctan\frac{\sqrt{3}}{72b+1}\in\left(0,\frac{\pi}{36}\right).
\]
Using horizontal axis indices $4,0,5$ respectively (axes of angle $i\theta$ with shears parallel to the perpendicular direction), each arm realizes the marked lift $T_i^{-l}$ of Lemma~\ref{lem:multi-arm} (which establishes polynomiality of $L\,dL$ in $b$ without needing the irrationality test). Because $t\in(-\pi/3,-\pi/3+\pi/36)$, the initial ray crosses only the first bounding side at departure and stays inside the sector at arrival, yielding interior folded ray angles
\begin{equation}\label{eq:hex-words}
  (-t,\omega+t)\quad\text{on }01,12,\qquad
  (-\theta-t,\omega-\theta+t)\quad\text{on }02.
\end{equation}
Since an interior tangency to a side would force the entire straight segment to lie along that side, all interior impacts are transverse.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=1cm,y=1cm]
  \begin{scope}[shift={(0,0)},scale=0.82]
    \foreach \p/\q in {0/0, 1/0, 0/1, -1/1, -1/0, 0/-1, 1/-1}{
      \pgfmathsetmacro{\cx}{1.73205*(\p+0.5*\q)}
      \pgfmathsetmacro{\cy}{1.5*\q}
      \fill[inknavy!3] ({\cx+0.866},{\cy+0.5})--({\cx},{\cy+1})--({\cx-0.866},{\cy+0.5})
        --({\cx-0.866},{\cy-0.5})--({\cx},{\cy-1})--({\cx+0.866},{\cy-0.5})--cycle;
      \draw[inkslate!55,line width=.55pt] ({\cx+0.866},{\cy+0.5})--({\cx},{\cy+1})--({\cx-0.866},{\cy+0.5})
        --({\cx-0.866},{\cy-0.5})--({\cx},{\cy-1})--({\cx+0.866},{\cy-0.5})--cycle;
      \fill[inkslate] (\cx,\cy) circle (1.4pt);
    }
    \draw[domainline,line width=1.15pt] (0.866,-0.5)--(0.866,0.5)--(0,1)--(-0.866,0.5)--(-0.866,-0.5)--(0,-1)--cycle;
    \fill[inknavy] (0.866,-0.5) circle (2pt) node[right=2pt,yshift=3pt] {\scriptsize $V_0$};
    \fill[inknavy] (0.866,0.5) circle (2pt) node[left=2pt,yshift=-4pt] {\scriptsize $V_1$};
    \fill[inknavy] (0,1) circle (2pt) node[above=2pt,fill=inknavy!3,inner sep=1pt] {\scriptsize $V_2$};
    \draw[accentline,-{Stealth[length=2mm]}] (0.866,-0.5)--(1.732,2.0) node[above right] {\scriptsize $D(b)\in\Lambda$};
    \fill[inkrust] (1.732,2.0) circle (2pt);
    \node[text=inkslate] at (0,0) {\scriptsize $\Lambda_0$};
    \node at (0,-2.85) {honeycomb centers $\Lambda_0$ and vertices $\Lambda\setminus\Lambda_0$};
  \end{scope}

  \begin{scope}[shift={(7.6,0)}]
    \foreach \j in {0,...,5}{
      \coordinate (h\j) at ({-30+60*\j}:2.15);
    }
    \fill[inknavy!3] (h0)--(h1)--(h2)--(h3)--(h4)--(h5)--cycle;
    \draw[domainline] (h0)--(h1)--(h2)--(h3)--(h4)--(h5)--cycle;
    \foreach \j in {0,...,5}{\fill[inknavy] (h\j) circle (1.6pt);}
    \node[right] at (h0) {$0$};
    \node[right] at (h1) {$1$};
    \node[above] at (h2) {$2$};
    \draw[secondaryline,-{Stealth[length=2mm]}] (h0)--(h1) node[midway,right] {\scriptsize $X_1$};
    \draw[secondaryline,-{Stealth[length=2mm]}] (h1)--(h2) node[midway,above right] {\scriptsize $X_2$};
    \draw[accentline,-{Stealth[length=2mm]}] (h2) .. controls (0.28,0.05) .. (h0);
    \draw[inkamber,line width=1.1pt,densely dashed,-{Stealth[length=2mm]}] (h2) .. controls (0.95,0.40) .. (h0);
    \node[text=inkrust,left] at (0.48,0.05) {\scriptsize $(A,B)$};
    \node[text=inkamber] at (1.25,0.95) {\scriptsize $(B,A)$};
    \node at (0,-2.55) {competing $02$ placements};
  \end{scope}
\end{tikzpicture}
\caption{Left: In the hexagonal honeycomb, tile centers form $\Lambda_0=\sqrt{3}\Z[\zeta]$ and vertices form $\Lambda\setminus\Lambda_0$, classifying all straight chains by norms in $\Z[\zeta]$. Right: Fixing the two side arms $01,12$ leaves two inequivalent $02$ placements distinguished by their angular weights $(A,B)$ versus $(B,A)$.}\label{fig:hexagon}
\end{figure}

\medskip\noindent\emph{Isolation in the honeycomb lattice.}
Choose positive integers $b_1,b_2,b_3$ such that $p_i:=p(b_i)$ are distinct primes, and set
\[
  L_*:=\sqrt{p_1}+\sqrt{p_2}+\sqrt{3p_3}.
\]
In complex coordinates, put $\zeta=e^{\ii\pi/3}$, $E=\Z[\zeta]$, $\Lambda:=e^{-\ii\theta}E$, and $\Lambda_0:=\sqrt{3}E=e^{-\ii\theta}(1+\zeta)E$. Then $\Lambda_0$ is the sublattice of tile centers of the hexagonal honeycomb and $\Lambda\setminus\Lambda_0$ is the set of vertices (across each side, the center translates by $\sqrt{3}$ times a sixth root of unity, and the six vertex offsets represent the two nonzero cosets modulo $\Lambda_0$; Figure~\ref{fig:hexagon}).

Any closed path of length $L_*$ avoiding vertices has squared length in $\Q$ (its unfolding isometry from initial to terminal tile has linear part fixing velocity, so its square translates the initial center to another center by twice its length in the velocity direction, covering half-translation periods as well). For a path visiting vertices, cut at the strict passages (or at one vertex if all are geometric); each intervening straight chain develops into a displacement in $\Lambda$, hence has length equal to the square root of a positive integer. Since square roots of distinct squarefree positive integers are linearly independent over $\Q$, any closed path at $L_*$ (allowing $J$ at closure) must have \emph{exactly} three strict passages whose segment lengths are $\sqrt{p_1},\sqrt{p_2},\sqrt{3p_3}$ in some order. Because $p_1,p_2,3p_3$ are squarefree, the three displacements are primitive lattice vectors in $\Lambda$ (an interior lattice point would give a common divisor squared dividing the norm) and thus contain no intermediate vertices.

Moreover, each of the three lengths determines a unique segment up to dihedral relabeling and reversal:
\begin{enumerate}
\item $E=\Z[\zeta]$ is Euclidean for the squared modulus (covering radius $<1$), so any two elements of prime norm $p$ are associates or conjugate associates by factoring $p=z\bar z$; at norm $3p$, factoring out $1+\zeta$ of norm $3$ (via $a^2+ab+b^2\equiv(a-b)^2\pmod 3$) leaves prime norm $p$, so all required displacements agree up to orthogonal symmetries of the honeycomb.
\item Once aligned to a common displacement $v\in\Lambda$, if $v\notin\Lambda_0$ then requiring both endpoints to lie in $\Lambda\setminus\Lambda_0$ forces a unique starting coset modulo $\Lambda_0$; if $v\in\Lambda_0$, the two starting cosets are exchanged by $-z$ followed by reversal, preserving $v$. Translating by $\Lambda_0$ aligns the segments, and because none of the rays \eqref{eq:hex-words} lies on an edge, the initial open segment fixes its starting tile and every subsequent physical label up to dihedral symmetry.
\end{enumerate}

Reversing orientation if needed, order the three lengths cyclically as $\sqrt{p_1},\sqrt{p_2},\sqrt{3p_3}$. Vertex steps are $\pm1,\pm1,\pm2\pmod 6$ summing to $0$, so after a dihedral transformation the visited vertices are $0,1,2,0$. For each oriented endpoint pair, any alternative segment arises by reversing it and applying the dihedral reflection swapping its endpoints, sending $(\alpha,\beta)\mapsto(\omega-\beta,\omega-\alpha)$. On $01$ and $12$, \eqref{eq:hex-words} is invariant under $(\alpha,\beta)\mapsto(\omega-\beta,\omega-\alpha)$, whereas on $02$ the two images $(-\theta-t_3,\omega-\theta+t_3)$ and $(\theta-t_3,\omega+\theta+t_3)$ are distinct. Hence $L_*$ is admissible for $r=3$, with $\calR_{L_*}$ consisting of precisely \emph{two} primitive dihedral orbits of $12$ placements each (plus their reverses).

\medskip\noindent\emph{Trace weight ratio and explicit word formula.}
Set $t_j:=t(b_j)$ and define
\[
  X_j:=\sin^2\!\left(\frac{3t_j}{2}\right)=\frac{1-\cos(3t_j)}{2}\quad(j=1,2),\qquad
  A:=\frac{1+\sin(3t_3)}{2},\qquad B:=1-A.
\]
Under $\alpha\mapsto\sin^2(3\alpha/2)$, the first two arms evaluate to $X_j>3/4$ at both ends, while the primary $02$ arm evaluates to $A,B\in(1/4,3/4)$ at $0,2$ and the reflected $02$ arm to $B,A$. Because $\cos(3(\alpha-\beta)/2)\cos(3(\alpha+\beta)/2)=1-\sin^2(3\alpha/2)-\sin^2(3\beta/2)$, both sheet choices are strict at every joint, and the weight factor at $\omega=2\pi/3$ is
\[
  D_\omega(\alpha,\beta)=-\frac{\sin(3\alpha/2)\sin(3\beta/2)}{\omega\bigl(1-\sin^2(3\alpha/2)-\sin^2(3\beta/2)\bigr)}>0.
\]
The two families share the same denominator $\sqrt{\ell_1\ell_2\ell_3}$, the same ordinary-impact parity $(-1)^q$, and the same factor at vertex $1$; all numerators cancel in the ratio of their weights $W,W'$, leaving
\begin{equation}\label{eq:hex-ratio}
  \frac{W}{W'}=\frac{X_1-A}{X_1-B}\cdot\frac{X_2-B}{X_2-A}.
\end{equation}

To evaluate the first-variation covectors explicitly, normalize $R_6$ to circumradius $1$ with $V_j=(\cos((2j-1)\theta),\sin((2j-1)\theta))$, and let $T_i$ be the positive shear in the frame whose horizontal axis has angle $i\theta$. For $l=12b$, the marked lift of $T_i^{-l}$ acting on a chord $xy$ is computed by crossing strips in the positive tile: set $H(j):=\min_{m\in\Z}|2j-1-i-12m|\in[0,6]$, assume $H(x)\le H(y)$ (reversing the chord otherwise), and for each $h=H(x)+1,H(x)+3,\dots,H(y)-1$ in order append the physical reflection indices
\begin{equation}\label{eq:smallword}
  (i+h)/2+kh\pmod 6,\qquad 0\le k<2l
\end{equation}
(each turn of the lifted cylinder crosses the top label $(i+h)/2$ in the positive tile and bottom label $(i-h)/2$ in the negative tile, shifting offset by $2h$ and restoring it after $l$ turns; chords along a seam are represented just inside the positive tile). For the oriented arms $01$, $12$, and $02$ used below, reversing the list when required, this development word includes an auxiliary initial reflection in the side with label $x$. That line contains the starting vertex for every nearby polygon. Removing the reflection preserves the distance from that vertex to the developed endpoint, and hence also its first variation. It does not count as an interior impact.

\medskip\noindent\emph{Finite-field quotient certificate.}
We now show that for each $1\le d\le 6$, the homogeneous degree-$d$ moments of these two triangular families span $Q_d:=(\calA_+/\calA_+^2)_d$ (proving Theorem~\ref{thm:generation} for $n=6$). Use the fourteen positive integers
\[
  b\in\{17,24,45,50,56,69,71,73,84,89,104,111,119,126\}
\]
and the twelve ordered triples $(17,24,b)$ for the twelve largest values; trial division up to $36b$ verifies that all fourteen values $p(b)=1296b^2+36b+1$ are distinct primes. Writing $C_j=(1+18b_j)/\sqrt{p(b_j)}$ and $S_j=-18\sqrt{3}\,b_j/\sqrt{p(b_j)}$, we have $X_j=(1-4C_j^3+3C_j)/2$ and $A=(1+3S_3-4S_3^3)/2$, $B=1-A$. By \eqref{eq:hex-ratio}, up to a nonzero scalar the degree-$d$ moment of a triple is
\[
  w\sum_{g\in G} l(gY)^d + w'\sum_{g\in G} l'(gY)^d,
  \qquad w:=(X_1-A)(X_2-B),\quad w':=(X_1-B)(X_2-A),
\]
where $l,l'$ denote the two total length differentials for the two families.

Complexifying the marked slice $E$, put $O:=e^{\pi\ii/12}$, $\zeta=O^4$, $V_j^\pm:=O^{\pm(4j-2)}$, and coordinates $Y=(Y_0,\dots,Y_8)$ with rotation weights $\lambda=(0,1,-1,2,-2,2,-2,3,3)$ and vertex velocities
\[
  \frac{\dot V_j^+}{V_j^+}=\sum_{k\in\{0,2,3,6,7\}}Y_k\zeta^{-j\lambda_k},
  \qquad
  \frac{\dot V_j^-}{V_j^-}=\sum_{k\in\{0,1,4,5,8\}}Y_k\zeta^{-j\lambda_k}
\]
(omitting the two translation modes and constant rotation mode). Rotation acts by $\zeta^{\lambda_k}$ and reflection $j\mapsto-j$ acts by $\sigma=(1\,2)(3\,4)(5\,6)(7\,8)$. For each triple, compute each arm row by \eqref{eq:smallword} with $(x,y,i)=(0,1,4),(1,2,0),(0,2,5)$ and exponents $12b_j$ (reversing the word if ends were swapped), unfolding backward from $Z=V_y$ via $Z^\pm\mapsto V_j^\pm+(D_j^\pm/D_j^\mp)(Z^\mp-V_j^\mp)$, differentiating $(Z^+-V_x^+)(Z^--V_x^-)$ and dividing by twice the arm length ($\sqrt{p(b_j)}$ for sides, $\sqrt{3p(b_j)}$ for $02$); summing the three arm rows gives $l$, and replacing the $02$ row $e$ by $e'_k:=\zeta^{2\lambda_{\sigma(k)}}e_{\sigma(k)}$ (reflection $j\mapsto 2-j$) gives $l'$.

On rotation-invariant monomials $m=Y^\alpha$ (weight sum $\equiv0\pmod 6$), put $\langle m\rangle:=m+\sigma m$. In $Q_d$, the complete relations are $\langle m\rangle=\langle\sigma m\rangle$ and $\langle uv\rangle=-\langle u\,\sigma v\rangle$ for positive-degree weight-$0$ monomials $u,v$ (since $\langle u\rangle\langle v\rangle=\langle uv\rangle+\langle u\,\sigma v\rangle$). Order the degree-$d$ monomials lexicographically by their nondecreasing index sequences $(i_1,\ldots,i_d)$ in $Y_{i_1}\cdots Y_{i_d}$. View the relations as signed identifications on monomials. Then discarding any connected component with a sign conflict, and orienting each surviving component by its lexicographically least monomial gives a basis of $Q_d$ ordered by these least representatives (for instance, in degree $2$, $Y_0^2$ is decomposable, while among the eight remaining weight-$0$ monomials $Y_1Y_2,Y_3Y_4,Y_5Y_6,Y_3Y_6,Y_4Y_5,Y_7^2,Y_8^2,Y_7Y_8$, $\sigma$ identifies $Y_3Y_6=Y_4Y_5$ and $Y_7^2=Y_8^2$, leaving $\dim Q_2=6$). Each weight-$0$ monomial $Y^\alpha$ contributes $\pm\frac{d!}{\prod\alpha_k!}(w\,l^\alpha+w'(l')^\alpha)$ to its component's column.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$d$ & weight-$0$ monomials & $\dim\calA_d$ & decomposables & $\dim Q_d$ & $\det\bmod 10009$\\
\midrule
1 &   1 &   1 &   0 &  1 & 7239\\
2 &   9 &   7 &   1 &  6 & 5747\\
3 &  29 &  17 &   7 & 10 & 3437\\
4 &  85 &  50 &  38 & 12 & 5147\\
5 & 217 & 116 & 108 &  8 & 6168\\
6 & 509 & 272 & 271 &  1 & 4902\\
\bottomrule
\end{tabular}
\end{center}

Applying the ring homomorphism from $\Z[O,\{\sqrt{p(b)}\},1/2,1/3,1/\sqrt{p(b)}]$ to $\mathbb F_{10009}$ sending $O\mapsto 3107$ (of order $24$ mod $10009$, so $\sqrt{3}=O^2+O^{-2}\mapsto 6243$) and each $\sqrt{p(b)}$ to the smaller positive square root of $p(b)\bmod 10009$ evaluates the square matrix of the first $\dim Q_d$ triples in each degree $1\le d\le 6$ to the nonzero determinants listed above. Because $\Q(O)=\Q(\ii,\sqrt{2},\sqrt{3})$ and the fourteen primes $p(b)>3$ are distinct, the classes of the $p(b)$ are independent in $\Q(O)^*/\Q(O)^{*2}$ by the valuations at primes above $p(b)$, which are unramified in $\Q(O)$. Thus the specified roots can be chosen independently, and the denominators are units under this reduction. Thus the characteristic-$0$ ranks equal $\dim Q_d$ for all $1\le d\le 6$. If a nonzero functional annihilated the heat classes, take the highest degree $d$ on which it is nonzero. By Lemma~\ref{lem:moment} its degree-$d$ part would annihilate every row for that degree, contradicting full rank. Thus the heat classes span $\calA_+/\calA_+^2$, completing Theorem~\ref{thm:generation} for $n=6$ with $m=\sum_{d=1}^6\dim Q_d=38$.

\subsection{Triangles and the square}\label{sec:low}

\paragraph{Triangles ($n=3$).}
Parametrize nearby triangles by perimeter $L$ and interior angles $\alpha_j=\pi/3+x_j$ with $\sum_{j=1}^3 x_j=0$ (analytic coordinates with $S_3$ permutation action by the law of sines). In these coordinates the invariant analytic germs are generated by $L-L_0$, $\sum x_j^2$, and $\sum x_j^3$, where $L_0=L(R_3)$. By Proposition~\ref{prop:polygon-jet-rate}, the heat-jet span contains $L$, the corner invariant $C(P)=\frac{1}{24}\sum(\pi/\alpha_j-\alpha_j/\pi)$, and $|P|$. Writing $A=|P|$ and $A_0=|R_3|$, the incircle formula and passage to the indecomposable quotient give
\[
  \frac{L^2}{4A}=\sum_{j=1}^3\cot(\alpha_j/2),\qquad
  \left[\frac{L^2}{4A}\right]=\frac{L_0}{2A_0}[L]-\frac{L_0^2}{4A_0^2}[A].
\]
Hence the span of the heat classes contains the classes of the angle sums $\sum f(\alpha_j)$ and $\sum g(\alpha_j)$ for $f(x)=1/x$ and $g(x)=\cot(x/2)$. At $\pi/3$, $f''(\pi/3)=54/\pi^3$, $f'''(\pi/3)=-486/\pi^4$ ($f'''/f''=-9/\pi$) while $g''(\pi/3)=2\sqrt{3}$, $g'''(\pi/3)=-10$ ($g'''/g''=-5/\sqrt{3}$). Since $25\pi^2>246>243=(9\sqrt{3})^2$, $9/\pi\ne 5/\sqrt{3}$, so the Jacobian with respect to $(\sum x_j^2,\sum x_j^3)$ is invertible at $0$, proving Theorem~\ref{thm:generation} for $n=3$.

\paragraph{The square ($n=4$).}
To overcome the vanishing of $S_\pi$, we use area, perimeter, and the squared splittings of five double eigenvalues on the unit square, working to second order in perturbation theory because two shape modes vanish to first order in all five doublets.

\begin{proposition}[Analytic generation at the square]\label{prop:square}
Near the unit square, every $D_4$-invariant real-analytic germ is analytic in area, perimeter, and the five squared splittings $\mathcal D_{mn}=((\lambda_+-\lambda_-)/2)^2$ for $(m,n)\in\{(1,3),(2,4),(1,5),(1,2),(1,4)\}$.
\end{proposition}

\begin{proof}
\emph{Seven invariant coordinates.}
Write $x=X-1/2$, $y=Y-1/2$ on the square $0<X,Y<1$. Up to translation, every nearby marked quadrilateral is the image of $(0,1)^2$ under the bilinear map
\begin{equation}\label{eq:square-map}
  (X,Y)\longmapsto Ax+By+2(uA+vB)xy,
\end{equation}
which remains injective near the identity by its derivative bound. Put $s:=|\det(A,B)|-1$, $b:=\frac{1}{4}(|A|^2-|B|^2)$, and $z:=A\cdot B$. Together with $(u,v)$, $(s,b,z,u,v)$ provide five local analytic parameters modulo rigid motions (the Gram matrix of $A,B$ recovers $(A,B)$ up to $O(2)$ via a positive square root), and integrating the Jacobian gives area $1+s$. The square symmetries act by: $x\mapsto-x$ flips $(v,z)$; $y\mapsto-y$ flips $(u,z)$; and $x\leftrightarrow y$ swaps $u\leftrightarrow v$ and negates $b$. Setting $w:=u^2+v^2$ and $d:=u^2-v^2$, the seven functions
\begin{equation}\label{eq:seven}
  \mathcal H:=(s,w,b^2,bd,d^2,z^2,zuv)
\end{equation}
separate $D_4$-orbits and generate every $D_4$-invariant analytic germ by regrouping convergent power series (invariance under the two flips forces identical parities in $z,u,v$, allowing $zuv$ to be factored out in the odd case, and invariance under exchange forces even total degree in $b,d$). At $s=b=z=0$, $|A|=|B|=1$ and $A\perp B$, so the perimeter equals
\[
  |A+uA+vB|+|A-uA-vB|+|B+uA+vB|+|B-uA-vB|=4+w+O\bigl((|u|+|v|)^4\bigr),
\]
giving independent linear parts in the first two coordinates $(s,w)$ of $\mathcal H$.

\medskip\noindent\emph{Second-variation splitting of five doublets.}
On the square, write $f_{mn}=2\sin(m\pi X)\sin(n\pi Y)$ for the normalized eigenfunctions. Consider the five pairs
\[
 (m,n)\in\{(1,3),(2,4),(1,5),(1,2),(1,4)\}.
\]
In each case $f=f_{mn}$ and $g=f_{nm}$ form an orthonormal basis of the entire eigenspace at $\Lambda=\pi^2(m^2+n^2)$. Pulling $(-\Delta)^{-1}$ back by \eqref{eq:square-map} with unitary Jacobian identification (via the form construction of Section~\ref{sec:arc}) and applying the analytic orthonormal frame $U=\Pi U_0(U_0^*\Pi U_0)^{-1/2}$ produces a real-analytic symmetric $2\times2$ matrix $M=(U^*(-\Delta)^{-1}U)^{-1}$ respecting the $D_4$-action on $\{f,g\}$. Write $h:=(M_{11}-M_{22})/2$, $a:=M_{12}$, and $\mathcal D_{mn}:=((\lambda_+-\lambda_-)/2)^2=h^2+a^2$. Under the flips, $f,g$ scale by $\pm1$ (opposite signs when $m+n$ is odd, equal signs when $m+n$ is even), while $x\leftrightarrow y$ swaps $f\leftrightarrow g$. Hence $h=b h_1+d h_2$ and $a=a_0$ ($m+n$ even, $a_0(0)=0$) or $a=za_1+uva_2$ ($m+n$ odd), with all coefficient functions analytic in $\mathcal H$. Putting $B_0:=h_1(0)$, $L_0:=h_2(0)$, $D_0:=a_1(0)$, and $T_0:=a_2(0)$, and substituting $4u^2v^2=w^2-d^2$, the linear part of $\mathcal D_{mn}$ in the seven entries of $\mathcal H$ is
\[
  B_0^2 b^2+2B_0L_0\,bd+L_0^2 d^2
  +\ind_{m+n\text{ odd}}\bigl(D_0^2 z^2+2D_0T_0\,zuv-T_0^2 d^2/4\bigr).
\]
Thus area, perimeter, and the five $\mathcal D_{mn}$ recover $\mathcal H$ analytically (by the inverse function theorem in seven ambient variables, regardless of algebraic relations among $\mathcal H$) provided $B_0\ne0$, the three ratios $L_0/B_0$ for $(1,3),(2,4),(1,5)$ are distinct, $D_0\ne0$, and the two ratios $T_0/D_0$ for $(1,2),(1,4)$ are distinct.

\medskip\noindent\emph{Explicit perturbation calculation.}
Set $S:=m^2+n^2$, $E:=n^2-m^2>0$, and $P:=m^2n^2$. Stretching axes by $(1+t,1-t)$ gives $b=t$ and $B_0=2\pi^2 E\ne0$. Shearing by $(x,y)\mapsto(x+ty,y)$ gives $z=t$ and off-diagonal first energy variation $-\int(f_x g_y+f_y g_x)=D_0=-32P/E^2\ne0$ for $m+n$ odd (mass is preserved to first order on both curves).

For $L_0$ and $T_0$, set $A,B$ to the standard basis and replace $(u,v)$ by $(tu,tv)$. With $V=2xy(u,v)$, $C=DV$, $p=\Tr C$, and $J_t=1+tp$ (rank $C\le1$ gives $\det(I+tC)=J_t$ and $C^2=pC$), the pulled-back mass density is $J_t$ and the pulled-back energy matrix is
\[
  J_t(I+tC)^{-1}(I+tC)^{-T}=I+t(pI-C-C^T)+t^2 CC^T/J_t.
\]
Writing $B_j$ for the coefficient of $t^j$ in energy minus $\Lambda$ times mass, central inversion $(x,y)\mapsto(-x,-y)$ sends $f_{mn},f_{nm}\mapsto(-1)^{m+n}f_{mn},f_{nm}$ while negating $x,y$, so $B_1$ vanishes identically on the doublet (and the first-order mass change also vanishes on the doublet). Testing the weak equation of the analytic frame at first order against $f_{ij}$ outside the doublet gives the correction $-B_1(F,f_{ij})/[\pi^2(i^2+j^2-S)]$, and testing at second order yields the $t^2$-form on the doublet:
\begin{equation}\label{eq:sqsecond}
  K(F,G)=B_2(F,G)-\sum_{i^2+j^2\ne S}\frac{B_1(F,f_{ij})B_1(G,f_{ij})}{\pi^2(i^2+j^2-S)}.
\end{equation}
Integrating by parts gives the $u$-coefficient of $B_1(f,\cdot)$ as $r_{mn}:=4(y f_{xx}+x f_{xy})\in L^2$ (and $v$-coefficient $r_{nm}(Y,X)$). Setting $r_{mn,ij}:=\langle r_{mn},f_{ij}\rangle$, orthogonality vanishes unless $i\equiv m$ and $j\not\equiv n\pmod 2$, where with $a=i^2-m^2$ and $b'=j^2-n^2$,
\[
  r_{mn,ij}=
  \begin{cases}
    -32mnij/(ab') & a\ne0,\\
    32m^2nj/(b')^2-8nj/b' & a=0.
  \end{cases}
\]
Putting $Y_{mn}:=\sum_{i^2+j^2\ne S} r_{mn,ij}^2/(i^2+j^2-S)$ and $X_{mn}:=\sum_{i^2+j^2\ne S} r_{mn,ij}r_{mn,ji}/(i^2+j^2-S)$, and evaluating the direct term $B_2(F,G)=4\int(x^2+y^2)(uF_x+vF_y)(uG_x+vG_y)$, substitution into \eqref{eq:sqsecond} yields
\begin{equation}\label{eq:sq-ratios}
  \frac{L_0}{B_0}=-\frac{1}{6}+\frac{S}{2P\pi^2}+\frac{Y_{nm}-Y_{mn}}{4E\pi^4},
  \qquad
  \frac{T_0}{D_0}=-2+\frac{1}{\pi^2}\left(\frac{32S}{E^2}-\frac{X_{mn}+X_{nm}}{D_0}\right)\quad(m+n\text{ odd}).
\end{equation}
Truncating the sums at $1\le i,j\le 20$ and bounding the tails via $\|r_{mn}\|_2\le 2\pi^2 m(m+n)$, Parseval, and Cauchy--Schwarz by $S(m+n)^2/[E(442-S)]$ and $4\pi^2 S(m+n)^2/[|D_0|(442-S)]$ ($442=21^2+1$), exact rational summation of the finite truncations together with $9<\pi^2<10$ yields the strictly disjoint interval enclosures below:
\[
  \begin{array}{cccc}
    \toprule
    (m,n) & \text{floor of truncated sum} & \text{ratio} & \text{enclosure}\\
    \midrule
    (1,3) & 1108  & L_0/B_0 & (0,1/2)\\
    (2,4) & -2249 & L_0/B_0 & (-1,0)\\
    (1,5) & 10548 & L_0/B_0 & (1/2,3/2)\\
    (1,2) & 141   & T_0/D_0 & (0,2)\\
    (1,4) & 749   & T_0/D_0 & (10,60)\\
    \bottomrule
  \end{array}
\]
This certifies both determinant conditions and completes Proposition~\ref{prop:square}.
\end{proof}

Because each squared splitting is analytic in the coefficients of its cluster polynomial $p_{\Lambda,X}$, and the change of coordinates from \eqref{eq:square-map} to the marked slice $E$ is analytic and $D_4$-equivariant, Lemma~\ref{lem:heatspan} and Proposition~\ref{prop:polygon-jet-rate} imply that the heat classes $[\Theta_X(t)]$ span $\calA_+/\calA_+^2$ for $n=4$ as well, completing Theorem~\ref{thm:generation} across all $n\ge3$.

\section{Blow-up spectral cost of a convex cut}\label{sec:cut}

We now turn to the second term of the splitting \eqref{eq:core-split}, which addresses an arbitrary planar convex body $K$ near $R=R_n$ ($n\ge3$) without assuming any finite side count or boundary smoothness.

Position $K$ via a minimizing isometry so that $d_H(K,R)=d(K,R)$. Through the midpoint $m$ of each side of $R$, draw the line $m+\R\nu$ in the direction of the outward unit normal $\nu$. For every sufficiently small fixed $\eta>0$, the point $m-\eta\nu$ lies in the interior of $R$ and $m+\eta\nu$ lies outside $R$. These properties persist for $K$ sufficiently close to $R$ by convexity and convergence of support functions. Take the point of $K$ on this line with maximal outward coordinate and choose a supporting line there. For $K$ close to $R$, these intersection points tend to the side midpoints and any limiting supporting lines must coincide with the side lines of $R$ by uniqueness of supporting lines at smooth boundary points. Consequently, the intersection of these $n$ supporting half-planes forms a genuine circumscribed $n$-gon $Q\in\calP_n$ close to $R$ such that $K\subset Q$ and each side of $Q$ touches $K$ at a point whose relative arclength tends to $1/2$ (Figure~\ref{fig:cut}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=1cm,y=1cm]
 \begin{scope}[shift={(0,0)}]
  \foreach \j in {0,...,6}{
   \coordinate (q\j) at ({-90+180/7+360*\j/7}:2.18);
   \coordinate (m\j) at ({-90+360*\j/7}:1.9641);
  }
  \path[draw=inknavy,line width=1pt,fill=inkrust!16] (q0) \foreach \j in {1,...,6}{--(q\j)} -- cycle;
  \path[fill=inkteal!9,draw=inkteal,line width=1.05pt] (m0)
  \foreach \j in {0,...,6}{
     \pgfextra{\pgfmathtruncatemacro{\k}{mod(\j+1,7)}}
      .. controls ($(m\j)!.70!(q\j)$) and ($(m\k)!.70!(q\j)$) .. (m\k)
   } -- cycle;
  \foreach \j in {0,...,6}{\fill[inkteal] (m\j) circle (1.65pt);}
  \node at (0,.1) {$K$};
  \node[anchor=west] at (1.64,1.72) {$Q$};
  \draw[inknavy] (1.63,1.64)--(1.45,1.38);
  \draw[inkrust,-{Stealth[length=2mm]}] (0,-2.72)--(0,-2.05);
  \node[below] at (0,-2.72) {midpoint contact};
 \end{scope}
 \begin{scope}[shift={(4,-1.9641)},x=1cm,y=1cm]
  \path[fill=inkteal!9] (0,1.64) .. controls (1,.50) and (2.38,0) .. (3.2,0)
    .. controls (4.30,0) and (5.25,.44) .. (6.4,1.64) -- (6.4,3.15)--(0,3.15)--cycle;
  \path[fill=inkrust!16] (0,1.64) .. controls (1,.50) and (2.38,0) .. (3.2,0)
    .. controls (4.30,0) and (5.25,.44) .. (6.4,1.64) -- (6.4,0)--(0,0)--cycle;
  \draw[secondaryline] (0,1.64) .. controls (1,.50) and (2.38,0) .. (3.2,0)
    .. controls (4.30,0) and (5.25,.44) .. (6.4,1.64);
  \draw[domainline] (0,0)--(6.4,0);
  \draw[inkrust,<->,line width=.8pt] (.65,.05)--(.65,.98);
  \node[inkrust,anchor=west] at (.76,.27) {$f_i(s)$};
  \fill[inkteal] (3.2,0) circle (1.8pt);
  \node at (3.2,2.35) {$K_i$};
  \node[below] at (0,0) {$0$};
  \node[below] at (3.2,0) {$s_i\to1/2$};
  \node[below] at (6.4,0) {$1$};
  \node at (3.2,-1.05) {one side of $Q_i$};
 \end{scope}
\end{tikzpicture}
\caption{Left: A convex body $K$ enclosed by its midpoint-tangent $n$-gon $Q$. Right: Magnified normal gap $f_i(s)$ along one side of $Q_i$, convex and vanishing at the contact point $s_i\to 1/2$. Mass concentrating near corners ($s\to0,1$) is captured by vertex atoms and the corner-energy bound.}\label{fig:cut}
\end{figure}

Take sequences $K_i\subset Q_i$ constructed as above converging to $R=R_n$, with $K_i\ne Q_i$, and put $b_i:=\lambda_1(K_i)-\lambda_1(Q_i)>0$. Fix a real orthonormal Dirichlet eigenbasis $(u_j)$ on $R$ with $u_1>0$ in $R^\circ$, and on the open sides of $R$ set $q:=|\partial_\nu u_1|^2$ for the exterior unit normal $\nu$.

\begin{lemma}[Normalized spectral cost of a convex cut]\label{lem:cut}
After passing to a subsequence, there exists a Borel probability measure $\mu$ on $\partial R$ with the following properties:
\begin{enumerate}
\item On each open side $e$ parametrized by arclength $s\in(0,1)$,
\[
  d\mu=q(s)f_e(s)\,ds,\qquad f_e\ge0,\quad f_e\text{ convex},\quad f_e(1/2)=0,
\]
while $\mu$ may carry point masses at the vertices of $R$.
\item For every fixed eigenvalue $\Lambda\in\Spec(R)$,
\begin{equation}\label{eq:cut-limit}
  \lim_{i\to\infty}\frac{\sum_{j\in I_\Lambda}(\lambda_j(K_i)-\lambda_j(Q_i))}{b_i}
  =\int_{\partial R}\sum_{j\in I_\Lambda}g_j^2\,d\mu,
  \qquad g_j:=\frac{\partial_\nu u_j}{\partial_\nu u_1},
\end{equation}
where each quotient $g_j$ extends continuously to the vertices with a common limiting value from both adjacent sides, and the sum is independent of the choice of eigenbasis on $I_\Lambda$.
\item For every fixed $p_*>2n/(n-2)$, $d_H(K_i,Q_i)\le C b_i^{1/p_*}$ for all sufficiently large $i$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Missing ground-state energy.}
Extend all Dirichlet functions by zero to a common containing disk $U$, equipped with the energy inner product $a(u,v)=\int_U\nabla u\cdot\nabla v$. Let $\Pi_i$ be the orthogonal projection in $(H_0^1(Q_i),a)$ onto the orthogonal complement of $H_0^1(K_i)$. Choose real orthonormal eigenfunctions $u_{j,i}$ of $Q_i$ with $u_{1,i}>0$, and set
\[
  w_i:=\Pi_i u_{1,i},\qquad E_i:=a(w_i,w_i),\qquad d\mu_i:=E_i^{-1}|\nabla w_i|^2\,dx.
\]
Then $w_i=u_{1,i}$ on $Q_i\setminus K_i$, $w_i$ is harmonic in $K_i^\circ$, and $E_i>0$ by strict inclusion $K_i\subsetneq Q_i$ and positivity of $u_{1,i}$. By dilation bounds and compactness, for each fixed $j$, $\lambda_j(Q_i)\to\lambda_j(R)$ and, after passing to a diagonal subsequence, $u_{j,i}\to u_j$ strongly in $H_0^1(U)$ to an orthonormal eigenbasis on $R$ (weak limits vanish outside $\overline{R}$ and lie in $H_0^1(R)$ since $R$ has Lipschitz boundary; testing on compact subsets of $R^\circ$, $L^2$-compactness, and energy convergence yield strong $H^1$-convergence). Since changing basis within $I_\Lambda$ rotates $(g_j)_{j\in I_\Lambda}$ orthogonally (even at vertices by continuity), we may work with this limiting basis.

Approximating $u_1$ by functions in $C_c^\infty(R^\circ)$ gives $E_i\to0$ by minimality of the projection error. Every weak $H^1$-limit of $w_i/\sqrt{E_i}$ belongs to $H_0^1(R)$ and is harmonic in $R^\circ$, hence is $0$; by Rellich compactness,
\begin{equation}\label{eq:w-small}
  \|w_i\|_2=o(\sqrt{E_i}).
\end{equation}
Interior energy estimates for harmonic functions on compact subsets of $R^\circ$ show that any weak limit probability measure $\mu$ of $\mu_i$ (along a further subsequence) is supported on $\partial R$.

\medskip\noindent\emph{Boundary quotients at moving corners.}
We show that for each fixed $j$, $g_{j,i}:=u_{j,i}/u_{1,i}$ extends to $\overline{Q_i}$ with uniformly bounded Lipschitz norm and converges uniformly (after extending continuously to $U$) to $g_j$. Away from vertices this follows from interior elliptic regularity and, near compact subintervals of sides, odd reflection, division by normal distance, and the Hopf lemma for $u_{1,i}$. Near a vertex of $Q_i$ of angle $\omega_i$ ($\nu_i:=\pi/\omega_i\in[p_-,p_+]\subset(1,4)$), choose a small fixed sector radius $\rho$ with $\lambda_j(Q_i)\rho^2\le 1$. Writing $x=r/\rho$ and $\vartheta=\nu_i\alpha\in(0,\pi)$ in polar coordinates $(r,\alpha)$ (suppressing $i$), any eigenfunction $u$ of eigenvalue $\lambda$ admits the finite-energy Bessel--Fourier expansion
\begin{equation}\label{eq:corner-series}
  u=\sum_{m\ge1} c_m x^{m\nu_i} F_{m\nu_i}(\lambda r^2)\sin(m\vartheta),\qquad
  F_a(z):=\sum_{\ell\ge0}\frac{(-z/4)^\ell}{\ell!(a+1)\cdots(a+\ell)}.
\end{equation}
For $a\ge1$ and $0\le z\le 1$, $F_a$ is uniformly positive with $F_a,F'_a$ bounded. By the free heat-kernel bound at $t=1/\lambda$, $\|u\|_\infty\le(e\lambda/(4\pi))^{1/2}$, bounding the coefficients $c_m$ uniformly for fixed $j$; for $u_{1,i}$, $c_1$ is bounded below away from zero by convergence on the midpoint of the arc $r=\rho$. Setting $G_u:=u/(x^{\nu_i}\sin\vartheta)$ for $x\le 1/2$, bounding $|\sin(m\vartheta)/\sin\vartheta|\le m$ and its derivative by $m^2$ via finite geometric sums gives
\begin{equation}\label{eq:corner-quotient}
  G_u=c_1+O(x^{a_i}),\qquad |\nabla G_u|\le C\rho^{-1}x^{a_i-1},\qquad a_i:=\min(2,\nu_i).
\end{equation}
Taking $G_{u_{j,i}}/G_{u_{1,i}}$ gives a uniform Lipschitz bound up to the vertex and a single limiting value at the vertex; by compactness, $g_{j,i}\to g_j$ uniformly up to $\partial Q_i$.

\medskip\noindent\emph{Localizing energy and passing to clusters.}
Since $u_{1,i}-w_i\in H_0^1(K_i)$, we have $\Pi_i u_{j,i}=\Pi_i(g_{j,i}w_i)$. For any fixed $\psi\in C^\infty(\overline{U})$ and $v\in H_0^1(K_i)$, harmonicity of $w_i$ in $K_i$ and integration by parts give $a(\psi w_i,v)=2\int_U w_i\nabla\psi\cdot\nabla v+\int_U w_i v\,\Delta\psi$, so $\|(1-\Pi_i)(\psi w_i)\|_a=o(\sqrt{E_i})$ by \eqref{eq:w-small}. Choosing $\psi$ uniformly within $\epsilon$ of $g_j$ on $\overline{R}$ gives $\|(g_{j,i}-\psi)w_i\|_a\le 2\epsilon\sqrt{E_i}+C_\psi\|w_i\|_2$ for large $i$ (using the uniform Lipschitz bound on $g_{j,i}$); letting $\epsilon\downarrow0$ gives
\begin{equation}\label{eq:proj-measure}
  E_i^{-1}\|\Pi_i u_{j,i}\|_a^2\longrightarrow \int_{\partial R} g_j^2\,d\mu.
\end{equation}

Now let $A_i,B_i$ be the inverse Dirichlet Laplacians $(-\Delta_{Q_i}^D)^{-1}$ and $(-\Delta_{K_i}^D)^{-1}$ extended by zero on $L^2(U)$, and put $D_i:=A_i-B_i\ge0$. Variational identities give $D_i v=\Pi_i A_i v$ and $\langle v,D_i v\rangle_{L^2}=\|\Pi_i A_i v\|_a^2$. We also have $\|D_i\|\to0$. Indeed, for any sequence $\|v_i\|_2\le1$, the functions $D_i v_i$ are bounded in $H_0^1(U)$ by the energy estimate. Every weak limit vanishes outside $\overline R$ and belongs to $H_0^1(R)$ since $R$ is Lipschitz. Each compactly supported smooth test function in $R^\circ$ is supported in $K_i^\circ$ for large $i$, so the limit is harmonic in $R^\circ$ by the projection identity. It is therefore zero. Rellich compactness gives $\|D_i v_i\|_2\to0$, proving the operator norm assertion.

Suppressing $i$, let $\pi,\sigma$ be the spectral projections onto the block $I=I_\Lambda$ of $A,B$ respectively, and set $d_j:=\langle u_{j,i},D_i u_{j,i}\rangle=\lambda_j(Q_i)^{-2}\|\Pi_i u_{j,i}\|_a^2$. Because the cluster at $\Lambda^{-1}$ is separated from the rest of $\Spec(B_i)$ by a uniform gap for large $i$, and $\lambda_j(Q_i)^{-1}\to\Lambda^{-1}$ for $j\in I$, $\|(1-\sigma)u_{j,i}\|^2\le C\|D_i u_{j,i}\|^2\le C\|D_i\|d_j$ ($j\in I$). Since $\sigma$ commutes with $B$, decomposing $\pi B$ into its diagonal blocks gives $|\Tr(\sigma B)-\Tr(\pi B)|\le 2\|B\|\sum_{j\in I}\|(1-\sigma)u_{j,i}\|^2=o(E_i)$ (as $\sigma-\sigma\pi\sigma$ and $(1-\sigma)\pi(1-\sigma)$ are positive with equal trace). Hence \[
  \sum_{j\in I}\left(\lambda_j(Q_i)^{-1}-\lambda_j(K_i)^{-1}\right)
  =\Tr(\pi A)-\Tr(\sigma B)=\sum_{j\in I}d_j+o(E_i).
\]
Multiplying each summand on the left by $\lambda_j(Q_i)\lambda_j(K_i)=\Lambda^2+o(1)$ (each difference is nonnegative by inclusion) and applying \eqref{eq:proj-measure} proves \eqref{eq:cut-limit} with denominator $E_i$, and the case $j=1$ ($g_1\equiv1$) gives $b_i/E_i\to1$.

\medskip\noindent\emph{Side profiles and vertex-gap bound.}
Along any compact subinterval of an open side of $Q_i$, parametrized by relative arclength $s\in(0,1)$ and inward normal distance $y$, $K_i$ lies above a convex graph $y=f_i(s)\ge0$ tending uniformly to $0$. On a slightly larger rectangle at the side, odd reflection and the Hopf lemma yield uniform $C^2$ bounds on $u_{1,i}$ and $\partial_y u_{1,i}\ge c>0$. Thus $\int f_i\,ds\le CE_i$ locally, and nonnegative convexity forces $\sup f_i+\Lip f_i=O(E_i)$ on smaller compact subintervals, yielding a subsequence limit $f_i/E_i\to f_e\ge0$ convex with $f_e(1/2)=0$. Setting $z_i(s,y):=u_{1,i}(s,f_i(s))$ (so $\|z_i\|_{W^{1,\infty}}=O(E_i)$ since $\partial_s u_{1,i}(s,0)=0$) and testing the harmonic equation for $w_i$ in $K_i$ against $\eta^2(w_i-z_i)\in H_0^1(K_i)$ (for a smooth cutoff $\eta$ across $y=0$) shows $\int_{K_i}\eta^2|\nabla w_i|^2=o(E_i)$. Hence only the removed strip $0<y<f_i(s)$ contributes, where $w_i=u_{1,i}$, giving $d\mu=q(s)f_e(s)\,ds$ on open sides.

Finally, by convexity of the distance function to $K_i$, $h:=d_H(K_i,Q_i)$ is attained at a vertex of $Q_i$, so an entire open sector of radius $h$ at that vertex is removed from $Q_i$. By \eqref{eq:corner-quotient}, $|\nabla u_{1,i}|\ge c r^{\nu_i-1}$ on that sector for large $i$; integrating $|\nabla w_i|^2=|\nabla u_{1,i}|^2$ over the sector yields $E_i\ge c h^{2\nu_i}\ge c h^{p_*}$ since $2\nu_i\to 2n/(n-2)<p_*$, proving (3).
\end{proof}

\section{Short Brownian bridges and four-time cut detection}\label{sec:bridge}

We now show how to detect any probability measure $\mu$ arising in Lemma~\ref{lem:cut} using four heat observations at a small scale $T$, exploiting the contrast between polygonal asymptotics and the behavior of a short Brownian bridge starting near an open side or corner of $R=R_n$ ($n\ge3$).

\subsection{Corner heat kernel and four-dimensional bridge comparison}
On any open side of $R$ parametrized by arclength $s\in(0,1)$, define
\[
  H_t(s):=t\sum_{j=1}^\infty e^{-t\lambda_j(R)}|\partial_\nu u_j(s)|^2,
  \qquad
  F_\mu(t):=\int_{\partial R} t\sum_{j=1}^\infty e^{-t\lambda_j(R)}g_j^2\,d\mu,
\]
where $g_j=\partial_\nu u_j/\partial_\nu u_1$ is extended continuously to the vertices as in Lemma~\ref{lem:cut}. Thus on the open sides, the integrand of $F_\mu(t)$ equals $H_t(s)/q(s)$ (with the same profile on every side by symmetry of $R$).

\begin{lemma}[Boundary behavior and bridge asymptotic]\label{lem:bridge-asymptotic}
Let $\delta=2\pi/n$, $\nu_*=\pi/(\pi-\delta)=n/(n-2)>1$, $h=\sqrt{2t}$, and $a=\cot\delta$, with $a_\pm:=\max(0,\pm a)$ (so $a_-\le 1/\sqrt{3}$).
\begin{enumerate}
\item For every $t>0$, $4\pi t H_t(s)\le 1$ on $(0,1)$, and $H_t(s)/q(s)$ extends continuously to the vertices $[0,1]$ with vertex value $\ge c_1 t^{-\nu_*}$ for small $t>0$.
\item Let $b,Z$ be independent standard Brownian bridges on $[0,1]$ of dimensions $1$ and $3$ respectively, and set $D(z):=\PP\{\max_{0\le u\le 1}[-b(u)-a|Z(u)|]\ge z\}$ for $z>0$. Then
\begin{equation}\label{eq:D-tail}
  0<D(z)\le Ce^{-z^2},
  \qquad
  \liminf_{z\to\infty} z^{-2}\log D(z)\ge -2.
\end{equation}
Moreover, uniformly for $s\in(0,1)$ and every fixed $0<\rho<3/7$,
\begin{equation}\label{eq:two-defects}
  4\pi t H_t(s)=1-D(s/h)-D((1-s)/h)+O_\rho(e^{-\rho/t}) \qquad(t\downarrow0).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Identify a side of $R$ with $[0,1]\times\{0\}$ and the inward normal with the positive $y$-direction, and let $p_R$ be the Dirichlet heat kernel of $R$. For $0<s<1$, odd reflection at the smooth boundary gives $H_t(s)=t\lim_{\epsilon\downarrow0}\epsilon^{-2}p_R(t,(s,\epsilon),(s,\epsilon))$: indeed, $p_R$ is dominated by the upper half-plane Dirichlet heat kernel $(4\pi t)^{-1}(1-e^{-\epsilon^2/t})$ (proving $4\pi t H_t\le 1$ as $\epsilon\downarrow0$), and the eigenfunction bound $|u_j(s,\epsilon)|/\epsilon\le C\lambda_j$ (from the same half-plane bound at time $1/\lambda_j$) justifies termwise passage to the limit.

By \eqref{eq:corner-series}, at distance $r$ from a vertex along a side, $q(r)\sim c_0 r^{2\nu_*-2}$ ($c_0>0$). Taking $\rho=\eta/\sqrt{\lambda_j}$ ($\eta$ small and fixed) in \eqref{eq:corner-series} and using $\|u_j\|_\infty\le C\sqrt{\lambda_j}$ gives $|\partial_\nu u_j(r)|\le C\lambda_j^{(1+\nu_*)/2}r^{\nu_*-1}$ for $r\le\rho/2$, while $|\partial_\nu u_j|\le C\lambda_j$ away from the two end intervals. Hence $g_j^2\le C\lambda_j^{1+\nu_*}$ globally on $\partial R$, so $F_\mu$'s integrand $t\sum_j e^{-t\lambda_j}g_j^2$ converges uniformly and is continuous up to the vertices. Let $v$ be the $L^2$-normalized first eigenfunction of the sector of radius one and full vertex angle, with eigenvalue $\lambda_*$. For sufficiently small $t$ the corresponding sector of radius $\sqrt t$ lies inside $R$. Its normalized first eigenfunction is $t^{-1/2}v(\cdot/\sqrt t)$, with eigenvalue $\lambda_*/t$. Comparing the diagonal heat kernels by domain inclusion, keeping the first term of the sector expansion and taking the boundary limit gives $H_t(r)\ge t^{-1}e^{-\lambda_*}|\partial_\nu v(r/\sqrt{t})|^2$ for $0<r<\sqrt{t}$; dividing by $q(r)$ and letting $r\downarrow0$ gives the vertex lower bound $c_1 t^{-\nu_*}$.

For \eqref{eq:D-tail}, since $-b-a|Z|\le |(b,Z)|\sqrt{1+a_-^2}$, the event requires $\sup_{0\le u\le 1}|(b(u),Z(u))|\ge z/\sqrt{1+a_-^2}$. Covering $S^3$ by a finite net of unit directions whose maximum inner product with any vector is at least $9/10$ of its norm and applying the one-dimensional bridge maximum tail $\PP(\max b\ge M)=e^{-2M^2}$ on each direction bounds $D(z)$ by $C\exp\bigl(-2\cdot(9/10)^2 z^2/(1+a_-^2)\bigr)\le Ce^{-z^2}$, since $a_-^2\le 1/3$ implies $2\cdot 0.81\cdot 0.75=1.215>1$. For the lower bound, imposing $|Z(1/2)|\le 1$ and $b(1/2)<-z-a_+$ (where $b(1/2)\sim N(0,1/4)$) gives $\liminf_{z\to\infty}z^{-2}\log D(z)\ge-2$.

To prove \eqref{eq:two-defects}, write the ratio of the diagonal heat kernels of $R$ and the upper half-plane at $(s,\epsilon)$ as the conditional probability that a planar Brownian bridge from $(s,\epsilon)$ to $(s,\epsilon)$ conditioned to stay in $\{y>0\}$ remains inside $R$. Its horizontal coordinate is $s+hb$, independent of its vertical coordinate $Y_u$, which is a positive Brownian bridge from $\epsilon$ to $\epsilon$ scaled by $h$. Because the $3$-dimensional radial Brownian transition density from $x$ to $y$ is $(y/x)k_\tau(x,y)$ (where $k_\tau$ is the killed half-line kernel $(4\pi\tau)^{-1/2}(e^{-(x-y)^2/(4\tau)}-e^{-(x+y)^2/(4\tau)})$), the factors $(y/x)$ telescope in bridges, so $Y_u$ has the exact law of $|X_u|$ for $X_u=\epsilon e_1+hW_u$, with $W$ standard three-dimensional Brownian motion, conditioned on $|X_1|=\epsilon$. Before conditioning, $X_u-((1-u)X_0+uX_1)=hZ(u)$, where $Z$ is a standard three-dimensional Brownian bridge independent of $(X_0,X_1)$ (and hence independent of $|X_1|$ and $w:=X_1/|X_1|$). Thus, conditional on $|X_1|=\epsilon$ we obtain $Y_u\stackrel{d}{=}|hZ(u)+\epsilon((1-u)e_1+uw)|$, coupled within uniform distance $\epsilon$ of $h|Z(u)|$.

The two neighboring side constraints of $R$ are $x>-ay$ and $x<1+ay$, whose violation probabilities converge as $\epsilon\downarrow0$ to $D(s/h)$ and $D((1-s)/h)$ (atoms at level $z>0$ are excluded by writing $b(u)=b_0(u)+2\min(u,1-u)b(1/2)$ with $b_0\perp b(1/2)$, noting that decreasing $b(1/2)$ strictly raises any positive interior maximum). Simultaneous violation of both neighboring constraints requires $\operatorname{range}(hb)+2a_-\sup|hZ|\ge 1-2a_-\epsilon$. If neither adjacent constraint fails yet the bridge exits $R$, its first exit must hit a nonadjacent side at distance $\ge1$ from the base segment $[0,1]\times\{0\}$: for $n=3$ there are no nonadjacent sides; for $n\ge4$ the closest point pair between disjoint segments involves an endpoint, and any vertex lies at distance $\ge1$ from any nonincident side (if an endpoint of that side is adjacent, by the nonacute interior angle $\omega_n\ge\pi/2$; otherwise both endpoints lie at distance $\ge 2\cos(\pi/n)$, and interpolation loses at most $1/4$ in squared distance since $4\cos^2(\pi/5)-1/4>1$). Hence nonadjacent exit requires $\sup|(b,Z)|\ge(1-\epsilon)/h$.

By the bridge large-deviation bound of Section~\ref{sec:erosion} in dimension $4$, attaining $\operatorname{range}(\gamma_1)\ge r$ (requiring $1$D loop length $\ge2r$) and $\sup|\tilde\gamma|\ge d$ (requiring $3$D loop length $\ge2d$) costs action at least $r^2+d^2$; under $r+2a_-d\ge 1$, Cauchy--Schwarz yields $r^2+d^2\ge (1+4a_-^2)^{-1}\ge(1+4/3)^{-1}=3/7$, while attaining radius $1$ costs at least $1$. Letting $\epsilon\downarrow0$ after taking thresholds slightly below $1$, inclusion--exclusion yields \eqref{eq:two-defects} uniformly in $s\in(0,1)$.
\end{proof}

\subsection{Four small times separating cut measures from polygonal asymptotics}
Set $C_\mu(t):=4\pi t F_\mu(t)=\int_{\partial R} J_t\,d\mu$, where $J_t(s):=4\pi t H_t(s)/q(s)$ extends continuously to $[0,1]$ on each side. Fix four scale nodes
\[
  c_1:=\epsilon_0,\qquad c_2:=\frac{1}{2},\qquad c_3:=\frac{3}{4},\qquad c_4:=1,
  \qquad d_j:=\left(\prod_{k\ne j}(c_j-c_k)\right)^{-1},
\]
with $\epsilon_0>0$ chosen sufficiently small below. For any function $f$ of the scale parameter $c$, the third divided difference $[f]:=\sum_{j=1}^4 d_j f(c_j)$ has signs $(-,+,-,+)$ (in particular $d_1<0$ and $d_4>0$) and annihilates all polynomials of degree at most $2$ in $c$.

\begin{lemma}[Four-time cut detection]\label{lem:four}
For sufficiently small $\epsilon_0>0$ and all sufficiently small $T>0$, uniformly over all probability measures $\mu$ from Lemma~\ref{lem:cut},
\begin{equation}\label{eq:four-times}
  \sum_{j=1}^4 d_j C_\mu(c_j^2 T)\ \le\ -e^{-0.28/T}.
\end{equation}
\end{lemma}

\begin{proof}
Any nonnegative convex function $f_e$ on $(0,1)$ vanishing at $1/2$ is a positive mixture of the hinges $(a-s)_+$ ($0<a\le 1/2$) and their reflections $(s-(1-a))_+$ (obtained on $(0,1/2]$ by integrating the distributional second derivative twice from $1/2$ and adding the midpoint hinge $(1/2-s)_+$ with coefficient $-f'_{e,-}(1/2)\ge0$). On the right half the reflected midpoint hinge has coefficient $f'_{e,+}(1/2)\ge0$. By Tonelli's theorem with weight $q$ and symmetry across sides, it suffices to prove \eqref{eq:four-times} uniformly for a vertex atom and for normalized hinge measures proportional to $q(s)(a-s)_+\,ds$ ($0<a\le 1/2$).

Write $h:=\sqrt{2T}$ and $\nu=\nu_*=n/(n-2)>1$. We first claim there exist $b_0,b_1,\eta>0$ such that for all sufficiently small $t>0$,
\begin{equation}\label{eq:vertexbounds}
  b_0 t^{1-\nu}\le J_t(s)\le b_1 t^{1-\nu}\qquad(0\le s\le\eta\sqrt{t}).
\end{equation}
The lower bound follows from the sector test in Lemma~\ref{lem:bridge-asymptotic}(1). For the upper bound, domain monotonicity compares $p_R$ against the infinite wedge of opening $\omega=\pi/\nu$, whose diagonal Dirichlet heat kernel at polar coordinates $(r,\varphi)$ is~\cite[(2.2)]{BS} (with time doubled for generator $\Delta$ instead of $\frac{1}{2}\Delta$)
\[
  \frac{e^{-r^2/(2t)}}{\omega t}\sum_{k\ge1} I_{k\nu}\!\left(\frac{r^2}{2t}\right)\sin^2(k\nu\varphi).
\]
Dividing by $(r\sin\varphi)^2$ and letting $\varphi\downarrow0$ while applying $I_\beta(z)\le C(z/2)^\beta/\Gamma(\beta+1)$ ($0<z\le1$, $\beta>0$) bounds $H_t(r)$ by $C t^{-\nu}r^{2\nu-2}$ for $0<r\le\eta\sqrt{t}$; since $q(r)\asymp r^{2\nu-2}$, multiplying by $4\pi t/q(r)$ gives \eqref{eq:vertexbounds}. Choosing $c_1=\epsilon_0$ small enough that $|d_1|b_0 c_1^{2-2\nu}>2b_1\sum_{j>1}|d_j|c_j^{2-2\nu}$ (possible since $\nu>1$ and $d_1$ has a nonzero finite limit as $c_1\downarrow0$) yields a negative divided difference of order $-c T^{1-\nu}$ uniformly for vertex atoms and for all normalized hinges with $a\le\epsilon h$ (for small $\epsilon>0$).

Now suppose $a\ge\epsilon h$ (with $a\le 1/2$). Temporarily omit normalization by $\int_0^a q(s)(a-s)\,ds$ (which is bounded above independently of $a$), and put
\[
  K_a(c):=\int_0^a (a-s)D(s/(ch))\,ds,\qquad L_1(c):=\int_0^1 D(s/(ch))\,ds.
\]
Using \eqref{eq:two-defects} with $\rho=0.35\in(0.32,3/7)$ at $t=c_j^2 T\le T$ and substituting $\int_{1-a}^1(s-1+a)D(s/(ch))\,ds=K_{1-a}(c)-K_1(c)+a L_1(c)$, the unnormalized integral of $J_{c^2 T}(s)=4\pi c^2 T H_{c^2 T}(s)/q(s)$ against $q(s)(a-s)_+\,ds$ equals
\[
  \frac{a^2}{2}-K_a(c)-K_{1-a}(c)+K_1(c)-aL_1(c)+O(e^{-0.32/T}).
\]
Extending the upper limit in $K_1(c)$ and $L_1(c)$ from $1$ to $\infty$ incurs an error $O(e^{-0.32/T})$ since $D(z)\le Ce^{-z^2}$ and $1/(ch)\ge 1/\sqrt{2T}$ gives $z^2\ge 0.5/T$, and turns those extended integrals into polynomials of degree at most $2$ in $c$ (which $[ \cdot ]$ annihilates!).

Writing $D(z)=\PP(X\ge z)$ with $X=\max_{0\le u\le 1}(-b(u)-a_0|Z(u)|)$ ($a_0=\cot(2\pi/n)$), Fubini's theorem gives $K_x(c)=\frac{1}{2}x^2-\frac{1}{2}\EE(x-chX)_+^2$ for $x>0$. Since $-(x-cy)_+^2$ has nonnegative third distributional derivative in $c$ for $y\ge0$, we have $[K_{1-a}]\ge0$ and $[K_a]\ge0$ pointwise (by smoothing and the divided-difference mean value theorem). When $1.01<hX/a<1.03$, the breakpoint $c_*=a/(hX)$ satisfies $c_3=3/4<c_*<1=c_4$ (Figure~\ref{fig:hinge}), so only the fourth node $c_4=1$ exceeds the breakpoint; comparing $K_a$ against the quadratic $\frac{1}{2}a^2-\frac{1}{2}(a-chX)^2$ gives
\[
  [K_a]\ge\frac{1}{2}d_4(0.01)^2 a^2\,\PP\bigl(1.01\,a/h<X<1.03\,a/h\bigr).
\]
Uniformly for $z\ge\epsilon$, decomposing $b(u)=b_0(u)+2\min(u,1-u)V$ with $V=b(1/2)\sim N(0,1/4)$ independent of $b_0$ and $Z$, and restricting to the event $-V\in(1.015z,1.025z)$ with $\|b_0\|_\infty+|a_0|\|Z\|_\infty<0.004\epsilon$ shows that $\PP(1.01z<X<1.03z)\ge c_\epsilon e^{-2(1.03)^2 z^2}$. Since $a\le 1/2$ and $h=\sqrt{2T}$, we have $2(1.03)^2(a/h)^2\le (1.03)^2/(4T)=0.265225/T<0.28/T$, while $a^2\ge 2\epsilon^2 T$ easily dominates the $O(e^{-0.32/T})$ error. Reinstating the bounded normalization factor yields $\sum_{j=1}^4 d_j C_\mu(c_j^2 T)\le -e^{-0.28/T}$ for all small $T$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=1cm,y=1cm]
\begin{scope}[x=5.15cm,y=3.10cm]
 \path[fill=inkteal!12] (0,0)--(0,.82)--(.41,0)--cycle;
 \draw[axisline] (-.05,0)--(1.09,0) node[right] {$s$};
 \draw[axisline] (0,0)--(0,1.01);
 \draw[secondaryline] (0,.82)--(.41,0)--(1,0);
 \draw[inkslate,densely dashed] (.5,0)--(.5,.78);
 \node[right] at (.18,.76) {$(a-s)_+$};
 \node[below] at (0,0) {$0$};
 \node[below] at (.405,0) {$a$};
 \node[below] at (.52,0) {$\tfrac12$};
 \node[below] at (1,0) {$1$};
 \fill[inkrust] (.41,0) circle[radius=2pt];
 \node at (.50,-.36) {one hinge on the side};
\end{scope}
\begin{scope}[shift={(7.65,0)},x=5cm,y=3cm]
 \draw[axisline] (-.05,0)--(1.1,0) node[right] {$c$};
 \draw[axisline] (0,-.05)--(0,1.18);
 \draw[secondaryline] (0,0) parabola bend (.80,1) (.80,1);
 \draw[secondaryline] (.80,1)--(1.03,1);
 \draw[inkslate,dashed] (.80,1) parabola (1.03,.91734375);
 \draw[inkslate,dashed] (.8,0)--(.8,1);
 \foreach \u/\v/\j in {.12/.2775/1,.5/.859375/2,.75/.99609375/3,1/1/4}{
   \draw[inkslate!60] (\u,0)--(\u,\v);
   \fill[inkteal] (\u,\v) circle[radius=1.8pt];
   \node[below] at (\u,0) {$c_\j$};
 }
 \draw[inkrust,line width=1.25pt] (1,.9375)--(1,1);
 \node[below] at (.63,.54) {$c_*=\tfrac45$};
 \node at (.50,-.37) {quadratic up to the breakpoint};
\end{scope}
\end{tikzpicture}
\caption{Mechanism of the sign in Lemma~\ref{lem:four}. Left: An extreme convex hinge profile $(a-s)_+$ ($a\le 1/2$). Right: For a realization with breakpoint $c_*=a/(hX)=4/5$, the curve $1-(1-c/c_*)_+^2$ agrees with a quadratic at $c_1,c_2,c_3$ and exceeds its dashed quadratic continuation at $c_4=1$ by $1/16$, giving a positive contribution since $d_4>0$.}\label{fig:hinge}
\end{figure}

\section{Global compactness and stability from \texorpdfstring{$4n$}{4n} heat observations}\label{sec:heat}

We assemble the three groups of observation times establishing the heat-trace half of Theorem~\ref{thm:stability}: $2D-1=4n-7$ generic times separating pairs of $n$-gons near $R_n$, four smaller times from Lemma~\ref{lem:four} controlling convex cuts near $R_n$, and three still smaller times forcing an arbitrary competitor into a neighborhood of $R_n$.

\subsection{Generic \texorpdfstring{$4n-7$}{4n-7} times for pairs of polygons}
Put $D:=2n-3=\dim E$ and $U_X(t):=4\pi t\,\Theta_X(t)$. Using a homogeneous minimal generating vector $p=(p_1,\dots,p_m)$ of $\calA=\R[E]^G$ consisting of the dilation coordinate on $E^G$ and polynomials on $(E^G)^\perp$, let $a(t)\in(\R^m)^*$ be the linear part of $U_X(t)$ in $p$ (so $a(t)$ represents $[U_X(t)]$ in this basis and depends analytically on $t>0$). By the mean value theorem in $p$-space,
\begin{equation}\label{eq:linear-U}
  U_X(t)-U_Y(t)=a(t)\bigl(p(X)-p(Y)\bigr)+o(\|p(X)-p(Y)\|)
  \qquad (X,Y\to0),
\end{equation}
even when $\|p(X)-p(Y)\|$ is arbitrarily small compared with $\|X\|,\|Y\|$. By Proposition~\ref{prop:polygon-jet-rate} (since $a(R_n)^2\ge 1/3>0.30$ for all $n\ge3$) and polarization,
\begin{equation}\label{eq:a-tiny}
  a(t)=a_0+a_1\sqrt{t}+a_2 t+O(e^{-0.30/t}) \qquad(t\downarrow0).
\end{equation}

Let $\calV\subset S^{m-1}$ be the compact set of all accumulation directions of $(p(X)-p(Y))/\|p(X)-p(Y)\|$ as $X,Y\to0$ with $p(X)\ne p(Y)$. Because the normalized difference is a semialgebraic function of $2D-1$ real variables (two components in $(E^G)^\perp$ and the single difference in $E^G$), its graph $\Gamma$ omits the fiber over $0$, so $\calV$ lies in the boundary $\overline{\Gamma}\setminus\Gamma$, which is semialgebraic of dimension at most $2D-2$~\cite[Theorem~3.22]{Coste}. Since Theorem~\ref{thm:generation} implies that $\{a(t):t\in J\}$ spans $(\R^m)^*$ on every open interval $J\subset(0,T_0)$, for each $v\in\calV$ the real-analytic function $t\mapsto a(t)v$ is not identically zero and therefore has only finitely many zeros in any compact subinterval of $(0,T_0)$. Hence the globally subanalytic set of tuples $(v,t_1,\dots,t_{2D-1})$ solving $a(t_k)v=0$ ($1\le k\le 2D-1$) has finite fibers over $\calV$ and therefore dimension at most $2D-2$; by~\cite[Theorem~3.18]{Coste}, its projection onto $(t_1,\dots,t_{2D-1})$ has Lebesgue measure zero. Exhausting $(0,T_0)$ by compact intervals shows that almost every $(2D-1)$-tuple $\mathcal T=\{t_1,\dots,t_{2D-1}\}\subset(0,T_0)$ satisfies
\begin{equation}\label{eq:projection}
  \|v\|\le C_{\mathcal T}\max_{t\in\mathcal T}|a(t)v| \qquad(v\in\R\calV)
\end{equation}
by compactness. Fix one such tuple $\mathcal T$. Combining \eqref{eq:linear-U}, \eqref{eq:projection}, and Lemmas~\ref{lem:metric} and~\ref{lem:slice-metric} immediately proves that $2D-1=4n-7$ generic times separate any pair of polygons near $R_n$ with exponent $1/n$ for every $n\ge3$.

\subsection{Local control against arbitrary convex bodies}
Take $T>0$ small enough that the four nodes $c_j^2 T$ ($1\le j\le 4$) precede $\mathcal T$. For $K$ near $R_n$, let $Q\in\calP_n$ be its circumscribed $n$-gon from Section~\ref{sec:cut} and put $b:=\lambda_1(K)-\lambda_1(Q)\ge0$. We claim that for sufficiently small fixed $T>0$ and a small neighborhood of $R_n$,
\begin{equation}\label{eq:local4}
  b+\|p(Q)-p(P)\|\le C\max_{t\in\mathcal T\cup\{c_j^2 T:1\le j\le 4\}}|U_P(t)-U_K(t)|.
\end{equation}
Otherwise there exist sequences $P_i,K_i\to R_n$ with left-hand side $B_i>0$ and right-hand side $o(B_i)$. Passing to a subsequence, extract $b_i/B_i\to\beta\ge0$ and $(p(Q_i)-p(P_i))/B_i\to v\in\R\calV$ with $\beta+\|v\|=1$, together with the cut measure $\mu$ of Lemma~\ref{lem:cut} (if $K_i=Q_i$ infinitely often, take $\beta=0$ and skip $\mu$). At every selected time $t$, \eqref{eq:linear-U} and $|U_{P_i}(t)-U_{K_i}(t)|=o(B_i)$ yield
\[
  \frac{U_{Q_i}(t)-U_{K_i}(t)}{B_i}
  =\frac{U_{Q_i}(t)-U_{P_i}(t)}{B_i}+\frac{U_{P_i}(t)-U_{K_i}(t)}{B_i}
  \longrightarrow a(t)v.
\]
On each fixed cluster $\Lambda$, Lemma~\ref{lem:cut}(2) gives
\[
  \frac{U_{\Lambda,Q_i}(t)-U_{\Lambda,K_i}(t)}{B_i}
  \longrightarrow 4\pi\beta t^2 e^{-t\Lambda}\int_{\partial R_n}\sum_{j\in I_\Lambda}g_j^2\,d\mu.
\]
Since $K_i\subset Q_i$, domain monotonicity makes $e^{-t\lambda_j(Q_i)}-e^{-t\lambda_j(K_i)}\ge0$ for every $j$. At the earliest time $t_*=c_1^2 T$, positivity of the tail above any reference gap $H$ gives $a(t_*)v\ge\beta C_\mu(t_*)$ upon letting $H\to\infty$. At every later selected time $t>t_*$ (including $c_2^2 T,c_3^2 T,c_4^2 T$ and all $t\in\mathcal T$), the elementary inequality
\[
  e^{-tx}-e^{-tx'}\le \frac{t}{t_*}e^{-(t-t_*)H}(e^{-t_* x}-e^{-t_* x'})\qquad (x'\ge x\ge H)
\]
shows that the tail above $H$ is bounded by $O_t(e^{-(t-t_*)H})\to0$ as $H\to\infty$, giving $a(t)v=\beta C_\mu(t)$ exactly.

Because $a(t)v=\beta C_\mu(t)$ for all $t\in\mathcal T$ and $C_\mu(t)$ is bounded uniformly over $\mu$ at fixed $t$, \eqref{eq:projection} implies $\|v\|\le C_0\beta$ with $C_0$ independent of $T$. Since $\beta+\|v\|=1$, we have $\beta>0$. Using $d_1<0$ together with $a(c_1^2 T)v\ge\beta C_\mu(c_1^2 T)$ and Lemma~\ref{lem:four} gives
\[
  \sum_{j=1}^4 d_j a(c_j^2 T)v\le\beta\sum_{j=1}^4 d_j C_\mu(c_j^2 T)\le -\beta e^{-0.28/T}.
\]
On the other hand, \eqref{eq:a-tiny} and annihilation of quadratics in $c_j$ by $\sum d_j(\cdot)$ bound $|\sum_{j=1}^4 d_j a(c_j^2 T)v|\le C_1\|v\|e^{-0.30/T}\le C_1 C_0\beta e^{-0.30/T}$, a contradiction for $T>0$ chosen sufficiently small (depending only on $\mathcal T$ and $n$). This establishes \eqref{eq:local4}.

Combining \eqref{eq:local4} with $d(P,K)\le d(P,Q)+d_H(Q,K)$ and Lemmas~\ref{lem:slice-metric}, \ref{lem:metric}, and~\ref{lem:cut}(3) gives, on a small neighborhood of $R_n$,
\begin{equation}\label{eq:localst}
  d(P,K)\le C\bigl(\Delta^{1/n}+\Delta^{1/p_*}\bigr),
  \qquad p_*>\frac{2n}{n-2},
\end{equation}
where $\Delta$ is the maximum heat discrepancy on $\mathcal T\cup\{c_j^2 T\}$. (Uniformity of Lemma~\ref{lem:cut}(3) on a neighborhood follows by contradiction from the subsequence statement.) Since $\frac{2n}{n-2}<n$ for $n\ge5$, we take $p_*=n$ when $n\ge5$, and $p_*=1/\alpha$ when $n=3,4$.

\subsection{Three-time erosion compactness and global heat stability}
It remains to add three smaller observation times that force an unrestricted convex competitor $K$ into the neighborhood where \eqref{eq:localst} holds.

\begin{lemma}[Three-time erosion compactness]\label{lem:three}
Let $s_i\downarrow0$, fix $0<r_1<r_2<r_3$, let $P_i\in\calP_n$ satisfy $P_i\to R_n$, and let $K_i$ be arbitrary planar convex bodies such that
\[
  U_{P_i}(r_j^2 s_i^2/2)-U_{K_i}(r_j^2 s_i^2/2)=o(s_i^2),\qquad j=1,2,3.
\]
Then $K_i\to R_n$ in the isometry-invariant Hausdorff metric $d$.
\end{lemma}

\begin{proof}
Set $V_K(s):=U_K(s^2/2)=\EE|K\ominus sH|$ by Lemma~\ref{lem:erosion}. By Lemma~\ref{lem:poly-error}, uniformly for $P_i\to R_n$ as $s\downarrow0$,
\begin{equation}\label{eq:V-exp}
  V_{P_i}(s)=|P_i|-\sqrt{\pi/8}\,sL(P_i)+2\pi s^2 C(P_i)+O(e^{-c/s^2})
\end{equation}
for some $c>0$. In particular $V_{K_i}(r_j s_i)$ stays bounded above and away from $0$.

\medskip\noindent\emph{Compactness.}
For any convex body $D$, the function
\[
  \frac{4\pi t\,e^{-t\lambda_1(D)}}{U_D(t)}
  =\left(\sum_{j\ge1}e^{-t(\lambda_j(D)-\lambda_1(D))}\right)^{-1}
\]
is increasing in $t$. Taking $D=K_i$ and comparing $t_1=r_1^2s_i^2/2$ with $t_3=r_3^2s_i^2/2$ gives $V_{K_i}(r_3 s_i)/V_{K_i}(r_1 s_i)\le (r_3/r_1)^2\exp(-(r_3^2-r_1^2)s_i^2\lambda_1(K_i)/2)$. Since the left-hand ratio has a positive limit, $\lambda_1(K_i)\le C s_i^{-2}$. By domain monotonicity against an enclosing strip of minimal width $w(K_i)$, $\lambda_1(K_i)\ge\pi^2/w(K_i)^2$, giving $w(K_i)\ge c_0 s_i$. An inscribed triangle formed by a diameter of length $D_i$ and a point of $K_i$ farthest from that diameter has altitude at least $w(K_i)/2$ and perimeter at most $3D_i$, hence inradius $\rin(K_i)\ge\rho s_i$ for a uniform $\rho>0$.

By the support of Brownian bridge law around a small loop, there is a fixed $\epsilon\in(0,\rho/(4r_3))$ such that $\epsilon\D\subset H\subset 2\epsilon\D$ occurs with positive probability $q_0>0$. On this event, setting $D_j:=K_i\ominus r_j s_i H$ and choosing an incenter $p_0\in K_i$ with $B(p_0,\rho s_i)\subset K_i$, convexity implies that the contraction $\frac{1}{2}(K_i+p_0)$ satisfies $\frac{1}{2}(K_i+p_0)+(\rho/2)s_i\D\subset K_i$ and hence lies inside $D_3$, giving $L(D_3)\ge L(K_i)/2$; moreover, $D_3+(r_3-r_1)\epsilon s_i\D\subset D_1$. Steiner's formula on this event and monotonicity elsewhere yield $V_{K_i}(r_1 s_i)-V_{K_i}(r_3 s_i)\ge c_1 s_i L(K_i)$, while \eqref{eq:V-exp} bounds the left-hand side by $O(s_i)$. Hence $L(K_i)$ is uniformly bounded, and since $|K_i|\ge V_{K_i}(r_1 s_i)\ge c>0$, Blaschke selection after translation yields a convergent subsequence $K_i\to K$ to a convex body $K$ with nonempty interior. Replacing each $K_i$ by a sufficiently close convex polygon preserves $K_i\to K$ and changes $V_{K_i}(r_j s_i)$ by $o(s_i^2)$ at the three fixed positive times.

\medskip\noindent\emph{Upper bound for the second divided difference.}
Let $S_D$ denote the surface-area (arclength) measure of a convex body $D$ pushed forward to $S^1$ by the exterior normal, which is weakly continuous under Hausdorff convergence to a body with interior~\cite{Sch14}. For fixed $H$, set $A_i(s):=|K_i\ominus sH|$ and let $\Sigma_i(s)$ be the active set of side normals of the polygon $K_i\ominus sH$ on an open interval where the combinatorics remain constant. On each such open piece, $A_i$ is quadratic with $A_i'(0+)=-\int_{S^1}h_H\,dS_{K_i}$ and $\frac{1}{2}A_i''(s)=|W_{\Sigma_i(s)}(H)|$; at a transition, any gained or lost edge has limiting length $0$, so $A_i$ is $C^1$ up to extinction of interior.

Write $R_H:=\max_{x\in H}|x|$. Whenever $r_3 s_i R_H$ is below a small fixed constant, all erosions $K_i\ominus sH$ ($0\le s\le r_3 s_i$) contain disks of a common positive radius and are bounded, so their normal gaps are bounded away from $\pi$ and $|W_{\Sigma_i(s)}(H)|\le C R_H^2$. With $\Sigma:=\supp S_K$, weak convergence of surface-area measures of the erosions to $S_K$ implies that every normal in $\Sigma$ is approached by active normals, so every Hausdorff limit of $W_{\Sigma_i(s)}(H)$ lies inside $W_\Sigma(H)$, giving
\begin{equation}\label{eq:upper-dd}
  \limsup_{i\to\infty}\sup_{0<s<r_3 s_i}|W_{\Sigma_i(s)}(H)|\le |W_\Sigma(H)|.
\end{equation}
On the three nodes $r_j s_i$, the second divided difference of $A_i$ is bounded above by the supremum in \eqref{eq:upper-dd} (since subtracting that supremum times $s^2$ makes $A_i$ concave) and is nonnegative whenever the smallness bound on $r_3 s_i R_H$ holds; on the complementary event, $1+s_i R_H\le C s_i^2 R_H^2$ and bounded areas give an integrable $O(R_H^2)$ majorant. Passing $\limsup_{i\to\infty}$ through $\EE$ via Fatou/dominated convergence and comparing constant, linear, and second-difference terms against \eqref{eq:V-exp} (using $\EE h_H=\sqrt{\pi/8}$) yields
\begin{equation}\label{eq:limitK}
  |K|=|R_n|,\qquad L(K)=L(R_n),\qquad \EE|W_\Sigma(H)|\ge 2\pi C(R_n).
\end{equation}

\medskip\noindent\emph{Rigidity at the limit.}
Since $\int_{S^1}u\,dS_K(u)=0$ and $\int_{S^1}|u\cdot v|\,dS_K(u)>0$ for every unit vector $v$, $\Sigma=\supp S_K$ lies in no closed semicircle. Approximate $\Sigma$ by increasing finite subsets $\Sigma_m\uparrow$ dense in $\Sigma$ with all gaps strictly below $\pi$. Each complementary gap of length $\delta$ on $S^1$ carries probability weight $\delta/(2\pi)$ at $x=(1-\delta/\pi)^{-1}>1$; passing to the limit places the same atoms on complementary gaps of $\Sigma$ and the remaining weight at $x=1$ (since the gap containing a uniform direction decreases a.e.\ to that of $\Sigma$). Denoting expectation under this limiting law by $\EE_x$ and putting $G(x):=\frac{\cot(\pi/(2x))}{1-1/x}$ ($G(1):=\pi/2$), the polygon formulas on tangential polygons of $\D$ and \eqref{eq:cornerC} (note $\frac{\delta}{2\pi}(x+1)=\frac{x-1/x}{2}=12\cdot\frac{\pi/\alpha-\alpha/\pi}{24}$ and $2\cdot\frac{\delta}{2\pi}G(x)=\cot(\frac{\pi}{2x})=\tan(\delta/2)$) pass to the limit by monotone decreasing intersections (bounded by $CR_H^2$ in the bridge case) to give
\[
  \EE|W_\Sigma(H)|=\frac{2\pi}{12}\EE_x(x+1),\qquad |W_\Sigma(\D)|=2\EE_x G(x).
\]
Since $C(R_n)=\frac{1}{12}(\frac{n}{n-2}+1)$, \eqref{eq:limitK} gives $\EE_x x\ge n/(n-2)$.

From the partial fraction expansion $\cot(\pi y/2)=\frac{2}{\pi y}-\sum_{k\ge1}a_k y^{2k-1}$ ($a_k>0$, $\sum_{k\ge1}a_k=2/\pi$ by evaluating at $y=1$), substituting $y=1/x$ yields
\[
  G(x)=\frac{2}{\pi}(x+1)+\sum_{k\ge2}a_k\sum_{j=1}^{2k-2} x^{-j},
\]
which is strictly convex on $[1,\infty)$ and strictly increasing on $[1,\infty)$ (with $G'(1)=0$). Since $h_{W_\Sigma(\D)}=1$ on $\Sigma=\supp S_K$, $2V(K,W_\Sigma(\D))=\int_{S^1}h_{W_\Sigma(\D)}\,dS_K=L(K)$. Combining Minkowski's mixed-area inequality $V(K,W_\Sigma(\D))^2\ge |K||W_\Sigma(\D)|$~\cite{Sch14}, Jensen's inequality, and $\EE_x x\ge n/(n-2)$ gives
\[
  n\tan(\pi/n)=\frac{L(K)^2}{4|K|}\ge |W_\Sigma(\D)|=2\EE_x G(x)\ge 2G(\EE_x x)\ge 2G\bigl(n/(n-2)\bigr)=n\tan(\pi/n).
\]
Hence every inequality is an equality: strict convexity forces $x\equiv n/(n-2)$ almost surely (so $\Sigma$ consists of $n$ equally spaced directions, i.e., $W_\Sigma(\D)$ is a regular $n$-gon), and equality in Minkowski's inequality forces $K$ to be homothetic to $W_\Sigma(\D)$, whose perimeter $L(K)=L(R_n)$ forces $K\cong R_n$.
\end{proof}

\begin{proof}[Proof of the heat assertion of Theorem~\ref{thm:stability}]
Fix the local neighborhood $\mathcal U$ of $R_n$ and the $4n-3$ times $\mathcal T\cup\{c_j^2 T:1\le j\le 4\}\subset(0,T_0)$ from \eqref{eq:local4}. Fix $0<r_1<r_2<r_3$. By Lemma~\ref{lem:three}, there exists $s>0$ small enough that $r_3^2 s^2/2$ precedes all $4n-3$ times and such that whenever $d(P,R_n)<s$ and $|U_P(r_j^2 s^2/2)-U_K(r_j^2 s^2/2)|\le s^3$ ($j=1,2,3$), we must have $d(K,R_n)<\operatorname{rad}(\mathcal U)$. Because all $4n$ factors $4\pi t_j$ in $U_K(t_j)=4\pi t_j\Theta_K(t_j)$ are fixed positive constants, shrinking the input radius and discrepancy tolerance $\delta$ puts $K$ inside $\mathcal U$ and yields $d(P,K)\le C\Delta^\alpha$ by \eqref{eq:localst}.
\end{proof}

\section{Stability from a finite initial spectrum}\label{sec:finite}

We now pass from $4n$ fixed heat times to a finite initial segment of eigenvalues $\Delta_J(P,K)=\max_{j\le J}|\lambda_j(P)-\lambda_j(K)|$, completing both Theorem~\ref{thm:stability} and Theorem~\ref{thm:main}. Direct truncation of the heat series at a fixed $J$ would introduce a fixed residual error larger than $\Delta$; instead, we truncate only after taking a normalized limit cluster by cluster.

\begin{lemma}[Local finite-spectrum control]\label{lem:local-finite}
There exist a neighborhood of $R_n$, an integer $J\ge1$, and a constant $C>0$ such that whenever $P\in\calP_n$ and the convex body $K$ both lie in that neighborhood (with $Q$ and $b=\lambda_1(K)-\lambda_1(Q)$ as in Section~\ref{sec:cut}),
\[
  b+\|p(Q)-p(P)\|\le C\Delta_J(P,K),
\]
and consequently \eqref{eq:localst} holds with $\Delta=\Delta_J(P,K)$.
\end{lemma}

\begin{proof}
If the asserted estimate fails, taking the cutoff $J_i=i$, the radius $1/i$ and the constant $i$ gives sequences $P_i,K_i\to R_n$ with $B_i:=b_i+\|p(Q_i)-p(P_i)\|>0$ and $\Delta_{J_i}(P_i,K_i)=o(B_i)$ as $i\to\infty$. Pass to a subsequence with $b_i/B_i\to\beta\ge0$, $(p(Q_i)-p(P_i))/B_i\to v\in\R\calV$ ($\beta+\|v\|=1$), and, if $K_i\ne Q_i$ along the subsequence, a cut measure $\mu$ from Lemma~\ref{lem:cut}. If $K_i=Q_i$ infinitely often, restrict to those indices and set $\beta=0$, with all terms involving $\beta\mu$ interpreted as zero.

For each fixed cluster $\Lambda\in\Spec(R_n)$, let $U_{\Lambda,X}(t):=4\pi t\sum_{j\in I_\Lambda}e^{-t\lambda_j(X)}$ and write $a_\Lambda(t)\in(\R^m)^*$ for its linear part in $p$. Since $I_\Lambda$ is finite ($I_\Lambda\subset[1,J_i]$ for large $i$), we have $|U_{\Lambda,P_i}(t)-U_{\Lambda,K_i}(t)|\le 4\pi t^2|I_\Lambda|\Delta_{J_i}(P_i,K_i)=o(B_i)$ for fixed $t>0$. All eigenvalue differences $\lambda_j(K_i)-\lambda_j(Q_i)$ are nonnegative. Applying the mean value theorem to the exponential within the cluster, then using Lemma~\ref{lem:cut}(2), gives
\[
  a_\Lambda(t)v
  =\lim_{i\to\infty}\frac{U_{\Lambda,Q_i}(t)-U_{\Lambda,P_i}(t)}{B_i}
  =\lim_{i\to\infty}\frac{U_{\Lambda,Q_i}(t)-U_{\Lambda,K_i}(t)}{B_i}
  =4\pi\beta t^2 e^{-t\Lambda}\int_{\partial R_n}\sum_{j\in I_\Lambda}g_j^2\,d\mu
\]
(interpreted as $0$ when $\beta=0$). By Lemma~\ref{lem:tail-disks} along reference gaps $H\to\infty$, the finite-cluster derivatives $\sum_{\Lambda<H}a_\Lambda(t)$ converge to $a(t)$ (since $a(t)$ depends only on the finite $n$-jet of $U_X(t)$), while the right-hand side sums by positivity to $\beta C_\mu(t)$. Thus $a(t)v=\beta C_\mu(t)$ holds identically for \emph{all} $t>0$ (with no exceptional earliest time!). Evaluating at $t\in\mathcal T$ yields $\|v\|\le C_0\beta$ by \eqref{eq:projection}, forcing $\beta>0$, and evaluating the third divided difference at $c_j^2 T$ contradicts Lemma~\ref{lem:four} versus \eqref{eq:a-tiny} for small $T$. Combining with Lemmas~\ref{lem:slice-metric}, \ref{lem:metric}, and~\ref{lem:cut}(3) gives \eqref{eq:localst} for $\Delta=\Delta_J(P,K)$.
\end{proof}

To force an unrestricted competitor $K$ into the local neighborhood of Lemma~\ref{lem:local-finite} using only finitely many eigenvalues, we use an elementary two-eigenvalue compactness bound.

\begin{lemma}[Compactness from two eigenvalues]\label{lem:compact-two}
Let $K\subset\R^2$ be an arbitrary convex body of diameter $D$. For every $0<\sigma<1$,
\begin{equation}\label{eq:diameter}
  \lambda_2(K)\le\frac{\lambda_1(K)}{(1-\sigma)^2}+\frac{\pi^2}{\sigma^2 D^2}.
\end{equation}
Consequently, any family of convex bodies with $\lambda_1(K)$ bounded above and $\lambda_2(K)-\lambda_1(K)$ bounded away from $0$ is precompact modulo translations in the Hausdorff metric, every subsequential limit has nonempty interior, and every fixed eigenvalue $\lambda_j$ is continuous on the family.
\end{lemma}

\begin{proof}
Align $K$ so that a diameter lies along $[0,D]$ on the $x$-axis, and let $u$ be a normalized first Dirichlet eigenfunction of $K$. Put $l:=\sigma D/(1-\sigma)$ and let $\phi$ be the $L^2$-normalized first Dirichlet eigenfunction of $(0,l)$, extended by $0$. Integrating over translates $s\in\R$ (where the cross term $2\int u\partial_x u\,\phi\phi'\,ds$ integrates to $0$ since $\int_\R \phi\phi'\,ds=0$) gives
\[
  \int_\R\|\phi(x-s)u\|_2^2\,ds=1,\qquad \int_\R\|\nabla(\phi(x-s)u)\|_2^2\,ds=\lambda_1(K)+\frac{\pi^2}{l^2}.
\]
Pick $s$ for which $\psi(x,y):=\phi(x-s)u(x,y)$ is nonzero and has Rayleigh quotient $\le \lambda_1(K)+\pi^2/l^2$. Contracting $\psi$ by factor $1-\sigma$ toward each of the two diameter endpoints $(0,0)$ and $(D,0)$ produces two functions supported inside $K$ by convexity. If $I=[s,s+l]$, their $x$-projections are contained in $(1-\sigma)I$ and $(1-\sigma)I+\sigma D$, respectively. Since $(1-\sigma)l=\sigma D$, these intervals meet only at an endpoint. Thus the functions have disjoint supports up to a null set and both have Rayleigh quotient at most $(1-\sigma)^{-2}(\lambda_1(K)+\pi^2/l^2)=\lambda_1(K)/(1-\sigma)^2+\pi^2/(\sigma^2 D^2)$. Min--max on their $2$-dimensional span proves \eqref{eq:diameter}.

Choosing $\sigma$ small shows that upper bounds on $\lambda_1(K)$ and lower bounds on $\lambda_2(K)-\lambda_1(K)$ enforce a uniform diameter bound (and hence precompactness modulo translations by Blaschke selection). The minimal width $w(K)$ satisfies $\lambda_1(K)\ge\pi^2/w(K)^2$, preventing collapse to a segment, and sandwiching any Hausdorff limit between $(1\mp\eta)$-dilations about an interior point establishes convergence of every fixed eigenvalue $\lambda_j$.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{thm:stability} and~\ref{thm:main}]
Let $J_0$ and $\mathcal U$ be the cutoff and neighborhood in Lemma~\ref{lem:local-finite}. We claim that for some $J\ge J_0$ and $\delta,\varepsilon>0$, the two inequalities $d(P,R_n)<\varepsilon$ and $\Delta_J(P,K)\le\delta$ imply $K\in\mathcal U$. Otherwise, taking $J_i=J_0+i$ and $\delta_i=\varepsilon_i=1/i$, we obtain $P_i\to R_n$ and convex bodies $K_i\notin\mathcal U$ with $\Delta_{J_i}(P_i,K_i)\le1/i$. Since $\lambda_2(R_n)>\lambda_1(R_n)$, Lemma~\ref{lem:compact-two} gives a subsequence converging modulo translations to a convex body $K$. Every fixed eigenvalue eventually occurs among the first $J_i$ and hence $\lambda_j(K)=\lambda_j(R_n)$ for each $j$. In particular $\Theta_K(t)=\Theta_{R_n}(t)$ for all $t>0$. The heat assertion of Theorem~\ref{thm:stability} identifies $K$ with $R_n$, contradicting $K_i\notin\mathcal U$. After decreasing $\varepsilon$ so that $P\in\mathcal U$, apply Lemma~\ref{lem:local-finite} with $\Delta_{J_0}\le\Delta_J$ to obtain Theorem~\ref{thm:stability}. Setting $\Delta=0$ yields Theorem~\ref{thm:main}.
\end{proof}

\section{Optimality of stability exponents, obstructions, and scope}\label{sec:sharp}

We examine the sharpness of the exponents in Theorem~\ref{thm:stability}. The degree-$n$ symmetry obstruction forces $\alpha\le 1/n$ for fixed heat data at all $n\ge3$, while small-scale corner truncations exclude the endpoint $(n-2)/(2n)$ for both heat and finite-spectrum data at $n=3,4$ (Figure~\ref{fig:obstructions}).

\subsection{The degree-\texorpdfstring{$n$}{n} symmetry obstruction}\label{sec:sharp-deg}
Identify $\R^2$ with $\C$, set $\zeta=e^{2\pi\ii/n}$, and recall the two-parameter family \eqref{eq:intro-deg-n}:
\[
  V_j(z)=|1-\zeta|^{-1}(\zeta^j+z\zeta^{2j}),\qquad j=0,1,\dots,n-1.
\]
Take $z=s$ and $z'=se^{\pi\ii/n}$ for small $s>0$. Because $\sum_{j=0}^{n-1}\zeta^j=\sum_{j=0}^{n-1}\zeta^{2j}=0$ (valid for all $n\ge3$), both families $P(s)$ and $P'(s)$ lie in the linear slice $E$ of Section~\ref{sec:chart}. Under the dihedral action on $E$, cyclic relabeling and rotation act on the complex $z$-plane by $z\mapsto\zeta z$, and reflection acts by $z\mapsto\bar z$. Thus the minimal Euclidean distance between the $D_n$-orbits of $s$ and $se^{\pi\ii/n}$ is $2s\sin(\pi/(2n))$, so Lemma~\ref{lem:slice-metric} gives $d(P(s),P'(s))\asymp s$.

On the other hand, any $D_n$-invariant real-analytic germ $F$ at $0\in E$ pulls back to a series in $(z,\bar z)$ invariant under $z\mapsto\zeta z$ and $z\mapsto\bar z$; all monomials $z^a\bar z^b$ of total degree $a+b<n$ satisfy $|a-b|<n$, forcing $a=b$, so every Taylor term below degree $n$ is a power of $|z|^2$ and agrees identically at $z=s$ and $z'=se^{\pi\ii/n}$. Consequently, for any fixed finite collection of $D_n$-invariant analytic scalar measurements---in particular, any finite tuple of fixed-time heat observations $\Theta(t_j)$---we have $|\Theta_{P(s)}(t_j)-\Theta_{P'(s)}(t_j)|=O(s^n)$ while $d(P(s),P'(s))\asymp s$, ruling out any H\"older exponent $\alpha>1/n$. Moreover, perimeter distinguishes the two at order $n$: writing $L(z)=\sum_{j=0}^{n-1}|1+(1+\zeta)z\zeta^j|$, expanding in $z,\bar z$ gives degree-$n$ difference
\[
  L(s)-L(se^{\pi\ii/n})=4n\binom{1/2}{n}(1+\zeta)^n s^n + O(s^{n+1})
  = -4n\binom{1/2}{n}\bigl(2\cos(\pi/n)\bigr)^n s^n + O(s^{n+1}) \ne 0.
\]
The coefficient of $s^n$ in $\Theta_{P(s)}(t)-\Theta_{P'(s)}(t)$ is not identically zero as a function of $t>0$. Indeed, after multiplication by $4\pi t$, its short-time expansion has a nonzero $\sqrt t$ coefficient by the perimeter calculation and Proposition~\ref{prop:polygon-jet-rate}. Note that this degree-$n$ obstruction applies to analytic invariant scalar data; because multiple eigenvalues of $R_n$ can split linearly, it does not bound the optimal stability exponent for $\Delta_J$ when $n\ge5$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=1cm,y=1cm]
  \begin{scope}[shift={(0,0)}]
    \foreach \j in {0,...,4}{
      \pgfmathsetmacro{\a}{72*\j}
      \pgfmathsetmacro{\b}{144*\j}
      \coordinate (r\j) at ({1.95*cos(\a)},{1.95*sin(\a)});
      \coordinate (p\j) at ({1.95*(cos(\a)+0.28*cos(\b))},{1.95*(sin(\a)+0.28*sin(\b))});
      \coordinate (q\j) at ({1.95*(cos(\a)+0.28*cos(\b+36))},{1.95*(sin(\a)+0.28*sin(\b+36))});
    }
    \draw[inkslate!55,dashed] (r0)--(r1)--(r2)--(r3)--(r4)--cycle;
    \draw[domainline] (p0)--(p1)--(p2)--(p3)--(p4)--cycle;
    \draw[accentline,densely dashed] (q0)--(q1)--(q2)--(q3)--(q4)--cycle;
    \fill[inknavy] (p0) circle (1.6pt);
    \fill[inkrust] (q0) circle (1.6pt);
    \node at (0.25,0) {\scriptsize $V_j(s)$ vs.\ $V_j(se^{\ii\pi/n})$};
    \node at (0,-2.65) {degree-$n$ obstruction ($d\asymp s,\ \Delta=O(s^n)$)};
  \end{scope}

  \begin{scope}[shift={(7.8,-1.55)}]
    \coordinate (V) at (0,3.1);
    \coordinate (L) at (-2.4,0);
    \coordinate (R) at (2.4,0);
    \coordinate (CL) at (-0.68,2.22);
    \coordinate (CR) at (0.68,2.22);
    \path[fill=inkteal!10] (L)--(CL)--(CR)--(R)--cycle;
    \path[fill=inkrust!18] (CL)--(V)--(CR)--cycle;
    \draw[domainline] (L)--(V)--(R);
    \draw[secondaryline,line width=1.25pt] (CL)--(CR);
    \draw[inkslate,<->,line width=.75pt] (0,2.22)--(0,3.1) node[midway,right] {\scriptsize $h$};
    \draw[inkslate] (0,3.1)+(-128:0.7) arc[start angle=-128,end angle=-52,radius=0.7];
    \node at (0,2.63) {};
    \node[below] at (0,2.15) {\scriptsize $\omega<\omega_n$};
    \node at (0,1.0) {$K_h$};
    \node[text=inkrust,above right] at (0.5,2.55) {\scriptsize cut};
    \node at (0,-1.1) {corner truncation ($d\ge ch,\ \Delta=O(h^{2\nu})$)};
  \end{scope}
\end{tikzpicture}
\caption{The two sharpness constructions. Left: For $n=5$, the deformed pentagons $V_j(s)$ (solid) and $V_j(se^{\pi\ii/5})$ (dashed) lie at distance $\asymp s$, yet agree in every $D_5$-invariant analytic functional through order $4$. Right: For $n=3,4$, truncating a vertex of angle $\omega<\omega_n$ at depth $h$ moves Hausdorff distance $\ge ch$ while changing both heat traces and low eigenvalues by only $O(h^{2\nu})$ ($\nu=\pi/\omega>\nu_*$).}\label{fig:obstructions}
\end{figure}

\subsection{Corner truncations in orders three and four}
For $n=3$ or $n=4$, pick a fixed polygon $P\in\calP_n$ arbitrarily close to $R_n$ having one vertex of interior angle $\omega<\omega_n$ (obtained by perturbing one vertex), so $\nu:=\pi/\omega>\nu_*=n/(n-2)$. Truncate that vertex by a line perpendicular to its angle bisector at distance $h>0$ from the apex, retaining the larger convex body $K_h\subset P$. Because the perimeter decreases by $ch$ and perimeter is $2\pi$-Lipschitz in Hausdorff distance by Cauchy's perimeter formula~\cite{Sch14}, we have $d(P,K_h)\ge c'h$.

On the spectral side, for each normalized eigenfunction $u_j$ of $P$ with eigenvalue $\lambda_j=\lambda_j(P)$, the wedge expansion \eqref{eq:corner-series} on radius $2c/\sqrt{\lambda_j}$ combined with $\|u_j\|_\infty\le C\sqrt{\lambda_j}$ yields $|u_j(r,\varphi)|\le C\lambda_j^{(1+\nu)/2}r^\nu$ for $r\le c/\sqrt{\lambda_j}$. For any unit vector $u$ in the span of the first $j$ eigenfunctions of $P$, Cauchy--Schwarz adds at most a factor $\sqrt{j}$, while $-\Delta u$ acquires a factor $\lambda_j$. Taking a smooth radial cutoff $\eta$ vanishing on the removed triangle and equal to $1$ for $r\ge C_0 h$ with $|\nabla\eta|\le C/h$, we have $\int|\nabla(\eta u)|^2=\Re\int\eta^2\bar u(-\Delta u)+\int|\nabla\eta|^2|u|^2$. For $\lambda_j\le h^{-1}$ and sufficiently small $h$, the cutoff region lies in the range of the wedge estimate. Put $A_j=j\lambda_j^{1+\nu}h^{2\nu+2}$. Since $j\le C\lambda_j$, we have $A_j=O(h^\nu)$ uniformly. The preceding bounds on $u$ and $-\Delta u$ yield
\[
  1-\|\eta u\|_2^2\le C A_j,\qquad
  \|\nabla(\eta u)\|_2^2-\lambda_j\|\eta u\|_2^2
  \le C(\lambda_j+h^{-2})A_j .
\]
In particular the cutoff map is injective on the trial space. Min--max and domain inclusion give
\[
  0\le\lambda_j(K_h)-\lambda_j(P)\le Cj\lambda_j^{1+\nu}h^{2\nu}
  \qquad (\lambda_j\le h^{-1}),
\]
and hence $\Delta_J(P,K_h)=O_J(h^{2\nu})$ for every fixed $J$. For fixed $t>0$, multiply the eigenvalue bound by $te^{-t\lambda_j}$ and sum. The complementary heat tail is at most $e^{-t/(2h)}\Theta_P(t/2)$, so $0\le\Theta_P(t)-\Theta_{K_h}(t)=O_t(h^{2\nu})$. Inside any proposed neighborhood, fix $P$ with $\nu>\nu_*$. The endpoint estimate with exponent $1/(2\nu_*)=(n-2)/(2n)$ would give $h=O(h^{\nu/\nu_*})$, a contradiction as $h\downarrow0$. This excludes the endpoint for both finite heat and finite-spectrum observations when $n=3,4$. The extra side of $K_h$ is permitted because the competitor ranges over all convex bodies.

\subsection{Scope of the method}
The proof relies on the regular polygon $R_n$ to supply both the Veech translation unfolding of Section~\ref{sec:twists} and the uniform short-bridge side comparison of Section~\ref{sec:bridge}, and therefore yields no uniform neighborhood radius $\varepsilon_n$ as $n\to\infty$. Extending local rigidity beyond neighborhoods of $R_n$ (for instance around an arbitrary convex polygon without symmetry) would face both the loss of rational cyclotomic arithmetic in the unfolding and the loss of a shared short-bridge profile across sides of unequal angles and lengths. Within the present setting, convexity of the competitor $K$ enters decisively twice: in representing side cuts as positive mixtures of convex hinges (Lemma~\ref{lem:four}) and in establishing precompactness and the mixed-area rigidity inequality for distant competitors (Lemma~\ref{lem:three}).

\end{document}